\documentclass[a4paper,11pt]{article}
\usepackage[a4paper,margin=1.25in]{geometry}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{physics}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{calc,positioning,backgrounds,arrows.meta,decorations.pathreplacing}
\definecolor{qnavy}{HTML}{2B2F6E}
\definecolor{qblue}{HTML}{5BC8EC}
\definecolor{qpink}{HTML}{D46AAE}
\definecolor{qpinklight}{HTML}{F3C6E2}
\definecolor{qred}{HTML}{E8505B}
\definecolor{qgreen}{HTML}{3DBFB0}
\tikzset{
  wire/.style={draw=qnavy, line width=0.9pt},
  awire/.style={draw=qblue, line width=0.9pt},
  cwire/.style={draw=qpink, double=white, double distance=1.2pt, line width=0.5pt},
  gate/.style={draw=qnavy, fill=white, line width=0.9pt, rounded corners=3pt,
               minimum width=7mm, minimum height=6.5mm, font=\sffamily\bfseries},
  bigbox/.style={draw=qnavy, fill=white, line width=0.9pt, rounded corners=9pt,
               minimum width=11mm, minimum height=8mm},
  corr/.style={draw=qred, fill=white, text=qred, line width=0.9pt, rounded corners=3pt,
               minimum height=6mm, inner sep=2pt, font=\small},
  cbox/.style={draw=qpink, fill=qpinklight, text=black, line width=0.9pt, rounded corners=5pt,
               inner sep=4pt, font=\sffamily\small},
  slice/.style={draw=qnavy, dashed, line width=1.2pt},
  region/.style={draw=qnavy, densely dashed, line width=0.5pt, rounded corners=2pt},
  ctrl/.style={circle, fill=qnavy, inner sep=0pt, minimum size=4.5pt},
  qnode/.style={circle, draw=qnavy, fill=white, line width=0.9pt, inner sep=0pt, minimum size=6.5mm, font=\scriptsize},
  qin/.style={qnode, fill=qnavy, text=white},
  qout/.style={qnode, fill=qblue, draw=qblue},
  qT/.style={qnode, draw=qpink, fill=qpinklight},
  lbl/.style={font=\small, text=qnavy},
}

\usepackage{xspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=gray,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={QNC0f = QNC1},
  pdfauthor={Marten Folkertsma and Florian Speelman}
}
\usepackage[capitalize]{cleveref}

\usepackage{aliascnt}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedthm}[3]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}\crefname{#1}{#2}{#3}\Crefname{#1}{#2}{#3}}
\sharedthm{lemma}{Lemma}{Lemmas}
\sharedthm{corollary}{Corollary}{Corollaries}
\sharedthm{proposition}{Proposition}{Propositions}
\sharedthm{claim}{Claim}{Claims}
\sharedthm{conjecture}{Conjecture}{Conjectures}
\theoremstyle{definition}
\sharedthm{definition}{Definition}{Definitions}
\sharedthm{example}{Example}{Examples}
\sharedthm{remark}{Remark}{Remarks}

\newcommand{\newclass}[2]{\newcommand{#1}{{\text{\upshape\sffamily #2}}\xspace}}
\newclass{\LAQCC}{LAQCC}
\newclass{\QACz}{QAC$^0$}
\newclass{\QNCz}{QNC$^0$}
\newclass{\QNCzf}{QNC$^0_f$}
\newclass{\QACzf}{QAC$^0_f$}
\newclass{\QTCzf}{QTC$^0_f$}
\newclass{\QNCone}{QNC$^1$}
\newclass{\QNC}{QNC}
\DeclareMathOperator{\QTC}{\mathsf{QTC}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\NISQ}{\mathsf{NISQ}}
\newcommand{\BPPQNC}{\BPP^{\mathsf{QNC}^{1}}}
\newcommand{\StateClass}[1]{\mathsf{State}(#1)}
\newcommand{\QMNC}{\mathsf{QMNC}}

\newclass{\ACz}{AC$^0$}
\newclass{\TCz}{TC$^0$}
\newclass{\NC}{NC}
\newclass{\NCone}{NC$^1$}

\newcommand{\ctG}{\mathcal{G}_{\mathrm{CT}}}
\newcommand{\ctFan}{\mathsf{QNC}^{0}_{f}(\ctG)}
\newcommand{\ctLog}{\mathsf{QNC}^{1}(\ctG)}
\newcommand{\logL}{\mathsf{L}}
\newcommand{\parityL}{\oplus\mathsf{L}}

\newcommand{\mO}{\mathcal{O}}
\newcommand{\poly}{\mathsf{poly}}

\newcommand{\F}{\mathbb{F}}

\newcommand{\Wd}{W}

\newcommand{\eps}{\varepsilon}

\newcommand{\TV}{\mathrm{TV}}

\newcommand{\FO}{\mathsf{FANOUT}}
\newcommand{\TOF}{\mathsf{TOF}}
\newcommand{\CNOT}{\mathsf{CNOT}}

\newcommand{\groupcode}{\operatorname{enc}}
\newcommand{\prodoracle}{\mathcal{Q}}
\newcommand{\retainedprod}{\mathcal{D}}
\newcommand{\workblock}[1]{\left[#1\right]_0}

\title{\texorpdfstring{$\mathsf{QNC}^0_f=\mathsf{QNC}^1$}{QNC0f = QNC1}}
\author{Marten Folkertsma\\[0.2em]
\normalsize University of Amsterdam (UvA)\\
\normalsize QuSoft\\
\normalsize\texttt{marten.folkertsma@gmail.com}
\and
Florian Speelman\\[0.2em]
\normalsize University of Amsterdam (UvA)\\
\normalsize QuSoft\\
\normalsize\texttt{f.speelman@uva.nl}}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We show that unbounded fanout reduces the depth of quantum circuits
by a logarithmic factor with only a polynomial increase in width.
In particular, $\mathsf{QNC}^0_f = \mathsf{QNC}^1$ (and hence
$\mathsf{QAC}^0_f = \mathsf{QTC}^0_f = \mathsf{QNC}^1$) for exact
unitary families with arbitrary one-qubit gates, both nonuniformly
and with deterministic logspace uniformity under a suitable angle
representation. More generally, $\mathsf{QNC}^i_f = \mathsf{QNC}^{i+1}$
for every fixed $i \geq 0$. The main technical result compresses a
depth-$D$ Clifford+$T$ circuit on $n$ qubits exactly to constant depth
with fanout and width $\mathrm{poly}(n)\,2^{O(D)}$.

The proof combines a strengthening of a recent depth-reduction theorem
by the authors, inspired by techniques from measurement-based quantum
computation and non-local quantum computation (NLQC), with an identity
from a recent note by Williams on catalytic computation.

Our main result has several implications for complexity theory. First of all, we obtain $\mathsf{NC}^1 \subseteq \mathsf{QNC}^0_f$, refuting a conjecture by Grier and Schaeffer.
Combined with the fault-tolerance construction of Anshu et al., our theorem characterizes the computational power of noisy quantum circuits as $\mathsf{NISQ}=\mathsf{BPP}^{\mathsf{QNC}^1}$.
We further show that every logarithmic-depth Clifford+$T$ circuit admits an exact implementation of constant $T$-depth, even without fanout.
In the measurement-based setting, we show that parity feedforward suffices for $\mathsf{LAQCC}$.
In quantum many-body physics, we obtain exact constant-depth preparation circuits with fanout for doubled Fibonacci ground states and quantum doubles of arbitrary fixed finite groups.

Finally, as a corollary of our proof, we show that $\mathsf{L}$ and $\oplus\mathsf{L}$ admit exact polynomial-width quantum circuits of iterated-logarithmic fanout depth $O(\log^{(c)} n)$ for every fixed $c$.

\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Unbounded fanout lets a constant-depth quantum circuit apply many commuting operations in parallel~\cite{hs}, and compiles arbitrary Clifford circuits to constant depth~\cite{rbb,td04,jozsa06,bkp} (cf.~\cite{mn01} for logarithmic-depth Clifford parallelization without fanout, and~\cite{bwchs26} for bounded-arity parallelization of cascade circuits).
Recent work of Nehoran, Slote, and Yuen~\cite{nsy} (see also~\cite{cao26}) showed that every $n$-qubit unitary admits an exact constant-depth implementation with fanout at exponential width $2^{\mO(n)}$, independently of its original depth.
To obtain depth-dependent width bounds, it was shown in~\cite{fs26} that there is an absolute constant $h_*$ such that every depth-$D$ Clifford+$T$ circuit on $n$ qubits admits an exact, clean implementation of fanout depth at most $h_*$ and width $\poly(n)\,2^{\mO(D^2)}$ (an improved construction formalized in \href{https://github.com/marten2/shallow-circuits-additional-material/blob/main/lean/DepthReduction/Efficient/Direct99Theorem.lean}{Lean} gives $h_* \le 99$).
Because of the quadratic exponent $D^2$, however, that width remains polynomial only up to depth $D = \mO(\sqrt{\log n})$, leaving open whether constant-depth fanout circuits can simulate all of $\QNCone$.
Here we close this gap for exact, clean unitaries, including their action on inputs entangled with an arbitrary reference system.

\subsection{Results}\label{sec:results}

The main result is an exact collapse of logarithmic-depth quantum circuits to constant depth with fanout.

\begin{theorem}[Main theorem]\label{thm:intro-equality}
For clean, nonuniform unitary families of polynomial width with arbitrary one-qubit gates and $\CNOT$,
\[
    \boxed{\QNCzf=\QNCone} .
\]
Each compressed circuit restores every auxiliary qubit to $\ket{0}$ and preserves entanglement with any reference system.
\end{theorem}

We prove~\cref{thm:intro-equality} as~\cref{thm:full-equality}.
At its core is an exact compression of Clifford+$T$ circuits whose width is singly exponential in the depth.

\begin{theorem}[Clifford+$T$ compression]\label{thm:intro-linear}
Let $U$ be a Clifford+$T$ circuit on $n$ qubits of depth $D$.
Then $U$ has an exact, clean unitary implementation over $\{H,S,T,\CNOT,\FO\}$ of depth bounded by an absolute constant and width
\[
  W(n,D)=\poly(n)\,2^{\mO(D)} .
\]
The implementation restores every auxiliary qubit to $\ket{0}$ and preserves entanglement with any reference system.
\end{theorem}

We prove~\cref{thm:intro-linear} as~\cref{cor:linear-compression}.
The matrix-product oracle of~\cref{part:oracle} gives width $\poly(n)\,2^{\mO(D\,4^{\log^* D})}$~(\cref{cor:correction-width}).
Evaluating the same correction formulas via permutation products over $A_5$ removes the factor $4^{\log^* D}$.
This improves the range of depths for which the width remains
polynomial from $D=\mO(\sqrt{\log n})$ to $D=\mO(\log n)$.
We highlight several uniformity results and consequences beyond those of~\cite{fs26}.

\paragraph{Uniformity.}
Writing $\ctG := \{H,S,T,\CNOT\}$, let $\ctLog$ and $\ctFan$ denote the polynomial-width unitary classes of logarithmic depth over $\ctG$ and constant depth over $\ctG\cup\{\FO\}$, respectively.
In~\cref{thm:uniform-ct}, we show that $\ctLog = \ctFan$, both nonuniformly and with deterministic logspace ($\logL$) uniformity on both sides; constant $T$-depth with arbitrary intervening Clifford blocks yields the same fanout class with parity-logspace ($\parityL$) uniformity on both sides.
With a suitable representation of rotation angles, $\QNCzf = \QNCone$ also holds for $\logL$-uniform families~(\cref{cor:uniform-full}).

\paragraph{The quantum circuit hierarchy.}
For every fixed integer $i\geq 0$~(\cref{cor:hierarchy}),
\[
    \mathsf{QNC}^i_f = \mathsf{QAC}^i_f = \mathsf{QTC}^i = \mathsf{QTC}^i_f
    = \mathsf{QNC}^{i+1}.
\]
To see this, divide a depth-$\mO(\log^{i+1} n)$ bounded-arity circuit into $\mO(\log^i n)$ blocks of logarithmic depth and compress each block to constant depth with fanout.
Conversely, fanout, generalized Toffoli, and threshold gates all admit logarithmic-depth bounded-arity implementations, while $\mathsf{QTC}^0=\mathsf{QAC}^0_f=\QNCzf$~\cite{tt,gm25,gmw26tc} (see~\cite{gmv26} for a survey of the constant-depth landscape) equates $\mathsf{QTC}^i$ with $\mathsf{QTC}^i_f$.

In particular, $\NCone\subseteq\QNCzf$.
This inclusion also holds for logspace-uniform circuits (\cref{cor:uniform-classical}), refuting
a conjecture of Grier and Schaeffer~\cite[Conjecture~8]{gs20}.

\paragraph{Measurements and feedforward.}
Building on measurement-assisted local circuits~\cite{psc21}, Buhrman et al.~\cite{bfln} placed local alternating quantum-classical computation ($\LAQCC$) between $\QNCzf$ and $\QNCone$ for state preparation.
In this model, a constant number of rounds alternate constant-depth quantum circuits on a nearest-neighbor grid with $\NCone$ classical computations on the measurement outcomes.
We close this gap and show that parity feedforward already suffices~(\cref{cor:state-laqcc}): the fanout and routing implementations in~\cite{bfln} need only parities of measurement outcomes, placing $\QNCzf=\QNCone$ inside $\LAQCC$ with parity feedforward, while~\cite[Lemma~3.19]{bfln} places $\LAQCC$ with full $\NCone$ feedforward inside $\QNCone$.
Thus arbitrary $\NCone$ feedforward adds no power over parity feedforward:
\[
    \LAQCC(\QNCz,\NCone,\mO(1))=\LAQCC(\QNCz,\oplus,\mO(1)),
\]
where $\oplus$ restricts classical feedforward to parities of earlier measurement outcomes.
This collapse holds both for exact state preparation and for bounded-error decision problems; for exact decisions over the Clifford+$T$ gate set, measurement patterns of depth $\mO(\log^k n)$ likewise satisfy $\QMNC^k=\mathsf{QNC}^{k+1}$ for every fixed $k\ge 0$~(\cref{cor:measurement-depth}).

\paragraph{Logspace classes.}
As a byproduct of the proof (\cref{cor:logspace}), we obtain exact quantum circuits
with fanout of polynomial width and depth $\mO(\log^{(c)} n)$ for
$\mathsf{L}$ and $\oplus\mathsf{L}$, for any fixed positive integer $c$.
Because $\mathsf{L}\subseteq\oplus\mathsf{L}$, deciding any language in these classes reduces to counting accepting paths modulo two,
which amounts to computing an entry of a product of polynomially
many binary matrices over $\F_2$.
One step of the proof (\cref{lem:parallel-round} in~\cref{sec:flattening}) uses a constant-depth quantum circuit with
fanout to reduce a product of $k$ matrices to a product of
$\mO(\log k)$ larger matrices.
After $c-1$ such steps, the matrix dimensions are still polynomial,
and a balanced tree of matrix multiplications computes the remaining
product in quantum depth $\mO(\log^{(c)} n)$ with fanout.

\paragraph{Constant $T$-depth.}
Every logarithmic-depth Clifford+$T$ quantum circuit of
polynomial width has an exact implementation of constant $T$-depth
and polynomial width (\cref{thm:uniform-ct}), improving on the $\mO(\sqrt{\log n})$ $T$-depth of~\cite[Corollary~6.4]{fs26}.
Since each fanout gate can be expanded into a logarithmic-depth tree of $\CNOT$ gates, this constant $T$-depth bound holds even without fanout, while keeping overall circuit depth logarithmic.

\paragraph{Topological order.}
In~\cref{cor:topological-states}, we show that doubled Fibonacci ground states, as well as the quantum double ground state of any fixed finite group (including non-solvable groups such as $A_5$), can be prepared exactly in constant depth with fanout.
This follows directly by compressing the logarithmic-depth preparation circuits of K{\"o}nig, Reichardt, and Vidal~\cite{krv09}.
On a polynomial-size nearest-neighbor grid with freely chosen output sites, the same construction gives deterministic preparation in a constant number of measurement rounds using only parity feedforward; in~\cref{sec:topological-shots}, we discuss how these spatial assumptions relate to two conjectures of Tantivasadakarn, Vishwanath, and Verresen~\cite{tvv23}.

\paragraph{Noisy circuits.}
In the $\NISQ$ model of Chen et al.~\cite{cchl23}, all sufficiently small positive depolarizing noise rates give the same computational power.
Combining the uniform depth reduction with the fault-tolerance construction of Anshu et al.~\cite{aclnp26}, we show in~\cref{cor:nisq} that adaptive polynomial-time classical algorithms querying noisy, non-adaptive quantum circuits (without fresh mid-circuit qubits) can approximately sample from arbitrary uniform $\QNCone$ circuits, yielding
\[
    \NISQ_\lambda=\NISQ=\BPPQNC
    \qquad (0<\lambda<\lambda_*),
\]
for an absolute threshold $\lambda_*>0$ and every fixed, efficiently computable depolarizing rate $\lambda\in(0,\lambda_*)$.

\subsection{Status of this writeup and AI usage}

This result is a follow-up to the authors' previous paper~\cite{fs26}, which proved a weaker version of the compression theorem.
The original depth compression came from trying to use NLQC-inspired techniques~\cite{speelman,girish} (rooted in the garden-hose model~\cite{bfss}) to compress quantum circuits using measurement and feedforward.
The main idea was to apply gate teleportation to every gate in a quantum circuit, using the fact that the additional Pauli gates from the Bell measurements commute past Cliffords, and building a correction gadget as in NLQC for commuting the Paulis through $T$ gates.
This method turned out to be fruitful and the authors managed to show that any Clifford+$T$ circuit of depth $D$ can be compressed to constant depth with fanout and width $\poly(n)\,2^{\mO(D^2)}$. Their derivations were assisted mostly by ChatGPT Astra 6.2 and to a minor degree by Claude Opus 5.5 and Gemini Neon.

The main improvements to the previous construction came when the authors noticed that the catalytic identity from Williams's note~\cite{williams26} (building on~\cite{rag26}) could be combined with this framework.
Working iteratively with ChatGPT Astra 6.3, they reduced the width exponent from $D^2$ to $D\,4^{\log^* D}$.
The final step removing the $4^{\log^* D}$ factor was then found by Astra 6.3 running in persistent mode for about 7 hours.
The preparation of the current writeup was heavily assisted by Claude Opus 5.5 and Gemini Neon.

The authors have worked through the main ideas behind the proof of the new results and are continuing to streamline the presentation, sharing this early version on Hexagon in the meantime.
These techniques are quite general, and the authors have already identified several new results beyond the scope of this paper that follow from them, as well as more directions than a small group can cover alone.
To bring together researchers working on shallow quantum circuits and low-depth quantum complexity, the authors have opened a Zulip server.
Anyone interested in joining is warmly invited to email the authors.

\subsection{Proof overview}

The proof consists of three parts.
In Part~I, we reduce quantum circuit compression to the coherent evaluation of classical Boolean functions.
In Parts~II and~III, we develop two techniques for evaluating these functions in constant depth with fanout.

Part~I follows the authors' previous paper~\cite{fs26} most closely.
Sections~3 and~4 of~\cite{fs26} give more background on the connection to measurement-based quantum computation.

\subsubsection*{Part~I. Reducing quantum depth to classical computation}

In Part~I, we rewrite a depth-$D$ Clifford+$T$ circuit as a sequence of five operations~(\cref{thm:reduction}).
In order of application from right to left, these are
\[
    F_{\rm out}\,H^{\otimes M}\,U_F\,D_{\rm fix}\,V_{\rm layers}.
\]
We first prepare the Bell pairs and apply all circuit layers in parallel ($V_{\rm layers}$), followed by a fixed diagonal layer $D_{\rm fix}$.
We then permute the basis states of the readout register using $U_F$ and apply a layer of Hadamards.
Finally, we apply the Pauli correction $F_{\rm out}$.
We can implement all but $U_F$ and $F_{\rm out}$ in constant depth.
Both remaining operations require us to evaluate classical Boolean functions coherently.

To obtain this form, we combine gate teleportation with graph-state correction gadgets.
In~\cref{sec:teleport-layers}, we apply all circuit layers in parallel and teleport the state between consecutive layers.
Each teleportation introduces a Pauli error, which we track in the \emph{Pauli frame}.
To perform all teleportations simultaneously, we defer the Pauli corrections until the end of the circuit.

Commuting a Pauli error through a Clifford gate updates the Pauli frame linearly.
However, commuting an $X$ error through a $T$ gate introduces an additional $S$ gate.
To cancel this gate, we attach a correction gadget to every $T$ gate in the original circuit.
\Cref{lem:path-gadget} shows how the gadget cancels the $S$ gate and updates the Pauli frame nonlinearly.
Computing the frame now requires a tree of XOR and AND gates.
Moreover, each gadget may depend on the measurement outcomes of earlier gadgets.
These dependencies still prevent us from running all the gadgets in parallel.

The main new idea in Part~I is to teleport an $S^\dagger$ gate directly onto the data qubit whenever needed.
We encode the Boolean computation determining this correction in the structure of the graph state itself.
We implement XOR by connecting paths in parallel and AND by connecting them in series~(\cref{sec:paths}).
\Cref{sec:full-correction} combines the gadgets across layers, and~\cref{lem:graph-sizes} bounds the resulting graph sizes.

This construction has two advantages.
First, the data qubit never needs to pass through the correction gadget.
We can teleport it to the next layer immediately after coupling it to the graph state.
Second, each gate that switches an edge in the graph depends on at most one earlier measurement outcome.
In the coherent circuit, a Hadamard gate on the corresponding qubit produces this record.
We can therefore use $ZH=HX$ to commute all record-controlled $CZ$ gates through their readout Hadamards at once.
In~\cref{sec:readout-permutation}, we derive the five-stage decomposition above without the degree-reduction catalyst of~\cite{fs26}.
Finally, \cref{sec:cleaning} shows how flagging the gates lets us erase the readout register.

\subsubsection*{Part~II. Evaluating the classical functions via matrix products}

The main difficulty in implementing $U_F$ is erasing its input.
The pairs of endpoints switched by record $i$ form a set $\mathcal S_i$.
The resulting quadratic permutation satisfies
\[
    U_F\ket{x}=\ket{F(x)},\qquad
    F_i(x)=x_i\oplus\bigoplus_{(a,c)\in\mathcal S_i}x_ax_c.
\]
Using fanout, we can evaluate all quadratic terms in parallel and then compute their parities.
This gives the first step of
\[
    \ket{x}\ket{0}
    \longmapsto \ket{x}\ket{F(x)}
    \longmapsto \ket{0}\ket{F(x)}.
\]
For the second step, we XOR $F^{-1}(F(x))$ into the first register.
Although $F$ has degree two, the degree of $F^{-1}$ can grow exponentially in $D$.

In~\cref{sec:uf-needs}, we bound the formula size for each bit of $F^{-1}$ and the final Pauli frame.
For depth $D$, each bit admits an XOR-AND formula of size $2^{\mO(D)}$.
Using the path representation from Part~I, \cref{lem:formula-product} expresses each bit as a matrix product entry over $\F_2$.
Both the matrix dimension $w$ and the product length $k$ are at most $2^{\mO(D)}$.

To shorten these products, we use a catalytic identity from a recent preprint by Williams~\cite{williams26} (building on~\cite{rag26}).
The case of three matrices illustrates the main idea~(\cref{lem:three-matrix-pivot}).
For input matrices $M_0,M_1,M_2$ and arbitrary mask matrices $Y_0,Y_1,Y_2$, write $M=(M_0,M_1,M_2)$, $Y=(Y_0,Y_1,Y_2)$, and define
\[
    A(Y)=M_0Y_1Y_2+Y_0M_1Y_2+Y_0Y_1M_2.
\]
Then, over $\F_2$,
\[
    A(Y+M)+A(Y)=M_0M_1M_2.
\]
Each term in $A$ reads only one input matrix.
Nevertheless, evaluating $A$ twice, with an appropriate shift of the masks, recovers the entire product.
Williams extends this identity to longer products using shifts that encode products of roughly half the original length.
We derive the general identity in~\cref{lem:pivot-identity} and construct the successive shifts in~\cref{lem:successive-shifts}.

A direct recursive implementation must compute the shorter products between the two evaluations of $A$.
To remove this sequential dependence, we use the hidden linear function problem of Bravyi, Gosset, and K\"onig~\cite{bgk18}.
Consider one output bit $b$ and write $Y$ for the entire mask register.
Suppose that, for some unknown shift $v$ and every mask $Y$,
\[
    q(Y)\oplus q(Y+v)=b.
\]
We prepare a uniform superposition of masks, apply the phase $(-1)^{q(Y)}$, and then apply Hadamards.
By~\cref{lem:pivot-readout}, every resulting string $r$ with nonzero amplitude satisfies
\[
    r\cdot v=b.
\]
Obtaining this linear equation requires no knowledge of the shift $v$.
We can therefore prepare the equations for all levels of the recursion simultaneously.

Bravyi, Gosset, and K\"onig~\cite[Section~5 of the arXiv version]{bgk18} asked whether a recursive variant of the hidden linear function problem could be useful.
Our construction gives a related application.
We use hidden linear functions to parallelize a recursive algorithm for iterated matrix multiplication.

\Cref{lem:parallel-round} combines these equations to shorten a product from $k$ factors to $\lceil\log(k+1)\rceil$ in constant depth.
The matrix dimension increases from $w$ to $\mO(k^3w^4)$.
Repeating this reduction gives depth $\mO(\log^* k)$ for the matrix product, yielding total width $\poly(n)\,2^{\mO(D\,4^{\log^* D})}$ for the circuit simulation.

To remove the remaining depth dependence, we bootstrap the compression theorem.
A single reduction round followed by a balanced multiplication tree evaluates the product in depth $\mO(\log\log k)$~(\cref{cor:matrix-poly-width}).
This reduces circuit depth from $D$ to $\mO(\log D)$~(\cref{eq:matrix-pass}).
The resulting circuit uses the same gate set, including fanout, so we can apply the reduction again.
By~\cref{cor:fixed-depth}, we can compress any fixed number of consecutive rounds to constant depth at polynomial cost in width.
In~\cref{sec:constant-depth}, we group the rounds to prove the constant-depth matrix product bound of~\cref{thm:oracle}.
\Cref{cor:correction-width} applies this bound to both classical oracles.

The matrix reduction also gives exact polynomial-width quantum circuits with fanout for $\logL$ and $\parityL$~(\cref{cor:logspace}).
For any fixed positive integer $c$, these circuits achieve depth $\mO(\log^{(c)} n)$.

\subsubsection*{Part~III. Evaluating Boolean formulas in constant depth}

The main drawback of the catalytic identity is that shortening the product increases the matrix dimension.
Repeatedly raising the dimension to the fourth power introduces the remaining factor $4^{\log^* D}$ in the width exponent.

To remove this factor, we return to the Boolean formulas for the correction bits from Part~I.
We balance each formula and apply Barrington's theorem~\cite{barrington89}.
For each formula $f$, this gives $N=2^{\mO(D)}$ permutations in $A_5$, each selected by one input bit.
Their product is $\sigma^{f(x)}$ for a fixed five-cycle $\sigma$ (\cref{sec:formula-target}).
Distinguishing the identity from $\sigma$ therefore gives the output bit $f(x)$.
The product length can still grow exponentially in $D$, but every permutation acts on just five elements.
Our goal is to preserve this constant dimension throughout the recursion.

The main idea of Part~III is to generalize the catalytic identity from Part~II.
For an input $x$, recall that we sought a function $q_x$ satisfying
\[
    q_x(Y)\oplus q_x(Y+v_x)=f(x)
\]
for every mask $Y$.
We now allow an arbitrary input-dependent bijection $\Phi_x$ to take the place of the additive shift.
We thus seek an identity of the form
\[
    q_x(Y)\oplus q_x(\Phi_x(Y))=f(x).
\]

To see why this helps, consider an arbitrary product of $N$ permutations in $A_5$.
For each output bit, \cref{lem:two-products} constructs a word of length $L=\mO(N)$ with product $P$.
This product is $1$ for bit zero and a fixed involution $\tau$ for bit one.
Left multiplication by $\tau$ partitions $A_5$ into pairs $\{g,\tau g\}$.
Assign opposite bits to the two elements of each pair using a function $\gamma$.
Then for every $g\in A_5$,
\[
    \gamma(g)\oplus\gamma(Pg)=[P=\tau].
\]
This already gives a catalytic identity.
However, applying the transformation $g\mapsto Pg$ requires computing the very product we wish to simplify.

The main insight is to replace the single mask $g$ by a square array $Y$ of permutations.
We pad this word with identities to length $t^2$, where $t=\lceil\sqrt L\rceil$.
Write $B(Y)$ for the product down the first column.
In~\cref{lem:group-array}, we construct a bijection $\Phi_x$ satisfying
\[
    B(\Phi_x(Y))=P\,B(Y).
\]
Both $\Phi_x$ and its inverse require only parallel products of length $\mO(\sqrt N)$.
Taking $q_x(Y)=\gamma(B(Y))$ gives the desired catalytic identity.

To exploit this identity, we prepare a uniform superposition of masks and coherently compare the forward and inverse transformations.
In both branches, we apply the phase $(-1)^{q_x(Y)}$ to the initial mask.
One branch writes the pair $(Y,\Phi_x(Y))$ and the other writes $(\Phi_x^{-1}(Y),Y)$.
Since $\Phi_x$ is a bijection, both branches range over exactly the same pairs.
For each pair the relative sign is $(-1)^{[P=\tau]}$, independent of the mask.
A Hadamard on the qubit selecting the branch therefore recovers the answer with certainty.

\Cref{lem:retained-product} implements this comparison in one classical oracle layer, retaining auxiliary workspace.
In~\cref{prop:three-oracle-layers}, we erase the old column prefixes while computing the new ones.
This gives three successive classical oracle layers, each evaluating products of length $\mO(N^{1/4})$~(\cref{fig:array-oracle-layers}).
All factors still belong to $A_5$.

The recursion closes because three classical oracle layers suffice to take a fourth root of the product length.
For fixed $j$, expanding the recursion $j$ times gives $3^j$ classical oracle layers with products of length $\mO(N^{1/4^j})$.
We now apply the repeated compression passes of~\cref{lem:sharper-collapse}, each using just one matrix round.
Compressing the expanded circuit back to constant depth raises the width to a power of $\mO(3^j j^2)$.
This grows more slowly than $4^j$.
For sufficiently large constant $j$, the shorter products therefore save more in width than compression costs.
This closes the induction at polynomial width in $N$~(\cref{lem:permutation-budget}).
Substituting $N=2^{\mO(D)}$ gives the constant-depth implementation of~\cref{cor:linear-compression} with width
\[
    \boxed{\poly(n)\,2^{\mO(D)}}.
\]

\subsubsection*{Two remaining ingredients in the proof of~\cref{thm:full-equality}}

\paragraph{Uniform superpositions over $A_5$.}
Since $|A_5|=60$ is not a power of two, Hadamards alone cannot prepare a uniform superposition over $A_5$.
\Cref{lem:group-sampler} quantifies the amplitude lost when we replace these preparations by finite samplers.
In~\cref{sec:group-repair}, we restore this amplitude in one step of oblivious amplitude amplification.
The required zero test comes from Part~II via~\cref{lem:independent-zero}.
In~\cref{sec:full-permutation}, we combine these ingredients to prove~\cref{thm:permutation-product}.

\paragraph{Arbitrary one-qubit gates.}
\Cref{sec:inject-angle} shows how to inject a single rotation.
We prepare the angle states in parallel and schedule retries as the inputs become available~(\cref{sec:rotation-clock}).
\Cref{sec:rotation-horizon} shows that all gates finish within $\mO(D+\log n)$ ticks with probability at least $3/4$.
In~\cref{sec:angle-erase}, we erase the successful histories to obtain the rotation block of~\cref{lem:rotation-block}.
Finally, we apply one amplification step and compress the intervening Clifford+$T$ circuits via~\cref{cor:linear-compression}.

\subsection{Acknowledgments}

We thank Junjie Chen for pointing out the relation between $\NISQ$ and $\BPP^{\mathsf{QNC}^0_f}$.
We thank Natalie Parham for observing that our method prepares quantum double ground states in constant measurement depth.
We also thank Armando Bellante and Francisca Vasconcelos for insightful discussions about the construction.
FS was supported by the Dutch Ministry of Economic Affairs and Climate Policy (EZK), as part of the Quantum Delta NL program, and the project Divide and Quantum `D\&Q' NWA.1389.20.241 of the program `NWA-ORC', which is partly funded by the Dutch Research Council (NWO).
MF acknowledges funding from the Quantum Software Consortium.
\section{Preliminaries}\label{sec:prelims}

In this section we fix the circuit model and collect the tools from earlier work that the construction builds on; most of it is taken from~\cite{fs26}.

\subsection{Notation}
Let $[n] := \{1,\dots,n\}$, and write $\F_2 = \{0,1\}$ with addition $\oplus$ (or $+$ when working over $\F_2$).
For any register $W$ of qubits, we write $\ket{0}_W := \ket{0}^{\otimes |W|}$ and $\ket{+}_W := \ket{+}^{\otimes |W|}$.
Circuit diagrams are read from left to right, whereas operator products act from right to left; unless stated otherwise, unitary identities hold up to global phase.
All logarithms are to base two. The iterated logarithm $\log^* x$ is the least $j\ge0$ such that applying $\log$ to $x$ exactly $j$ times gives a value of at most one. We write
\[
    L(x) := 4^{\log^* x} .
\]
Inside asymptotic bounds we treat logarithms as clamped below at $1$ (writing $\log x$ for $\max\{1,\log x\}$, and similarly for $\log\log x$), and treat depth, size, and width parameters as at least $1$ (or at least $2$ when they appear as the base of an asymptotic exponential).
A \emph{word} is an ordered list $M=(M_0,\dots,M_{k-1})$ of binary $w\times w$ matrices. Its \emph{length} is $k$, its \emph{dimension} is $w$, and its product is $B(M) := M_0M_1\cdots M_{k-1}$ over $\F_2$.

\subsection{Computational model}\label{sec:model}

\begin{definition}[Pauli matrices]\label{def:pauli}
The Pauli matrices are
\[
    I = \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix},\qquad
    X = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix},\qquad
    Y = \begin{pmatrix} 0 & -i \\ i & 0 \end{pmatrix},\qquad
    Z = \begin{pmatrix} 1 & 0 \\ 0 & -1 \end{pmatrix}.
\]
They satisfy $XZ=-ZX$ and $Y=iXZ$.
For $a,b\in\F_2^n$ we write $X^aZ^b := X^{a_1}Z^{b_1}\otimes\cdots\otimes X^{a_n}Z^{b_n}$.
The $n$-qubit Pauli group is $\mathcal{P}_n := \{i^k X^aZ^b : k\in\{0,1,2,3\},\ a,b\in\F_2^n\}$.
Up to phase, a Pauli operator is fixed by its binary label $(a,b)\in\F_2^{2n}$.
The Clifford group is the set of $n$-qubit unitaries $C$ with $C\mathcal{P}_nC^\dagger=\mathcal{P}_n$.
\end{definition}

\begin{definition}[Symplectic representation and spread]\label{def:spread}
Conjugation by an $n$-qubit Clifford unitary $C$ acts linearly on Pauli labels via a binary symplectic matrix $M_C \in \F_2^{2n\times 2n}$~\cite{ddm03,ag04}: for every $a,b \in \F_2^n$, we have $C X^a Z^b C^\dagger \propto X^{a'} Z^{b'}$ with $(a',b')^T = M_C (a,b)^T$.
The \emph{spread} $\ell$ of $C$ is the maximum Hamming weight of a row or column of $M_C$ (so $1 \le \ell \le 2n$; cf.~\cite{girish}), measuring how many Pauli coordinates can influence, or be influenced by, a single coordinate under conjugation by $C$.
\end{definition}

\begin{definition}[Clifford+$T$ gate set]\label{def:cliffordT}
The Clifford+$T$ gate set $\mathcal{G}_{\mathrm{CT}}$ consists of the gates $H$, $S$, $T$ and $\CNOT$, with
\[
    H = \frac{1}{\sqrt2}\begin{pmatrix} 1 & 1 \\ 1 & -1 \end{pmatrix},\qquad
    S = \begin{pmatrix} 1 & 0 \\ 0 & i \end{pmatrix},\qquad
    T = \begin{pmatrix} 1 & 0 \\ 0 & e^{i\pi/4} \end{pmatrix},
\]
and $\CNOT\ket{a,b} = \ket{a,\,b\oplus a}$ for $a,b \in \{0,1\}$.
The gates $H$, $S$, and $\CNOT$ generate the Clifford group up to global phase.
Adding $T$ gives a universal gate set.
Every gate in $\mathcal{G}_{\mathrm{CT}}$ acts on at most two qubits.
For $k \ge 1$, we also write $C_k Z$ for the $k$-qubit multi-controlled phase gate $C_k Z\ket{x_1,\dots,x_k} = (-1)^{x_1\cdots x_k}\ket{x_1,\dots,x_k}$ (so $C_1 Z = Z$, $C_2 Z = CZ$, and $C_3 Z = CCZ$; note that $C_k Z$ acts on $k$ qubits in total, whereas $\TOF_k$ below acts on $k+1$ qubits).
\end{definition}

\begin{definition}[Quantum circuit]\label{def:circuit}
Fix a gate set $\mathcal{G}$.
A quantum circuit $C$ over $\mathcal{G}$ on $n$ data (input) qubits and $w_{\mathrm{aux}}$ auxiliary qubits is a sequence of layers $L_1,\dots,L_D$ acting on $n+w_{\mathrm{aux}}$ qubits, where the $w_{\mathrm{aux}}$ auxiliary qubits are initialized in $\ket{0}$.
Each layer $L_j$ is a set of gates from $\mathcal{G}$ that act on pairwise disjoint qubits.
The circuit implements the unitary
\[
    U_C = U_{L_D}\cdots U_{L_2}U_{L_1}, \qquad U_{L_j} = \bigotimes_{g\in L_j} g ,
\]
so $L_1$ acts first.
The \emph{depth} of $C$ is $D$, the \emph{width} is $\Wd = n + w_{\mathrm{aux}}$, and the \emph{size} is the total number of gates.
A circuit family has \emph{bounded arity} if there is a fixed constant $k$ such that every gate acts on at most $k$ qubits.
Unless we say otherwise, two-qubit gates may act on every pair of qubits (all-to-all connectivity).
\end{definition}

\begin{definition}[Clean implementation]\label{def:clean}
A circuit $C$ on $n$ data qubits and $w_{\mathrm{aux}}$ auxiliary qubits \emph{cleanly implements} an $n$-qubit unitary $U$ if there is a global phase $e^{i\phi}$ such that
\[
    U_C\bigl(\ket{\psi}\otimes\ket{0^{w_{\mathrm{aux}}}}\bigr) = e^{i\phi}\bigl(U\ket{\psi}\bigr)\otimes\ket{0^{w_{\mathrm{aux}}}}
\]
for every $n$-qubit state $\ket{\psi}$.
By linearity, the same relation holds when $\ket{\psi}$ is entangled with an arbitrary reference system.
\end{definition}

In this work we simulate bounded-arity circuits using much shallower circuits with access to unbounded fanout gates.

\begin{definition}[Fanout gate]\label{def:fanout}
For $k\ge1$, the fanout gate $\FO_k$ acts on one control qubit and $k$ target qubits as
\[
    \FO_k\ket{b,y_1,\dots,y_k} = \ket{b,\,y_1\oplus b,\dots,\,y_k\oplus b}, \qquad b,y_i\in\{0,1\} \text{ for } i \in [k],
\]
and is counted as a single depth-$1$ gate for every $k \ge 1$.
We write $\FO$ when $k$ is clear from context.
The gate equals a product of $k$ $\CNOT$ gates with distinct targets and a shared control, and is therefore a Clifford unitary.
\end{definition}

\begin{remark}[Fanout and parity]\label{rem:fanout-parity}
Fanout is equal to parity up to local Hadamards.
Let $\mathsf{PARITY}_k\ket{b,y_1,\dots,y_k} = \ket{b\oplus y_1\oplus\cdots\oplus y_k,\,y_1,\dots,y_k}$.
Then
\[
    H^{\otimes(k+1)}\,\FO_k\,H^{\otimes(k+1)} = \mathsf{PARITY}_k .
\]
The reason is that Hadamards on both qubits reverse a $\CNOT$: $(H\otimes H)\,\CNOT_{1\to2}\,(H\otimes H) = \CNOT_{2\to1}$.
So the $k$ outgoing $\CNOT$ gates from the control become $k$ incoming $\CNOT$ gates into it, which add the parity of the targets to the first qubit.
Hence a constant-depth circuit with fanout computes parity in constant depth, and the converse also holds~\cite{moore99,hs}.
\end{remark}

\begin{definition}[Shallow quantum circuit classes]\label{def:qnc0f-w}
For $k\ge 1$, the \emph{generalized Toffoli gate} $\TOF_k$ and the \emph{threshold gate} $\mathsf{TH}_{k,t}$ ($0\le t\le k$) act on $k$ controls and one target by
\begin{align*}
    \TOF_k\ket{x_1,\dots,x_k,y} &= \ket{x_1,\dots,x_k,\,y\oplus x_1\cdots x_k}, \\
    \mathsf{TH}_{k,t}\ket{x_1,\dots,x_k,y} &= \ket{x_1,\dots,x_k,\,y\oplus\bigl[\textstyle\sum_{j=1}^k x_j \ge t\bigr]} ;
\end{align*}
both are counted as single depth-$1$ gates for every $k$.

For an integer $i\ge 0$, the class $\QNC^i$ consists of all unitary families $\{U_n\}$ admitting clean implementations (\cref{def:clean}) of polynomial width and depth $\mO(\log^i n)$ over arbitrary one-qubit gates and $\CNOT$ (in particular, $\QNCone$ has depth $\mO(\log n)$).
Allowing unbounded fanout $\FO_k$ gives $\QNC^i_f$; additionally allowing generalized Toffoli gates $\TOF_k$ or threshold gates $\mathsf{TH}_{k,t}$ gives $\mathsf{QAC}^i_f$ and $\QTC^i_f$, respectively (while $\QACz$ and $\mathsf{QTC}^i$ allow $\TOF_k$ and $\mathsf{TH}_{k,t}$ without $\FO_k$).
To track non-polynomial width at constant depth, we write $\QNCzf[w]$ for clean constant-depth fanout implementations of total width $\mO(w(n))$, so that $\QNCzf = \bigcup_{c\ge 1}\QNCzf[n^c]$ (and similarly for $\QACzf[w]$).
When restricting to the fixed Clifford+$T$ gate set $\ctG$ of~\cref{def:cliffordT}, we write $\ctLog$ and $\ctFan$ for the corresponding polynomial-width classes of logarithmic depth over $\ctG$ and constant depth over $\ctG\cup\{\FO\}$.
By default, all of these circuit classes are nonuniform.
\end{definition}

\begin{remark}
In the exact setting, the constant-depth classes $\QNCzf$, $\QACzf$, $\mathsf{QTC}^0$, and $\QTCzf$ coincide~\cite{tt,gm25,gmw26tc}.
The constructions in~\cref{cor:correction-width,cor:linear-compression} use only the fixed gate set $\ctG\cup\{\FO\}$.
\Cref{thm:full-equality} allows arbitrary one-qubit gates on both sides.
\end{remark}

\subsection{Parallel gates with fanout}\label{sec:parallel}

Building on early results showing that fanout adds parity and modular counting to shallow quantum circuits~\cite{moore99,ghmp02}, H{\o}yer and \v{S}palek~\cite{hs} showed that fanout lets commuting gates act at the same time.
This is one of the main tools that turns a sequence of gates into constant depth.

\begin{lemma}[{Parallelization~\cite[Theorem 3.2]{hs}, as stated in~\cite[Lemma 2.8]{bfln}}]\label{lem:hs-parallel}
Let $U_1,\dots,U_m$ be pairwise commuting gates on the same $k$ qubits.
Let $V$ be a unitary that diagonalizes all of them, so $U_i = V D_i V^\dagger$ with $D_i$ diagonal.
Let $U_i^{x_i}$ be $U_i$ controlled by a qubit $\ket{x_i}$, where the $m$ control qubits are pairwise distinct and disjoint from the $k$ target qubits.
Then a circuit with fanout gates applies $\prod_{i=1}^m U_i^{x_i}$ with
\begin{align*}
    \operatorname{depth} &\le \max_i \operatorname{depth}(U_i^{x_i}) + 4\,\operatorname{depth}(V) + 2, \\
    \operatorname{size}  &\le \textstyle\sum_i \operatorname{size}(U_i^{x_i}) + (2m+2)\,\operatorname{size}(V) + 2k,
\end{align*}
and $(m-1)k$ clean auxiliary qubits.
\end{lemma}

\begin{corollary}[{Parallel bounded-degree phase gates~\cite{fs26}}]\label{cor:parallel-phases}
Let $g_1,\dots,g_m$ be diagonal gates on $n$ qubits.
Gate $g_j$ acts on a set $S_j\subseteq[n]$ with $|S_j|\le k$, and has a clean circuit of depth at most $h$ using at most $a_0$ clean internal auxiliary qubits.
Then a circuit with fanout applies $\prod_{j=1}^m g_j$ in depth $h+2$ with at most $(k+a_0)m$ clean auxiliary qubits.
\end{corollary}

\noindent The proof fans out every wire once per gate that uses it, applies all gates on disjoint copies, and undoes the fanout.
We use the corollary for binary phases $(-1)^{p(x)}$ with $p\in\F_2[x]$ of degree at most three. Each monomial is a $Z$, $CZ$ or $CCZ$ gate, and these have exact constant-depth Clifford+$T$ circuits without extra workspace~\cite{selinger13}.
In the same way a sum of bounded-degree monomials can be added into a target qubit in constant depth: compute the monomials on copies, take their parity (\cref{rem:fanout-parity}), and undo the copies.

\subsection{Teleportation and the Pauli frame}\label{sec:pauli-frame}
Throughout Parts~I--III (except when relating to measurement-based models in~\cref{sec:measurement-depth,sec:topological-shots}), we perform all measurements coherently rather than destructively: a readout in the $X$ basis is simply a Hadamard gate whose outcome remains on the wire as a computational-basis \emph{record}, and later gates use record qubits as controls.
A record is \emph{supported} if it has nonzero amplitude.
Whenever we speak of ``measuring'' a qubit in the Bell or $X$ basis below, we mean this coherent readout.

We use the Bell basis $\{(X^xZ^z\otimes I)\ket{\Phi^+}\}_{x,z\in\{0,1\}}$, with $\ket{\Phi^+}=(\ket{00}+\ket{11})/\sqrt2$.
Measure an input qubit $\ket\psi$ and one half of $\ket{\Phi^+}$ in this basis.
On outcome $(x,z)$ the other half is in the state $X^xZ^z\ket\psi$.
The Pauli $X^xZ^z$ is the \emph{byproduct}. A Pauli byproduct does not need to be corrected at once.
For an $n$-qubit state, we record the byproducts in a \emph{Pauli frame}: a vector $f=(f_x,f_z)\in\F_2^{2n}$ such that the physical state on the qubits is $X^{f_x}Z^{f_z}\ket\psi$, where $\ket\psi$ is the ideal logical state.

Quantum teleportation~\cite{bbcjpw} moves an unknown state using one Bell pair and a Bell measurement.
Gottesman and Chuang~\cite{gc} showed that teleporting through a pre-prepared Choi state applies a gate $U$ offline, leaving the state $UP\ket\psi = (UPU^\dagger)U\ket\psi$ (so the output byproduct $UPU^\dagger$ is again a Pauli when $U$ is Clifford).

\begin{lemma}[Gate teleportation~\cite{gc}]\label{lem:gate-teleport}
Let $U$ act on $k$ qubits, and let $\ket\psi$ be a $k$-qubit input state (possibly entangled with a reference).
Prepare the Choi state $(I\otimes U)\ket{\Phi^+}^{\otimes k}$ and Bell-measure each input qubit with the matching qubit of the first half.
On outcome $P=\bigotimes_{i=1}^k X^{x_i}Z^{z_i}$, the second half is in the state (up to global phase)
\[
    U P\ket{\psi} = \bigl(UPU^\dagger\bigr)\, U\ket{\psi}.
\]
\end{lemma}

Applying this to two consecutive gates $U_1, U_2$ lets them act in parallel: apply $U_1$ to $\ket\psi$ and $U_2$ to the second half of a Bell pair simultaneously, then Bell-measure the output of $U_1$ with the first half of the pair.
On outcome $P = X^x Z^z$ this yields
\[
    \bigl(\bra{\Phi^+}(P^\dagger\otimes I)\otimes I\bigr)\bigl(U_1\otimes I\otimes U_2\bigr)\ket{\psi}\ket{\Phi^+}
    = \frac12\, U_2\, P^\dagger\, U_1\ket{\psi} = \frac12\,(-1)^{xz}\, U_2\, P\, U_1\ket{\psi},
\]
effectively teleporting the state \emph{back in time} into $U_2$ (with $U_1=I$ recovering \cref{lem:gate-teleport}).

Iterating the same trick across all layers of a depth-$D$ circuit $C = L_D\cdots L_1$ on $n$ qubits flattens the circuit into a single parallel layer of gates followed by one layer of Bell measurements on $n+2n(D-1)$ qubits~\cite{td04,jozsa06,bfln}.
Specifically, we apply $L_1$ to the input, apply each $L_j$ ($j\ge 2$) to the second halves of $n$ Bell pairs, and Bell-measure the output of $L_j$ with the first halves for $L_{j+1}$.
The output state is
\[
    L_D\,P_{D-1}\,L_{D-1}\cdots P_2\,L_2\,P_1\,L_1\ket\psi ,
\]
where $P_j=\bigotimes_{i} X^{x_{j,i}}Z^{z_{j,i}}$ collects the outcomes of the $j$-th column of Bell measurements.

\paragraph{Clifford layers.}
If every layer $L_j$ is Clifford, each Pauli byproduct commutes past subsequent layers to the end:
\[
    L_D\,P_{D-1}\cdots P_1\,L_1\ket\psi = i^{k(r)}\,P_{\rm fin}\,L_D\cdots L_1\ket\psi ,
\]
where $k(r)\in\{0,1,2,3\}$ depends only on the vector $r$ of Bell outcomes and $P_{\rm fin} = X^{f_x}Z^{f_z}$ is tracked in the Pauli frame $f = (f_x, f_z)$.
Since conjugating a Pauli by a Clifford acts linearly on its binary label and multiplying Paulis adds labels, the final frame is a linear function $f = M r$ over $\F_2$, where $M \in \F_2^{2n\times 2n(D-1)}$ depends only on the circuit.
Each entry of $f$ is a parity of outcomes, which fanout computes in constant depth (\cref{rem:fanout-parity,lem:hs-parallel}).

\begin{lemma}[Clean Clifford circuits]\label{lem:clean-clifford}
Every $n$-qubit Clifford has a clean constant-depth implementation of polynomial width over $\{H,S,\CNOT,\FO\}$.
\end{lemma}

\begin{proof}
The Pauli frame tells us how to restore the data~\cite{rbb,td04,jozsa06,bkp}; for a clean implementation we also need to track phases and erase the Bell records.
Choose a polynomial-size Clifford decomposition~\cite{ag04} and teleport between its layers as above.
In the circuit implementation of each Bell measurement, applying $(H\otimes I)\CNOT$ to an input qubit $\ket u$ and the first half of $\ket{\Phi^+}$ produces output bits $(z,x)$ together with the unnormalized state $\tfrac12(-1)^{zu}\ket{u\oplus x} = \tfrac12 X^x Z^z \ket u$ on the second half.
(This differs from the Bell-bra convention $P^\dagger = Z^z X^x$ above by the phase $(-1)^{xz}$, i.e., a $CZ$ gate on the records; we use the circuit convention throughout this proof.)
Commuting each individual $X$ and $Z$ byproduct through the remaining Clifford layers while preserving their order in the operator product gives, on a record $r\in\F_2^m$, the branch operator
\[
    2^{-m/2} Q_1^{r_1}\cdots Q_m^{r_m} C,\qquad
    Q_i=i^{t_i} X^{a_i}Z^{b_i},
\]
where $C$ is the target Clifford, each $Q_i$ is a fixed Pauli, and the indices follow product order (so $Q_m$ acts first).

Moving all $Z$ factors to the right past the $X$ factors yields
\[
    Q_1^{r_1}\cdots Q_m^{r_m}
    =i^{\sum_i t_i r_i}
     (-1)^{\sum_{i<j}(b_i\cdot a_j)r_i r_j}
     X^{\bigoplus_i r_i a_i} Z^{\bigoplus_i r_i b_i}.
\]
We compute the two parity vectors into auxiliary qubits, apply the $X$ correction followed by the $Z$ correction (which cancels $X^{\bigoplus_i r_i a_i} Z^{\bigoplus_i r_i b_i}$ without introducing an extra sign), and uncompute both parity vectors.
Finally, we cancel the scalar phases using $S^{-t_i}$ gates and at most $\binom{m}{2}$ $CZ$ gates on the record qubits, all in parallel by~\cref{cor:parallel-phases}.
Every record string $r\in\F_2^m$ now carries the uniform amplitude $2^{-m/2}$, so a single layer of Hadamards returns the record register to $\ket{0^m}$.
\end{proof}

\paragraph{Non-Clifford $T$ layers.}
With $\omega=e^{i\pi/4}$, a $T$ gate acts on a Pauli frame as
\[
    T\,X^{f_x}Z^{f_z} = \omega^{-f_x}\,S^{f_x}\,X^{f_x}Z^{f_z}\,T .
\]
So an $X$ byproduct before a $T$ gate produces a non-Pauli Clifford error $S^{f_x}$.
The bit $f_x$ depends on earlier measurement outcomes, and $S$ does not commute past the later non-diagonal layers. It cannot join the Pauli frame, and ordinarily it forces a new round of adaptivity at every $T$ layer.
We discuss this in detail in \cref{sec:teleport-layers}. Removing these errors without adaptivity is the task of \cref{part:reduction}.

\clearpage
\part{Flattening the quantum circuit}\label{part:reduction}

\section{Reducing Clifford+\texorpdfstring{$T$}{T} circuits to classical functions}\label{sec:reduction-overview}
The current presentation of this section assumes familiarity with Sections~3 and~4 of~\cite{fs26}, in particular gate teleportation and graph-state computation (the final derivation of Section~4 in~\cite{fs26} is not used here).
In a future version, the authors intend to integrate both derivations directly to give a clearer overall explanation.

In this part we rewrite a depth-$D$ Clifford+$T$ circuit as constant-depth layers around one classical permutation, combining gate teleportation, graph-state computation, and ideas from the garden-hose model of non-local quantum computation (NLQC)~\cite{bfss}.
Following~\cite{fs26}, we teleport between all layers so that every layer acts in parallel, but we replace the rail-swap gadget of~\cite{fs26} (which required high-degree monomials and a catalyst state) with a graph-state gadget whose switched edges depend linearly on earlier records.
By $ZH=HX$, all switches commute past the readout Hadamards at once, collapsing the entire Hadamard--diagonal chain into a single quadratic basis permutation $U_F$.
\Cref{thm:reduction} states this precisely.

\begin{theorem}[Reduction to classical functions]\label{thm:reduction}
Let $U=C_dT_d C_{d-1}\cdots T_1 C_0$ be an $n$-qubit circuit in which each $T_j$ is a layer of $T$ gates and each Clifford $C_j$ has spread at most $\ell\ge 2$.
Then there exist a readout register of $M$ qubits, a triangular quadratic permutation $F$ of $\F_2^M$, and a readout-controlled Pauli correction $F_{\rm out}$ such that
\begin{equation}\label{eq:circuit-uf}
    F_{\rm out}\,H^{\otimes M}\,U_F\,D_{\rm fix}\,V_{\rm layers}
    \ket\psi\ket{0\cdots0}
    = U\ket\psi\otimes\ket\eta .
\end{equation}
Here $U_F\ket x=\ket{F(x)}$, the Hadamard layer $H^{\otimes M}$ acts on the readout register, $\ket\eta$ is independent of $\ket\psi$, and both the preparation $V_{\rm layers}$ and the diagonal layer $D_{\rm fix}$ have constant depth over $\{H,S,T,\CNOT,\FO\}$.

Excluding uncomputation, the forward circuit uses two \emph{classical oracle layers}.
The first evaluates $F^{-1}$ and the second evaluates the final Pauli frame.
Each layer evaluates its output bits coherently in parallel.
Every output bit admits a binary XOR-AND formula of size $\ell^{\mO(d+1)}$ and multiplicative depth $\mO(d+1)$.
The \emph{multiplicative depth} counts the maximum number of AND gates on a root-to-leaf path.

Moreover, $U$ admits an exact clean implementation using a constant number of classical oracle layers, including uncomputation.
Each layer uses clean XOR oracles.
The same formula bounds hold for every requested bit.
The circuit restores all auxiliary qubits to $\ket0$ and uses constant additional depth.
Both the number of requested bits and the total width outside the oracles are at most $\poly(n,d)\,\ell^{\mO(d+1)}$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \draw[wire] (0,0) node[left,lbl] {$\ket\psi$} -- (11,0) node[right,lbl] {$U\ket\psi$};
  \draw[wire] (0,-1.25) node[left,lbl] {$\ket{0^M}$} -- (11,-1.25) node[right,lbl] {$\ket\eta$};
  \foreach \pos/\name in {1.2/{V_{\rm layers}},3.35/{D_{\rm fix}}} {
    \node[gate,minimum height=19mm,minimum width=17mm] at (\pos,-.625) {$\name$};
  }
  \node[gate,fill=qpinklight!60,minimum width=12mm] at (5.45,-1.25) {$U_F$};
  \node[gate,minimum width=14mm] at (7.75,-1.25) {$H^{\otimes M}$};
  \draw[wire] (9.94,-1.25) node[ctrl] {} -- (9.94,0);
  \node[gate,fill=qpinklight!60,minimum width=16mm] at (9.94,0) {$F_{\rm out}$};
  \foreach \pos/\name in {4.5/x,6.56/{F(x)},9.18/r}
    \node[lbl,above] at (\pos,-1.25) {$\name$};
\end{tikzpicture}
\caption{The reduced circuit before cleanup, with time running from left to right.
The two shaded blocks evaluate classical functions coherently: the first implements $U_F$ (erasing the old label $x$ via $F^{-1}$), and the second removes the final Pauli frame determined by the readout $r$.
The bottom wire retains the readout register in superposition until the cleanup step.}
\label{fig:flat-readout}
\end{figure}

For a bounded-arity circuit of ordinary depth $D$, taking $d=\mO(D)$ and $\ell=\mO(1)$ means that a polynomial-width oracle per formula immediately yields total width $\poly(n)\,2^{\mO(D)}$.
With fanout, the spread $\ell$ can grow with the circuit width.
The multiplicative depth bound keeps the product length in~\cref{lem:formula-product} independent of $\ell$.
To prove~\cref{thm:reduction}, we construct path graphs for the frame bits and collapse their switches into $U_F$.
We then bound the formulas for both oracles and erase $\ket\eta$ in~\cref{sec:cleaning}.

\subsection{Teleporting the layers}\label{sec:teleport-layers}
Write the circuit as $U=C_d\,T_d\,C_{d-1}\cdots T_1\,C_0$, where every $C_j$ is a Clifford circuit of spread at most $\ell$ and every $T_j$ is a layer of $T$ gates on some of the wires.
Teleporting between consecutive layers as in~\cref{sec:pauli-frame} lets every layer act on its own register at the same time.
The price is the Pauli frame: when the state reaches layer $T_j$, each wire carries an extra Pauli operator $X^{f_x}Z^{f_z}$, where the bits $f_x$ and $f_z$ depend on earlier records.

\paragraph{Why a $T$ gate needs an $S$ correction.}
Look at one wire with frame $X^{f_x}Z^{f_z}$ in front of a $T$ gate.
The $Z$ part is harmless, because $T$ is diagonal and commutes with $Z$.
The $X$ part is not: $TX=\omega^{-1}SXT$ with $\omega=e^{i\pi/4}$. Together,
\begin{equation}\label{eq:t-frame}
    T\,X^{f_x}Z^{f_z}=\omega^{-f_x}\,S^{f_x}\,X^{f_x}Z^{f_z}\,T .
\end{equation}
So the $T$ gate is applied correctly, the frame $X^{f_x}Z^{f_z}$ passes through unchanged, and one extra gate $S^{f_x}$ appears. The scalar $\omega^{-f_x}$ depends only on the records.
Three properties of $S^{f_x}$ explain why it cannot be deferred like a Pauli error:
\begin{enumerate}
    \item \emph{It is not a Pauli.} The frame can only hold Pauli operators, so $S^{f_x}$ cannot be added to it and postponed to the end.
    \item \emph{It cannot wait.} The next Clifford layer $C_j$ turns $S^{f_x}$ into $C_jS^{f_x}C_j^\dagger$, which is generally no longer diagonal, and commuting a non-diagonal Clifford past a later $T$ gate leaves the Clifford group. Thus $S^{f_x}$ must be canceled directly behind its $T$ gate by applying $S^{\dagger f_x}$.
    \item \emph{It depends on the past.} The bit $f_x$ is known only after the earlier records are known. Applying $S^{\dagger f_x}$ as a classically controlled gate costs one round of adaptivity per layer of $T$ gates, which is depth $\mO(d)$.
\end{enumerate}

\paragraph{Why the bit $f_x$ is not simple.}
For a Clifford circuit the frame is a linear function of the records (\cref{sec:pauli-frame}), and fanout computes it in constant depth.
With $T$ gates this fails: the non-adaptive correction gadget in~\cref{sec:phase-correction} removes $S^{f_x}$ at the cost of a new Pauli error $Z^\beta$, where $\beta$ contains a product of $f_x$ with a polynomial $\delta$ that is linear in fresh gadget records.
The next Clifford layer mixes $\beta$ into the $X$ frame of at most $\ell$ wires, where it controls the next $S$ correction.
As a result, the frame bit at layer $j$ is a polynomial in the records whose total degree can grow exponentially ($2^{\mO(j)}$ after $j$ layers), while the number of records it depends on grows by a factor $\ell^{\mO(1)}$ per layer.

\paragraph{Describing $f_x$ instead of computing it.}
We need a gadget that applies $S^{\dagger f_x}$ when $f_x$ is a known function of earlier records whose value is not yet available.
Whereas~\cite{fs26} relays that value from layer to layer in a chain, here we wire the gadget directly from a description of the function: a graph in which $f_x$ is a path parity (\cref{sec:paths}), which the gadget of~\cref{sec:phase-correction} reads directly.

\subsection{Paths for Pauli corrections}\label{sec:paths}
\paragraph{Why parities of ANDs.}
Every frame bit is a polynomial over $\F_2$ in the records, that is, a parity of ANDs.
Behind a Clifford circuit it is linear, for example $f_1=r_1\oplus r_2$ for two Bell records.
Correcting the first $T$ layer leaves $Z^{\beta_1}$, where $\beta_1$ contains a product $f_1\cdot\delta_1$ (\cref{lem:path-gadget}).
Although $\delta_1$ is linear in the fresh records introduced by the gadget, its coefficients depend on earlier records (for instance, a path traversing the $r_1$ edge produces a term $r_1 n'_a$ for a fresh record $n'_a$), so $f_1\cdot\delta_1$ already contains cubic terms such as $r_1 r_2 n'_a$ in the combined records.
The next Clifford layer XORs $\beta_1$ into the $X$ frame of the next $T$ gate, so each layer multiplies again; because the longest path roughly doubles per layer (\cref{lem:graph-sizes}), the total degree can grow as $2^{\mO(j)}$ after $j$ layers.
Written out explicitly as a parity of ANDs, multiplying two polynomials squares the number of monomials in the worst case, causing the monomial count to grow doubly exponentially with the number of layers.
We therefore represent each frame bit as a graph, where taking a product costs only the sum of the sizes.

\begin{definition}[Path graph]\label{def:path-graph}
A \emph{path graph} is a directed acyclic graph with a source $s$, a sink $t$, and a label on every edge. A \emph{fixed} edge has the label $1$. A \emph{variable} edge has one record bit as its label.
The \emph{weight} of a path is the product of its labels.
The graph \emph{computes} the bit
\[
    f_x=\sum_{\text{paths }\pi\text{ from }s\text{ to }t}\ \prod_{e\in\pi}\mathrm{label}(e)\pmod 2 ,
\]
which we call its \emph{path parity}.
\end{definition}

A path counts only if all its variable edges carry the value one. So $f_x$ is the parity of the number of open paths from $s$ to $t$.
Three rules build a path graph for every polynomial in the records (\cref{fig:path-rules}).
\begin{enumerate}
    \item \emph{A bit.} The record bit $r$ is one variable edge from $s$ to $t$. The constant zero is two vertices without an edge, and the constant one is a single fixed edge.
    \item \emph{XOR.} For $g_1\oplus\dots\oplus g_q$, take disjoint copies of the graphs of the $g_i$. Add a new source with a fixed edge to every old source, and a new sink with a fixed edge from every old sink. A path chooses one branch, so the path parities add.
    \item \emph{Product.} For $g_1\cdot g_2$, add one fixed edge from the sink of the first graph to the source of the second. A path from $s$ to $t$ is a path of the first graph followed by a path of the second, so the path parities multiply.
\end{enumerate}
We never identify two vertices. If a record bit occurs twice in a polynomial, it gets two edges. This has a consequence that we need later: every vertex is an endpoint of at most one variable edge.
Two numbers measure a path graph: its number of vertices $K$ and the number of edges $p$ on its longest path. An XOR adds only two edges to the longest path, however many terms it has. A product adds the two lengths and one connecting edge.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=stealth, x=1cm, y=1cm,
  v/.style={circle, draw, fill=white, inner sep=0pt, minimum size=5pt},
  st/.style={circle, draw, fill=black!75, inner sep=0pt, minimum size=5pt},
  fx/.style={->, semithick},
  vr/.style={->, very thick, red!70!black},
  blob/.style={draw, rounded corners=6pt, fill=black!6, minimum width=1.5cm, minimum height=0.6cm, inner sep=1pt, font=\small},
  lab/.style={font=\small}]
\begin{scope}
  \node[st] (s) at (0,0) {}; \node[st] (t) at (1.4,0) {};
  \draw[vr] (s) -- node[above, lab] {$r$} (t);
  \node[lab, below] at (s.south) {$s$}; \node[lab, below] at (t.south) {$t$};
  \node[lab] at (0.7,-1.5) {(a) a bit $r$};
\end{scope}
\begin{scope}[xshift=3.1cm]
  \node[st] (s) at (0,0) {}; \node[st] (t) at (3.5,0) {};
  \node[blob] (g1) at (1.75,0.75) {$g_1$};
  \node[blob] (g2) at (1.75,-0.75) {$g_2$};
  \node[v] (s1) at (g1.west) {}; \node[v] (t1) at (g1.east) {};
  \node[v] (s2) at (g2.west) {}; \node[v] (t2) at (g2.east) {};
  \draw[fx] (s) -- (s1); \draw[fx] (s) -- (s2); \draw[fx] (t1) -- (t); \draw[fx] (t2) -- (t);
  \node[lab, below] at (s.south) {$s$}; \node[lab, below] at (t.south) {$t$};
  \node[lab] at (1.75,-1.5) {(b) $g_1\oplus g_2$};
\end{scope}
\begin{scope}[xshift=8.3cm]
  \node[blob] (g1) at (0.75,0) {$g_1$};
  \node[blob] (g2) at (3.35,0) {$g_2$};
  \node[st] (s1) at (g1.west) {}; \node[v] (t1) at (g1.east) {};
  \node[v] (s2) at (g2.west) {}; \node[st] (t2) at (g2.east) {};
  \draw[fx] (t1) -- (s2);
  \node[lab, below=2pt] at (s1.south) {$s$}; \node[lab, below=2pt] at (t2.south) {$t$};
  \node[lab] at (2.05,-1.5) {(c) $g_1\cdot g_2$};
\end{scope}
\begin{scope}[yshift=-4.1cm, xshift=1.6cm]
  \node[st] (s) at (0,0) {};
  \node[v] (u1) at (2.2,0.9) {}; \node[v] (u2) at (6.6,0.9) {};
  \node[v] (u3) at (1.76,-0.9) {}; \node[v] (u4) at (3.52,-0.9) {}; \node[v] (u5) at (5.28,-0.9) {}; \node[v] (u6) at (7.04,-0.9) {};
  \node[st] (t) at (8.8,0) {};
  \draw[fx] (s) -- (u1); \draw[vr] (u1) -- node[above, lab] {$r_1$} (u2); \draw[fx] (u2) -- (t);
  \draw[fx] (s) -- (u3); \draw[vr] (u3) -- node[above, lab] {$r_2$} (u4); \draw[fx] (u4) -- (u5);
  \draw[vr] (u5) -- node[above, lab] {$r_3$} (u6); \draw[fx] (u6) -- (t);
  \node[lab, left] at (s.west) {$s$}; \node[lab, right] at (t.east) {$t$};
  \foreach \n/\l in {u1/1,u2/2} \node[lab, above=1pt] at (\n.north) {$u_\l$};
  \foreach \n/\l in {u3/3,u4/4,u5/5,u6/6} \node[lab, below=1pt] at (\n.south) {$u_\l$};
  \node[lab] at (4.4,-2.0) {(d) the graph of $f_x=r_1\oplus r_2r_3$};
\end{scope}
\end{tikzpicture}
\caption{Path graphs. Thick red edges are variable and carry a record bit; thin black edges are fixed. (a)--(c)~The three rules. (d)~The graph of $f_x=r_1\oplus r_2r_3$, built from the rules. It has $K=8$ vertices and its longest path has $p=5$ edges. The upper path is open when $r_1=1$ and the lower path is open when $r_2=r_3=1$.}
\label{fig:path-rules}
\end{figure}

\paragraph{The graph as a matrix.}
Number the vertices in a topological order. Let $A$ be the $K\times K$ adjacency matrix: $A_{ij}$ is the label of the edge from $i$ to $j$, and zero if there is no edge. So $A$ is strictly upper triangular, and its entries are constants or single record bits.
The entry $(A^j)_{s,t}$ is the parity of the open paths with exactly $j$ edges. Put
\[
    N := I+A .
\]
Because $A^{p+1}=0$, we have $N\sum_{j=0}^{p}A^j=I+A^{p+1}=I$ over $\F_2$. Hence
\begin{equation}\label{eq:f-as-inverse}
    N^{-1}=\sum_{j=0}^{p}A^j ,\qquad f_x=e_s^\top N^{-1}e_t .
\end{equation}
More generally, $(N^{-1})_{i,j}$ is the parity of the open paths from $i$ to $j$.

\subsection{Canceling a phase-gate correction}\label{sec:phase-correction}
We now show how the graph of $f_x$ cancels $S^{f_x}$. The gadget uses the matrix $N$ as a wiring diagram. It never computes $f_x$.

\paragraph{The gadget.}
Let the data qubit hold the basis value $v$ directly behind its $T$ gate.
Take two registers of $K$ qubits each, so every vertex $i$ of the graph gets two qubits, $a_i$ and $b_i$. Prepare both registers in $\ket+^{\otimes K}$, and write $a,b\in\F_2^K$ for their basis values.
The two qubits of a vertex have different jobs. The qubit $a_i$ will hold the value that flows through vertex $i$. The qubit $b_i$ is a check: its readout forces $a_i$ to equal the XOR of its open predecessors (\cref{eq:flow-rule} below).
An edge $i\to j$ couples $a_i$ to $b_j$, so the check at $j$ reads its predecessor and the direction of the edge is kept. With one qubit per vertex this would fail: a $CZ$ gate is symmetric, and every measured qubit would apply a Hadamard, so the value would switch basis at every step.
Apply the diagonal gate
\begin{equation}\label{eq:gadget-phase}
    (-1)^{a^\top N b}\cdot(-1)^{v\,b_s}\cdot i^{-a_t} .
\end{equation}
It consists of the following gates (\cref{fig:path-gadget}).
\begin{itemize}
    \item A $CZ$ gate between $a_i$ and $b_i$ for every vertex $i$. This is the identity in $N=I+A$.
    \item A $CZ$ gate between $a_i$ and $b_j$ for every fixed edge from $i$ to $j$.
    \item A $CCZ$ gate on $a_i$, $b_j$ and the record $r$ for every variable edge from $i$ to $j$ with label $r$. The record switches the edge on or off.
    \item One $CZ$ gate between the data qubit and $b_s$. This is the only gate that touches the data, and it has no switch.
    \item One gate $S^\dagger$ on $a_t$.
\end{itemize}
Then read both registers in the $X$ basis. Let $m$ be the record of the register $a$ and $n'$ the record of the register $b$.
All gates of the gadget commute, so it has constant depth by \cref{cor:parallel-phases}.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[x=1cm, y=1cm,
  q/.style={circle, draw, fill=white, inner sep=0pt, minimum size=7pt},
  pair/.style={draw=black!30, fill=black!4, rounded corners=5pt},
  cz/.style={semithick},
  idl/.style={very thick},
  sw/.style={very thick, red!70!black, densely dashed},
  lab/.style={font=\small},
  ab/.style={font=\scriptsize, text=black!60}]
\foreach \n/\x/\y/\l in {s/0/0/s, u1/2.4/1.3/u_1, u2/6.4/1.3/u_2, u3/2.0/-1.3/u_3, u4/4.0/-1.3/u_4, u5/6.0/-1.3/u_5, u6/8.0/-1.3/u_6, t/10.2/0/t} {
  \fill[pair] (\x-0.3,\y-0.45) rectangle (\x+1.1,\y+0.3);
  \node[lab] at (\x+0.4,\y+0.55) {$\l$};
  \node[q] (b\n) at (\x,\y) {};
  \node[q] (a\n) at (\x+0.8,\y) {};
  \node[ab] at (\x,\y-0.3) {$b$};
  \node[ab] at (\x+0.8,\y-0.3) {$a$};
  \draw[idl] (b\n) -- (a\n);
}
\draw[cz] (as) -- (bu1); \draw[cz] (as) -- (bu3);
\draw[cz] (au2) -- (bt); \draw[cz] (au4) -- (bu5); \draw[cz] (au6) -- (bt);
\draw[sw] (au1) -- node[above, lab, text=red!70!black] {$r_1$} (bu2);
\draw[sw] (au3) -- node[above, lab, text=red!70!black] {$r_2$} (bu4);
\draw[sw] (au5) -- node[above, lab, text=red!70!black] {$r_3$} (bu6);
\node[q, fill=blue!25] (d) at (-1.4,0) {};
\node[lab, below=3pt] at (d.south) {data $v$};
\draw[blue!60!black, very thick] (d) -- (bs);
\node[draw, fill=yellow!35, inner sep=2pt, font=\small] (sd) at (12.1,0) {$S^\dagger$};
\draw[semithick] (at) -- (sd);
\end{tikzpicture}}
\caption{The correction gadget for the graph of \cref{fig:path-rules}(d), drawn on the layout of that graph. Every vertex $i$ (grey box) becomes two qubits, $b_i$ and $a_i$, both starting in $\ket+$. A line is a $CZ$ gate. The thick line inside a box is the identity in $N=I+A$, and every edge $i\to j$ of the graph becomes a $CZ$ between $a_i$ and $b_j$. A dashed red line is switched by its record bit. So each path of the graph becomes a chain of qubits from the data to $a_t$. The data qubit touches only $b_s$, and the only single-qubit phase gate is the fixed $S^\dagger$ on $a_t$. All qubits of both registers are then read in the $X$ basis.}
\label{fig:path-gadget}
\end{figure}

\paragraph{Why it works: the data value flows along open paths.}
The register $b$ occurs only linearly in the exponent of \cref{eq:gadget-phase}, and its readout adds the sign $(-1)^{n'\cdot b}$. The sum over $b$ is
\[
    \sum_{b}(-1)^{b\cdot\left(N^\top a+v\,e_s+n'\right)} ,
\]
which is zero unless
\begin{equation}\label{eq:gadget-constraint}
    N^\top a=n'+v\,e_s .
\end{equation}
This is one parity check for every vertex $j$. Since $(N^\top a)_j=a_j\oplus\bigoplus_i A_{ij}a_i$, it reads
\begin{equation}\label{eq:flow-rule}
    a_j \;=\; \bigoplus_{\text{open edges } i\to j} a_i \;\oplus\; v\,[j=s] \;\oplus\; n'_j .
\end{equation}
In words: \emph{every vertex holds the XOR of its open predecessors.} The data value $v$ is put in at the source, and $n'_j$ is a known record that we ignore for the moment.
So $v$ is copied along every open path, and a closed edge stops it. At the sink one copy of $v$ arrives for every open path. They add modulo two, so
\[
    a_t=v f_x\oplus\delta ,\qquad \delta:=(n')^\top N^{-1}e_t ,
\]
where $f_x$ is the path parity and $\delta$ collects the known records.

Now look at the fixed gate $S^\dagger$ on $a_t$.
If $f_x=1$, the qubit $a_t$ holds a copy of the data value, $a_t=v\oplus\delta$. A diagonal gate on a copy acts on the data as well, so $S^\dagger$ on $a_t$ is $S^\dagger$ on the data, up to a Pauli $Z$ that depends on $\delta$.
If $f_x=0$, the qubit $a_t$ does not depend on $v$. The gate $S^\dagger$ then only gives a phase that depends on the records, and the data is not touched.
In short, \emph{the gate $S^\dagger$ on the sink is teleported back to the data exactly when the number of open paths is odd.}
\Cref{fig:path-flow} shows the three cases for the graph of \cref{fig:path-rules}(d).

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{
\newcommand{\flowpanel}[9]{%
  \node[st] (s) at (0,0) {};
  \node[v] (u1) at (2.2,0.9) {}; \node[v] (u2) at (6.6,0.9) {};
  \node[v] (u3) at (1.76,-0.9) {}; \node[v] (u4) at (3.52,-0.9) {}; \node[v] (u5) at (5.28,-0.9) {}; \node[v] (u6) at (7.04,-0.9) {};
  \node[st] (t) at (8.8,0) {};
  \draw[fx] (s) -- (u1); \draw[#1] (u1) -- (u2); \draw[fx] (u2) -- (t);
  \draw[fx] (s) -- (u3); \draw[#2] (u3) -- (u4); \draw[fx] (u4) -- (u5);
  \draw[#3] (u5) -- (u6); \draw[fx] (u6) -- (t);
  \node[val] at ([yshift=9pt]s.north) {$v$};
  \node[val] at ([yshift=9pt]u1.north) {$v$};
  \node[val] at ([yshift=9pt]u2.north) {#4};
  \node[val] at ([yshift=-9pt]u3.south) {$v$};
  \node[val] at ([yshift=-9pt]u4.south) {#5};
  \node[val] at ([yshift=-9pt]u5.south) {#6};
  \node[val] at ([yshift=-9pt]u6.south) {#7};
  \node[val, anchor=west] at ([xshift=4pt]t.east) {#8};
  \node[font=\small, anchor=east] at ([xshift=-3pt]s.west) {$s$};
  \node[font=\small] at ([yshift=-9pt]t.south) {$t$};
  \node[font=\small, anchor=west] at (12.3,0) {#9};
}
\begin{tikzpicture}[>=stealth, x=1cm, y=1cm,
  v/.style={circle, draw, fill=white, inner sep=0pt, minimum size=5pt},
  st/.style={circle, draw, fill=black!75, inner sep=0pt, minimum size=5pt},
  fx/.style={->, semithick},
  on/.style={->, very thick, red!70!black},
  off/.style={->, thick, black!35, densely dotted},
  val/.style={font=\small, inner sep=1pt}]
\begin{scope}
  \flowpanel{off}{on}{off}{$0$}{$v$}{$v$}{$0$}{$a_t=0$}{\begin{tabular}{@{}l@{}}(a) $r=(0,1,0)$: no open path.\\ $f_x=0$: $S^\dagger$ stays on $a_t$.\end{tabular}}
\end{scope}
\begin{scope}[yshift=-3.3cm]
  \flowpanel{on}{off}{on}{$v$}{$0$}{$0$}{$0$}{$a_t=v$}{\begin{tabular}{@{}l@{}}(b) $r=(1,0,1)$: one open path.\\ $f_x=1$: $S^\dagger$ acts on the data.\end{tabular}}
\end{scope}
\begin{scope}[yshift=-6.6cm]
  \flowpanel{on}{on}{on}{$v$}{$v$}{$v$}{$v$}{$a_t=v\oplus v=0$}{\begin{tabular}{@{}l@{}}(c) $r=(1,1,1)$: two open paths.\\ $f_x=0$: the copies cancel.\end{tabular}}
\end{scope}
\end{tikzpicture}}
\caption{The value of every qubit $a_j$ after the readout of the register $b$, by \cref{eq:flow-rule}, for the graph of $f_x=r_1\oplus r_2r_3$ and three values of the records. We leave out the known records $n'_j$. Solid red edges are open and dotted grey edges are closed. (a)~No path is open: the copy of $v$ on the lower path stops at the closed edge $r_3$, and $a_t$ does not depend on $v$. (b)~Only the upper path is open: one copy of $v$ reaches $t$, and the $S^\dagger$ on $a_t$ acts on the data. (c)~Both paths are open: two copies of $v$ reach $t$ and cancel, so again $S^\dagger$ does not act on the data.}
\label{fig:path-flow}
\end{figure}

\paragraph{The exact phases.}
The gate $S^\dagger$ on $a_t$ multiplies the state by $i^{-a_t}$, and $a_t=vf_x\oplus\delta$ is an XOR of two bits.
A phase gate on an XOR splits into one phase gate per bit and a sign: as integers $x\oplus y=x+y-2xy$, so $i^{-(x\oplus y)}=i^{-x}\,i^{-y}\,(-1)^{xy}$. Hence
\[
    i^{-a_t}\;=\;\underbrace{i^{-vf_x}}_{\text{correction}}\;\cdot\;\underbrace{i^{-\delta}}_{\text{scalar}}\;\cdot\;\underbrace{(-1)^{vf_x\delta}}_{\text{sign}} .
\]
A factor acts on the data only if it differs between $v=0$ and $v=1$.
The first factor does: it is $S^{\dagger f_x}$ on the data, the correction that we want.
The second factor does not contain $v$. It is a phase on the records only, and it goes into the scalar $c_{m,n'}$ below.
The third factor is a sign that does contain $v$: it is $1$ for $v=0$ and $(-1)^{f_x\delta}$ for $v=1$. This sign therefore leaves an extra gate $Z^{f_x\delta}$ on the data.
The readout of the register $a$ adds a second sign, $(-1)^{m\cdot a}$. By \cref{eq:gadget-constraint} its part that contains $v$ is $(-1)^{v\,e_s^\top N^{-1}m}$, which leaves another extra gate $Z^{e_s^\top N^{-1}m}$ on the data.
Both extra gates are Pauli gates, so they can join the frame.

\begin{lemma}[Correction gadget]\label{lem:path-gadget}
Let $f_x$ be the path parity of a path graph with $K$ vertices and matrix $N$. For all records $m,n'\in\F_2^K$ the gadget acts on the data qubit as
\[
    c_{m,n'}\;S^{\dagger f_x}\,Z^{\beta},\qquad |c_{m,n'}|=2^{-K},\qquad
    \beta=e_s^\top N^{-1}m\;\oplus\;f_x\cdot\delta,\qquad \delta=(n')^\top N^{-1}e_t .
\]
\end{lemma}

\begin{proof}
The preparations and readouts give the factor $2^{-2K}$. The sum over $b$ gives $2^K$ for the single value of $a$ that satisfies \cref{eq:gadget-constraint}. The remaining phases are computed above; the factors $i^{-\delta}$ and $(-1)^{m^\top (N^{-1})^\top n'}$ do not depend on $v$ and go into $c_{m,n'}$.
\end{proof}

With \cref{eq:t-frame}, the wire behind the gadget carries $Z^\beta X^{f_x}Z^{f_z}\,T\ket\psi$ up to a scalar. The $S$ gate is gone. Moving $Z^\beta$ past $X^{f_x}$ costs a sign that depends only on the records, and the new frame is $X^{f_x}Z^{f_z\oplus\beta}$.
All $2^{2K}$ records have the same probability, and no record gives information about the data.

\paragraph{Building a graph for $\beta$.}
The gadget trades the non-Pauli error $S^{f_x}$ for the Pauli error $Z^\beta$. The bit $\beta$ depends on the new records $m$ and $n'$.
At this point $Z^\beta$ is harmless, because $Z$ commutes with $T$. But it can become an $X$ error later.
A Clifford $C$ maps the frame by its symplectic matrix $M_C$ (\cref{def:spread}), so the new $X$ bit of a wire $w'$ is
\[
    f'_{x,w'}=\bigoplus_{w}(M_C)_{X_{w'},Z_w}\,f_{z,w}\;\oplus\;\bigoplus_{w}(M_C)_{X_{w'},X_w}\,f_{x,w} .
\]
For example, a Hadamard maps $Z^\beta$ to $X^\beta$.
If a $T$ gate follows on $w'$, its correction bit $f'_{x,w'}$ contains $\beta$, and the next gadget needs the graph of $f'_{x,w'}$.
The matrix $M_C$ is fixed by the circuit, so we know in advance which bits go into $f'_{x,w'}$, and there are at most $\ell$ of them.
The graph of $f'_{x,w'}$ is then the XOR of their graphs (rule~2): the paths of the graph of $\beta$ are added as one more branch, next to the paths of the other bits.
So every bit $\beta$ needs a graph. We build it from three disjoint copies of the graph of $f_x$ (\cref{fig:path-next}).
\begin{itemize}
    \item \emph{The term $e_s^\top N^{-1}m$.} This is the sum of $m_i$ over all open paths from $s$ to a vertex $i$. Take a copy of the graph and give every vertex $i$ an \emph{exit}: three new edges with labels $1,m_i,1$ that lead to a common new sink.
    \item \emph{The term $\delta=(n')^\top N^{-1}e_t$.} This is the sum of $n'_i$ over all open paths from a vertex $i$ to $t$. Take a copy with all edges reversed, start at the old sink $t$, and give every vertex an exit with label $n'_i$.
    \item \emph{The bit $\beta$.} Use the product rule for $f_x\cdot\delta$ with a third copy for $f_x$, and the XOR rule for the sum.
\end{itemize}
The exits have new inner vertices, so every vertex is still an endpoint of at most one variable edge.
The new graph has $\mO(K)$ vertices. Its longest path has at most $2p+\mO(1)$ edges, because the product puts two copies in a row.
Between two layers of $T$ gates we join graphs only by XOR.
Thus each $T$ layer at most doubles the longest path up to an additive constant (\cref{lem:graph-sizes}).

\begin{figure}[p]
\centering
\resizebox{\textwidth}{!}{\begin{minipage}{17.5cm}\centering
\newcommand{\plane}[1]{%
  \fill[black!4, draw=black!25, rounded corners=2pt] (-0.5,-1.25) -- (5.3,-1.25) -- (5.3,1.25) -- (-0.5,1.25) -- cycle;
  \node[font=\normalsize, anchor=east] at (-0.6,-1.0) {#1};}
\newcommand{\oldgraph}[2]{
  \foreach \n/\x/\y in {s/0/0, u1/1.2/0.8, u2/3.6/0.8, u3/0.9/-0.8, u4/1.9/-0.8, u5/2.9/-0.8, u6/3.9/-0.8, t/4.8/0}
    \node[gv] (#1\n) at (\x,\y) {};
  \draw[#2, fixd] (#1s) -- (#1u1); \draw[#2, vari] (#1u1) -- (#1u2); \draw[#2, fixd] (#1u2) -- (#1t);
  \draw[#2, fixd] (#1s) -- (#1u3); \draw[#2, vari] (#1u3) -- (#1u4); \draw[#2, fixd] (#1u4) -- (#1u5);
  \draw[#2, vari] (#1u5) -- (#1u6); \draw[#2, fixd] (#1u6) -- (#1t);}
\begin{tikzpicture}[>=stealth, font=\normalsize,
  gv/.style={circle, draw, fill=white, inner sep=0pt, minimum size=4pt},
  st/.style={circle, draw, fill=black!75, inner sep=0pt, minimum size=5.5pt},
  fixd/.style={semithick},
  vari/.style={very thick, red!70!black},
  ext/.style={very thick, blue!60!black},
  link/.style={->, semithick},
  fan/.style={->, thin, black!45}]
\begin{scope}[y={(0.75cm,0.42cm)}]
  \begin{scope}[yshift=3.3cm]
    \plane{copy 1}
    \oldgraph{A}{->}
  \end{scope}
  \begin{scope}[yshift=0cm]
    \plane{copy 2}
    \oldgraph{B}{->}
  \end{scope}
  \begin{scope}[yshift=-3.3cm]
    \plane{copy 3, reversed}
    \oldgraph{C}{<-}
  \end{scope}
\end{scope}
\begin{scope}[y={(0.75cm,0.42cm)}]
  \begin{scope}[yshift=4.35cm]
    \fill[blue!10, draw=blue!50, rounded corners=2pt] (-0.5,-1.25) -- (5.3,-1.25) -- (5.3,1.25) -- (-0.5,1.25) -- cycle;
    \coordinate (SheetA) at (5.3,0);
  \end{scope}
  \begin{scope}[yshift=-4.65cm]
    \fill[blue!10, draw=blue!50, rounded corners=2pt] (-0.5,-1.25) -- (5.3,-1.25) -- (5.3,1.25) -- (-0.5,1.25) -- cycle;
    \coordinate (SheetC) at (5.3,0);
  \end{scope}
\end{scope}
\foreach \n in {s,u1,u2,u3,u4,u5,u6,t} {
  \draw[fixd] (A\n) -- ($(A\n)+(0,0.45)$);
  \draw[ext, ->] ($(A\n)+(0,0.45)$) -- ($(A\n)+(0,1.05)$);
  \draw[fixd] (C\n) -- ($(C\n)+(0,-0.45)$);
  \draw[ext, ->] ($(C\n)+(0,-0.45)$) -- ($(C\n)+(0,-1.3)$);
}
\node[st] (S) at (-2.1,1.65) {}; \node[font=\normalsize, left] at (S.west) {$s'$};
\node[st] (T) at (10.2,0.3) {}; \node[font=\normalsize, right] at (T.east) {$t'$};
\draw[link] (S) -- (As); \draw[link] (S) -- (Bs);
\draw[link, very thick] (Bt) -- node[right, font=\normalsize] {product} (Ct);
\draw[link, thick, blue!50!black] (SheetA) to[out=-10, in=100] node[pos=0.12, above right, font=\normalsize, text=black] {exits $m_i$: $e_s^\top N^{-1}m$} (T);
\draw[link, thick, blue!50!black] (SheetC) to[out=10, in=-100] node[pos=0.12, below right, font=\normalsize, text=black] {exits $n'_i$: $f_x\cdot\delta$} (T);
\node[font=\bfseries\normalsize] at (-2.8,5.3) {(a)};
\end{tikzpicture}

\vspace{1.2em}

\begin{tikzpicture}[>=stealth, font=\normalsize,
  st/.style={circle, draw, fill=black!75, inner sep=0pt, minimum size=5.5pt},
  link/.style={->, semithick},
  vari/.style={->, very thick, red!70!black}]
\newcommand{\cube}[3]{
  \fill[black!4, draw=black!35] ($(#1)+(-1.45,-0.35)$) rectangle ($(#1)+(1.45,0.35)$);
  \fill[black!10, draw=black!35] ($(#1)+(-1.45,0.35)$) -- ++(0.3,0.2) -- ++(2.9,0) -- ++(-0.3,-0.2) -- cycle;
  \fill[black!16, draw=black!35] ($(#1)+(1.45,-0.35)$) -- ++(0.3,0.2) -- ++(0,0.7) -- ++(-0.3,-0.2) -- cycle;
  \node at (#1) {#3};
  \coordinate (#2w) at ($(#1)+(-1.45,0)$); \coordinate (#2e) at ($(#1)+(1.45,0)$);}
\node[font=\bfseries\normalsize] at (-1.2,1.6) {(b)};
\node[st] (S) at (0,0) {}; \node[left] at (S.west) {$s''$};
\node[st] (T) at (6.4,0) {}; \node[right] at (T.east) {$t''$};
\cube{3.2,1.1}{p}{graph of $\beta_{w_1}$}
\cube{3.2,0}{q}{graph of $\beta_{w_2}$}
\draw[link] (S) -- (pw); \draw[link] (pe) -- (T);
\draw[link] (S) -- (qw); \draw[link] (qe) -- (T);
\coordinate (r1) at (2.2,-1.0); \coordinate (r2) at (4.2,-1.0);
\draw[link] (S) -- (r1); \draw[vari] (r1) -- node[below] {Bell record $r$} (r2); \draw[link] (r2) -- (T);
\node[anchor=west, align=left] at (7.6,0.1) {next correction bit\\ $f'_{x,w'}=\beta_{w_1}\oplus\beta_{w_2}\oplus r$,\\ for the bits chosen by $M_C$};
\end{tikzpicture}\end{minipage}}
\caption{Building the next layer's graphs from the previous ones. (a)~The graph for $\beta=e_s^\top N^{-1}m\oplus f_x\cdot\delta$ built from three copies of \cref{fig:path-rules}(d), drawn as three planes (red edges carry old records $r$, blue edges carry new records $m,n'$, and each blue sheet represents the new sink $t'$). Copy~1 adds $m_i$-labeled exits to compute $e_s^\top N^{-1}m$; copy~2 feeds its sink into the reversed copy~3 (with $n'_i$-labeled exits) to compute $f_x\cdot\delta$; joining them between $s'$ and $t'$ takes their XOR. (b)~The next frame bit XORs such graphs, selected by $M_C$, with single Bell-record edges.}
\label{fig:path-next}
\end{figure}

\paragraph{A formula for all choices of endpoints.}
To also obtain the Boolean formula bound of~\cref{thm:reduction}, we track formula size alongside the vertex count.
Because the exits in~\cref{fig:path-next} allow a path to end at any of the $K$ vertices, maintaining a separate formula for each endpoint would multiply the size by $K$ at every layer.
Instead, we maintain a single binary formula for the bilinear form
\[
    \mathcal R_G(u,v)=u^\top N^{-1}v,
\]
where the entries of $u,v\in\F_2^K$ are formal variables and the sum includes length-zero paths; setting $u=e_s$ and $v=e_t$ recovers $f_x$.
We track the combined cost given by the number of vertices of $G$ plus the size of this formula.

For a disjoint union of $G_1$ and $G_2$, the formulas simply add.
If we further add fixed edges from every vertex selected by a fixed indicator vector $a$ in $G_1$ to every vertex selected by a fixed indicator vector $b$ in $G_2$, then every path either stays inside one graph or crosses once, giving
\[
 \mathcal R_G(u,v)=
 \mathcal R_{G_1}(u_1,v_1)+\mathcal R_{G_2}(u_2,v_2)
 +\mathcal R_{G_1}(u_1,a)\,\mathcal R_{G_2}(b,v_2).
\]
A single crossing edge gives the product rule, while a wide XOR takes the disjoint union and applies this identity twice to attach the new source and sink; in both cases, the combined cost is at most a constant times the sum of the input costs.

For the exits labeled by $m_i$, write $i\to c_i\to d_i\to t'$ for the three new edges attached to vertex $i$.
After entering this exit, the three possible endpoints contribute
\[
    w_i=v_{d_i}+v_{t'},\qquad h_i=v_{c_i}+m_i w_i .
\]
Writing $G^+$ for the extended graph and splitting paths according to whether they start in $G$ or inside an exit yields
\[
 \mathcal R_{G^+}(u,v)
 =\mathcal R_G(u_{\rm old},v_{\rm old}+h)
 +\sum_i\big(u_{c_i}h_i+u_{d_i}w_i\big)+u_{t'}v_{t'} .
\]
Because each $h_i$ has constant size, substituting $v_i \mapsto v_i + h_i$ at every $v_i$-leaf multiplies the formula size by at most a constant factor, while the extra sum adds $\mO(K)$ gates.
For the reversed copy we exchange $u$ and $v$ and use the labels $n'_i$, so building the three-copy graph of~\cref{fig:path-next} increases the combined cost by at most a constant factor.

\subsection{The full correction, layer by layer}\label{sec:full-correction}
We now put the steps together. Recall that $U=C_d\,T_d\,C_{d-1}\cdots T_1\,C_0$. We follow the Pauli frame through the circuit and keep a path graph for every frame bit. No frame bit is ever evaluated: we only build graphs.
\begin{enumerate}
    \item \emph{Start.} Teleporting the layers gives Bell records. Each Bell record is a graph with a single variable edge (rule~1).
    \item \emph{Clifford layer $C_{j-1}$.} Every new frame bit is the XOR of at most $\ell$ old frame bits and some Bell records, as fixed by the matrix $M_{C_{j-1}}$ (\cref{sec:phase-correction}). Its graph joins copies of their graphs in parallel (rule~2).
    \item \emph{Layer $T_j$.} Every $T$ gate on a wire with $X$ bit $f_x$ gets a gadget, wired by the graph of $f_x$ (\cref{lem:path-gadget}). The gadget applies $S^{\dagger f_x}$ and adds $\beta$ to the $Z$ bit of the wire. We build the graph of $\beta$ from three copies of the graph of $f_x$ (\cref{fig:path-next}(a)), and the new $Z$ bit $f_z\oplus\beta$ is again an XOR.
    \item \emph{End.} After $C_d$ every wire has a final frame $X^{f_x^{\rm out}}Z^{f_z^{\rm out}}$, and every final frame bit has a graph. These graphs are used once more at the very end, to remove the frame (\cref{sec:uf-needs}).
\end{enumerate}
These steps follow the logical order of the layers, but they do not take depth. By gate teleportation (\cref{sec:pauli-frame}) every Clifford $C_j$ acts at the start, on its own register, and the state is teleported into that register after the $T$ gates of the layer before. \Cref{fig:full-correction}(a) shows the circuit in time, and \cref{fig:full-correction}(b) shows the graphs in the logical order.
\begin{figure}[p]
\centering
\begingroup
\newcommand{\panelhead}[2]{%
  \par\noindent\makebox[\linewidth][l]{\color{qnavy}\bfseries
    (#1)\quad #2\enspace\leaders\hrule height .35pt\hfill\kern0pt}\par
  \vspace{.55em}}
\panelhead{a}{Parallel circuit for two $T$ layers}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  stage/.style={text=qnavy,font=\small\bfseries},
  divider/.style={draw=qnavy!45,densely dashed},
  block/.style={gate,minimum width=9mm,minimum height=7mm,font=\normalsize}]
  \node[stage] at (3.4,0) {Parallel registers};
  \node[stage] at (8.55,0) {Readout};
  \node[stage] at (12.1,0) {Pauli correction};
  \foreach \x in {6.8,10.3} \draw[divider] (\x,.2) -- (\x,-5.7);
  \node[lbl,anchor=west] at (0,-1) (in) {$\ket{\psi}$};
  \draw[wire] (in.east) -- (5.25,-1);
  \draw[wire] (1.45,-3.1) -- (5.25,-3.1);
  \draw[wire] (1.45,-5.2) -- (13.05,-5.2)
    node[lbl,right] {$U\ket{\psi}$};
  \foreach \y/\j in {-1/1,-3.1/2}{
    \draw[awire] (1.45,\y-2.1) arc[start angle=270,end angle=90,radius=.55cm]
      -- (5.25,\y-1);
    \node[gate,minimum width=12mm,minimum height=15mm,font=\small]
      (bell\j) at (5.85,\y-.5) {Bell};
    \node[block,draw=qpink,fill=qpinklight] at (3.35,\y) {$T_{\j}$};
    \node[block,draw=qred,text=qred] at (4.65,\y) {$\Gamma_{\j}$};
  }
  \foreach \y/\j in {-1/0,-3.1/1,-5.2/2}
    \node[block,rounded corners=8pt] at (2.1,\y) {$C_{\j}$};
  \node[bigbox,minimum width=22mm,minimum height=29mm,align=center,
    fill=qblue!8,text=qnavy] (resolve) at (8.55,-2.55) {Resolve\\switches};
  \foreach \j in {1,2}
    \draw[wire] (bell\j.east) -- (resolve.west |- bell\j.east);
  \node[corr,minimum width=18mm,minimum height=8mm,font=\normalsize]
    (frame) at (11.85,-5.2) {$Z^{f_z}X^{f_x}$};
  \draw[wire] (resolve.east) -| (frame.north);
  \draw[awire] (7.5,-5.95) -- (8.4,-5.95) node[right,lbl] {Bell pair};
  \draw[wire] (3.2,-5.95) -- (4.1,-5.95) node[right,lbl] {Circuit wire};
\end{tikzpicture}

\medskip
\panelhead{b}{Correction graphs in logical order}
\begin{tikzpicture}[font=\small,
  graph/.style={draw=qnavy,fill=qblue!12,rounded corners=3pt,line width=.7pt},
  copy/.style={draw=qnavy!60,fill=white,rounded corners=1pt},
  growtharrow/.style={-{Stealth[length=2.2mm]},draw=qnavy,thick}]
  \foreach \x/\cols/\rows/\name in {1.35/1/1/1,4.85/3/2/2,8.8/5/3/d,12.65/7/4/{\rm out}}{
    \begin{scope}[shift={(\x,0)}]
      \draw[graph] ({-.175*\cols-.1},{-.175*\rows-.1})
        rectangle ({.175*\cols+.1},{.175*\rows+.1});
      \foreach \i in {1,...,\cols} \foreach \j in {1,...,\rows}
        \draw[copy] ({.35*(\i-.5*\cols-.5)-.125},{.35*(\j-.5*\rows-.5)-.125})
          rectangle ++(.25,.25);
      \node[text=qnavy,font=\normalsize] at (0,1.15) {$G_{\name}$};
    \end{scope}
  }
  \draw[growtharrow] (1.75,0) -- node[above] {$\times c\ell$} (4.1,0);
  \draw[growtharrow] (5.6,0) -- (6.4,0);
  \node at (6.82,0) {$\cdots$};
  \draw[growtharrow] (7.24,0) -- (7.7,0);
  \draw[growtharrow] (9.9,0) -- (11.2,0);
  \foreach \x/\k/\p in {1.35/{K_1\le(c\ell)^2}/{p_1\le 3c},
                         4.85/{K_2\le(c\ell)^3}/{p_2\le 7c},
                         8.8/{K_d\le(c\ell)^{d+1}}/{p_d<2^{d+1}c}}{
    \node at (\x,-1.23) {$\k$};
    \node at (\x,-1.78) {$\p$};
  }
  \node at (12.65,-1.23) {Final Pauli};
  \node at (12.65,-1.78) {frame};
\end{tikzpicture}

\bigskip
\panelhead{c}{Growth of the logarithmic size bound}
\begin{tikzpicture}[font=\small,>=Stealth]
  \draw[->] (0,0) -- (6.1,0) node[below left] {$T$ layers $d$};
  \draw[->] (0,0) -- (0,3.55) node[above right] {Log size};
  \draw[very thick,qpink!85!black,densely dashed] plot[domain=0:5.7,samples=40] (\x,{.101*\x*\x});
  \draw[very thick,qnavy] (0,0) -- (5.7,1.25);
  \foreach \y/\col/\style/\name/\bound in
    {3.15/{qpink!85!black}/{densely dashed}/{Previous construction~\cite{fs26}}/{\mO(d^2\log\ell)},
     1.4/qnavy/solid/{This construction (\cref{part:reduction})}/{\log K_d=\mO(d\log\ell)}}{
    \draw[very thick,\col,\style] (6.65,\y) -- (7.65,\y);
    \node[anchor=west] at (7.85,\y) {\name};
    \node[anchor=west,text=\col] at (7.85,\y-.62) {$\bound$};
  }
\end{tikzpicture}
\par
\endgroup
\caption{The full correction. (a)~For $d=2$, all three registers run in parallel. After $T_j$ and the coupling $\Gamma_j$, a Bell transform teleports the state into the register carrying $C_j$. The readout resolves the switches as in~\cref{sec:readout-permutation}. (b)~For general $d$, each gadget uses a constant number of graph copies and each XOR combines at most $\ell$ inputs. The bounds on vertex count $K_j$ and longest path $p_j$ follow from~\cref{lem:graph-sizes}. (c)~At fixed spread $\ell$, the logarithmic size bound grows linearly in $d$, compared with quadratic growth in~\cite{fs26}.}
\label{fig:full-correction}
\end{figure}

All graphs are fixed by the circuit and by the matrices $M_{C_j}$; only the values of the records on their variable edges are unknown. So the wiring of every gadget is known in advance, and the gadgets of all layers act at the same time. What remains to be resolved is that some gadget edges are switched by records of other gadgets. \Cref{sec:readout-permutation} shows how to resolve these switches.

\paragraph{The size of the graphs.}
Write $K_j$ for the largest number of vertices and $p_j$ for the longest path, over the graphs of all frame bits after the Clifford layer $C_j$.

\begin{lemma}[Graph sizes]\label{lem:graph-sizes}
There is an absolute constant $c$ such that $K_0\le c\,\ell$, $p_0\le c$, and for $j\ge1$
\[
    K_j\le c\,\ell\,K_{j-1},\qquad p_j\le 2p_{j-1}+c .
\]
Hence every graph has $K_d\le (c\ell)^{d+1}=\ell^{\mO(d+1)}$ vertices and paths of length $p_d\le 2^{\mO(d+1)}$.
\end{lemma}

\begin{proof}
The initial frame is zero, and even if the input is teleported, each coordinate after $C_0$ depends on at most $\ell$ Bell bits.
In layer $T_j$, the graph of $\beta$ consists of three copies of a graph with at most $K_{j-1}$ vertices, two new inner vertices per exit, and a constant number of new sources and sinks; it therefore has $\mO(K_{j-1})$ vertices, and since its longest path passes through two copies in series, at most $2p_{j-1}+\mO(1)$ edges.
Taking the XOR with the old $Z$ bit preserves these bounds up to constants.
Teleporting into $C_j$ adds one Bell bit per coordinate, and each output coordinate of $C_j$ combines at most $\ell$ incoming coordinates in one wide XOR, giving the stated recurrences.
\end{proof}

\paragraph{The width before evaluating the classical functions.}
The same induction bounds the formula sizes: each single record has constant cost, each gadget multiplies the combined cost by a constant, and each Clifford layer combines at most $\ell$ incoming coordinates (each carrying at most a constant number of fresh Bell terms), so every frame bit has combined cost $\ell^{\mO(d+1)}$.
Since there are at most $nd$ gadgets with two qubits per vertex, counting the Bell registers, the copies for parallel gates, and the parallel clean implementations of all fixed Clifford layers (\cref{lem:clean-clifford}) gives width $\poly(n,d)\,\ell^{\mO(d+1)}$.

\paragraph{The readout order.}
Let $V_{\rm layers}$ prepare the Bell pairs and gadget registers and apply all layers on their separate registers.
Factor each Bell-measurement transform as
\[
    (H\otimes I)\,\CNOT=(H\otimes H)\,CZ\,(I\otimes H).
\]
We include the initial $I\otimes H$ in $V_{\rm layers}$; it acts only on the first Bell half (the target of the $\CNOT$), which is disjoint from the data wire touched by each gadget's coupling.
All remaining fixed diagonal gates (the Bell $CZ$ gates, fixed graph edges, data couplings, and sink gates $S^\dagger$) commute and form a constant-depth layer $D_{\rm fix}$ (\cref{cor:parallel-phases}).
Set $V_{\rm tel}=D_{\rm fix}V_{\rm layers}$.

Because the remaining switched edges touch only gadget qubits and earlier records, we can apply the final Bell Hadamards $H_0$ first.
For $j\ge 1$, let $D_j$ collect the switches of layer $j$ and $H_j$ its gadget readout Hadamards.
Keeping their logical order for the moment and writing $F_{\rm out}$ for the controlled inverse Pauli frame yields
\begin{equation}\label{eq:hd-chain}
    F_{\rm out}\,H_dD_d\cdots H_1D_1H_0\,V_{\rm tel}\ket\psi\ket{0\cdots0}
    = U\ket\psi\otimes\ket\eta .
\end{equation}
Every switch is controlled by a single earlier record, even when that record originates several layers back; this linear dependence on earlier records lets us collapse the entire readout chain in one step.

\subsection{The readout is \texorpdfstring{$H^{\otimes M}U_F$}{H U\_F}}\label{sec:readout-permutation}
We now remove the chain $H_dD_d\cdots H_1D_1H_0$ of \cref{eq:hd-chain}. As in~\cite{fs26}, the tool is the identity
\[
    Z\,H=H\,X .
\]

\paragraph{One switch.}
Take a switch with record $r_i$, acting on the gadget qubits $a$ and $c$. The record $r_i$ is the value of qubit $i$ after its readout Hadamard, and the qubits $a$ and $c$ are read later. So the switch is the phase $(-1)^{r_i x_ax_c}$, where $x_a,x_c$ are values before any Hadamard. On qubit $i$ this phase is the gate $Z^{x_ax_c}$ behind the Hadamard $H_i$. By $ZH=HX$,
\[
    Z_i^{\,x_ax_c}\,H_i=H_i\,X_i^{\,x_ax_c}.
\]
The switch thus commutes in front of its record's Hadamard and becomes a Toffoli gate adding $x_ax_c$ to $x_i$, just as in~\cite{fs26}.

\paragraph{All switches.}
Because a qubit can serve as the target of one Toffoli and a control of another, we fix the ordering directly by computing the full transition amplitude.
Number the $M$ readout qubits in their logical readout order, write $x$ for their initial basis label and $r$ for the final record, and let $\mathcal S_i$ list the pairs $(a,c)$ switched by $r_i$.
Since $a,c>i$, both qubits still carry $x_a$ and $x_c$ when the switch acts.
Each wire passes through exactly one Hadamard, contributing $2^{-1/2}(-1)^{r_i x_i}$, and all other gates in the chain are diagonal.
Multiplying these factors gives
\begin{align*}
 \bra r H_dD_d\cdots H_1D_1H_0\ket x
 &=2^{-M/2}(-1)^{\sum_i r_i x_i+\sum_i\sum_{(a,c)\in\mathcal S_i}r_i x_ax_c}\\
 &=2^{-M/2}(-1)^{r\cdot F(x)} ,
\end{align*}
where $F:\F_2^M\to\F_2^M$ collects the coefficient of each record $r_i$ in the exponent:
\[
    F_i(x)=x_i+\sum_{(a,c)\in\mathcal S_i}x_ax_c .
\]
Since $F$ is triangular with unit diagonal, it is a bijection whose inverse recovers $x$ from the last bit backward.
The right-hand side equals $\bra r H^{\otimes M}\ket{F(x)}$, so
\begin{equation}\label{eq:chain-uf}
    H_dD_d\cdots H_1D_1H_0=H^{\otimes M}U_F .
\end{equation}
Substituting into~\cref{eq:hd-chain} gives~\cref{eq:circuit-uf}, with every record now produced by a single layer of Hadamards.

\subsection{The complexity of the classical correction functions}\label{sec:uf-needs}

\paragraph{First oracle.}
We need $F^{-1}$ to erase the input of $U_F$.
We compute $F(x)$ into a fresh register.
Since $F$ is quadratic, fanout, parallel Toffoli gates and parity suffice in constant depth.
We then swap the registers and XOR $F^{-1}(F(x))$ into the second register.
\[
    \ket x\ket0
    \longmapsto\ket x\ket{F(x)}
    \longmapsto\ket{F(x)}\ket x
    \longmapsto\ket{F(x)}\ket{x+F^{-1}(F(x))}=\ket{F(x)}\ket0 .
\]
The inverse can have higher degree than $F$.
For example, let $y_1=x_1+x_2x_3$, $y_2=x_2+x_4x_5$ and $y_i=x_i$ for $3\le i\le5$.
Substituting for $x_2$ gives the cubic $(F^{-1})_1(y)=y_1+(y_2+y_4y_5)y_3$.
In general, back-substitution gives
\begin{equation}\label{eq:inverse-tree}
    (F^{-1})_i(y)=y_i+\sum_{(a,c)\in\mathcal S_i} (F^{-1})_a(y)(F^{-1})_c(y).
\end{equation}

Why does each coordinate of $F^{-1}$ still have a small formula?
For every $(a,c)\in\mathcal S_i$, draw edges from $i$ to $a$ and $c$.
Both edges point to a later gadget layer.
Each vertex of a gadget's path graph, including each exit vertex, touches at most one variable edge.
Hence each gadget qubit occurs in at most one pair across all lists $\mathcal S_i$.
Each vertex thus has at most one parent, so expanding~\cref{eq:inverse-tree} from $i$ gives a tree.

To bound the tree size, follow the frame coordinates affected by record $i$.
Each gadget introduces records locally and copies earlier labels only from its incoming graph.
Each $T$ gate affects at most two local coordinates.
By the column bound in~\cref{def:spread}, each Clifford layer sends one coordinate to at most $\ell$ coordinates.
Thus the tree reaches at most $\ell^{\mO(d+1)}$ sites, each with at most $\ell^{\mO(d+1)}$ qubits by~\cref{lem:graph-sizes}.
Replacing each sum by a binary XOR tree gives a formula of size $\ell^{\mO(d+1)}$ per bit, independent of $n$.

Each switch level in~\cref{eq:inverse-tree} contributes at most one AND along any root-to-leaf path.
The XOR trees contribute none, so the multiplicative depth is at most $d$.

\paragraph{Second oracle.}
After $H^{\otimes M}$, we use the readout $r$ to compute the final Pauli frame $(f_x^{\rm out}(r),f_z^{\rm out}(r))$.
Each bit has the same formula size bound as an inverse bit.
For a frame bit $f$ with path graph $G$, we specialize the formula from~\cref{sec:phase-correction} to its source and sink,
\[
    f(r)=\mathcal R_G(e_s,e_t)=e_s^\top N^{-1}e_t .
\]
Let $S_j$ be the maximum combined graph and formula size per frame bit after $C_j$.
Each gadget increases this cost by at most a constant factor~(\cref{sec:full-correction}).
Each Clifford layer combines at most $\ell$ incoming coordinates per output by the row bound in~\cref{def:spread}.
Thus for an absolute constant $c$,
\[
    S_0\le c\ell,\qquad S_j\le c\ell S_{j-1},\qquad S_d\le(c\ell)^{d+1}.
\]
The $2n$ formulas together therefore have size at most $2n(c\ell)^{d+1}=n\,\ell^{\mO(d+1)}$.

For multiplicative depth, consider the construction of $\mathcal R_G$ in~\cref{sec:phase-correction}.
Joining two graphs by fixed edges adds one multiplication, and a wide XOR uses two such joins.
Adding exits substitutes constant-depth formulas at the leaves and adds a sum of constant-depth terms.
Reversing a graph only exchanges the arguments.
Thus each gadget and each Clifford layer adds $\mO(1)$ multiplicative depth, giving $\mO(d+1)$ in total.

With fanout, we evaluate all $2n$ bits in parallel at constant additional depth.
We apply $Z^{f_z^{\rm out}}X^{f_x^{\rm out}}$ to remove the frame and uncompute the bits using $r$.

\subsection{Erasing the readout register}\label{sec:cleaning}

\begin{proof}[Proof of~\cref{thm:reduction}]
It remains to check that the leftover readout state $\ket\eta$ is independent of the input and to erase it cleanly.

\paragraph{Independence of the input.}
Fix a complete readout transcript $r$.
Each teleportation contributes a scalar times a Pauli, and~\cref{lem:path-gadget} gives the same form after every $T$ correction, with all scalars and Pauli-frame signs depending only on $r$ and the fixed circuit.
After removing the final Pauli frame, the branch operator is therefore $c_r U$, and summing over $r$ yields~\cref{eq:circuit-uf} with $\ket\eta=\sum_r c_r\ket r$.
By linearity, the same relation holds when the data register is entangled with an arbitrary reference system.

To erase the readout without undoing $U$, we use Kretschmer and Tang's variant~\cite[Theorem~5.22]{kt26} of Bennett's uncomputation~\cite{bennett73}.

\paragraph{Switching off every gate.}
First consider a circuit over the elementary gate set $\{H,S,T,\CNOT,\FO\}$ (as needed later in~\cref{sec:matrix-pass}).
We attach a control flag to every gate, including each fanout, so that a layer of disjoint gates still takes constant depth and linear extra width:
a controlled fanout copies the flag and the original control onto private wires for each target, applies parallel Toffolis, and uncomputes the copies;
controlled $S$ and $T$ gates compute the AND of the flag and data qubit, phase that auxiliary qubit, and uncompute the AND;
and a controlled $H$ controls the $Z$ in $H=BZB^\dagger$, where $B=SHTHS^\dagger$.

Treating the flags as part of the input to the reduction, write $V$ for the resulting circuit before cleanup with its data outputs routed back to the input wires.
By input independence, both flag settings produce the same leftover state $\ket\eta$; suppressing restored scratch registers, we have
\[
 \begin{aligned}
   V\ket{\mathbf1}\ket\phi\ket0 &=\ket{\mathbf1}\,U\ket\phi\ket\eta,\\
   V\ket{\mathbf0}\ket\phi\ket0 &=\ket{\mathbf0}\ket\phi\ket\eta .
 \end{aligned}
\]
Starting from $\ket{\mathbf1}\ket\psi\ket0$, we apply $V$ and flip all flags to obtain $\ket{\mathbf0}\,U\ket\psi\ket\eta$, which equals the second line with $\ket\phi=U\ket\psi$.
Applying $V^\dagger$ then erases the readout register completely while leaving $U\ket\psi$ intact.

\paragraph{Keeping the spread bound for general Clifford blocks.}
For arbitrary Clifford blocks $C_j$, we flag only the $T$ gates, as in~\cite[Corollary~5.11]{fs26}.
The key observation comes from Kim and Laakkonen~\cite[proof of Theorem~6]{kl25}.
Each controlled $T$ gate uses a constant number of bounded-arity layers, so inserting empty $T$ layers where needed preserves the spread bound $\mO(\ell)$ and the layer count $\mO(d+1)$.
With all flags off, the circuit now implements the residual Clifford $C_{\rm off}=C_d\cdots C_0$, meaning $V\ket{\mathbf0}\ket\phi\ket0 = \ket{\mathbf0}\,C_{\rm off}\ket\phi\ket\eta$.
After running $V$ with flags on and flipping the flags, we apply $C_{\rm off}$ to the data register using~\cref{lem:clean-clifford}, obtaining
\[
    \ket{\mathbf0} C_{\rm off}U\ket\psi\ket\eta
    = V\ket{\mathbf0} U\ket\psi\ket0
\]
up to a global phase, so applying $V^\dagger$ again restores the readout register to zero.

Applying the forward reduction to this circuit therefore preserves the size and multiplicative depth bounds for every requested formula.
Including the reversals of the two evaluations in~\cref{sec:uf-needs}, we use a constant number of classical oracle layers.
All remaining gates take constant depth.
The number of requested bits and the total width outside the oracles remain bounded by $\poly(n,d)\,\ell^{\mO(d+1)}$.
\end{proof}

\clearpage
\part{Evaluating the classical functions via matrix products}\label{part:oracle}

We first reduce the formulas of~\cref{thm:reduction} to matrix products over $\F_2$.
Formula size controls the matrix dimension, while multiplicative depth controls the number of factors.

\stepcounter{section}
\begin{lemma}[From formulas to iterated matrix multiplication]\label{lem:formula-product}
Let $f$ be a formula with XOR gates of arbitrary fan-in and binary AND gates.
If $f$ has size $S$ and multiplicative depth $m$, then
\[
    f(x)=(M(x)^k)_{s,t},\qquad w=\mO(S),\qquad k=\mO(2^m),
\]
where $M(x)$ is a $w\times w$ binary matrix whose entries are constants or single input bits.
\end{lemma}

\begin{proof}
We use Valiant's construction of an arithmetic branching program from a formula~\cite[proof of Theorem~1]{valiant79algebra}.
Merge consecutive XOR gates and apply the path rules of~\cref{sec:paths}.
Each formula node adds at most two vertices, so $w=\mO(S)$.
An XOR adds two edges to the longest branch, regardless of its fan-in.
An AND joins two graphs in series with one extra edge.
Thus the maximum path length $p_m$ at multiplicative depth at most $m$ satisfies
\[
    p_0\le 3,\qquad p_m\le 2p_{m-1}+3,\qquad p_m\le 6\cdot 2^m-3.
\]
Following~\cite[Lemma~4]{koiran12}, add a loop of weight one at the sink $t$.
Let $M(x)$ be the resulting adjacency matrix.
For $k\ge p_m$, each $s$--$t$ path extends uniquely to a length-$k$ walk by repeating the loop.
The weights are unchanged, so $(M(x)^k)_{s,t}=f(x)$.
\end{proof}

\paragraph{The two classical oracles.}
In~\cref{sec:uf-needs} we obtained formulas for every bit of $F^{-1}$ and the final Pauli frame.
Each has size $S\le\ell^{\mO(d+1)}$ and multiplicative depth $m=\mO(d+1)$.
By~\cref{lem:formula-product}, each bit is an entry of a product of $k$ identical matrices with
\[
    w\le\ell^{\mO(d+1)},\qquad k\le 2^{\mO(d+1)}.
\]
The spread $\ell$ affects the dimension but leaves the length bound unchanged.
We can therefore evaluate both oracles using the following theorem.

\begin{theorem}[Matrix products]\label{thm:oracle}
Let $M=(M_0,\dots,M_{k-1})$ be a word of $k$ matrices in $\F_2^{w\times w}$ and let $B(M)=M_0\cdots M_{k-1}$.
There is an exact constant-depth circuit over $\{H,S,T,\CNOT,\FO\}$ implementing the clean oracle
\[
    \ket M\ket Z\ket{0^a}\longmapsto\ket M\ket{Z\oplus B(M)}\ket{0^a} .
\]
Its width, including the $a$ auxiliary qubits, is $(kw)^{\mO(L(k))}$, where $L(k)=4^{\log^* k}$.
\end{theorem}

\clearpage
\paragraph{Applying the matrix oracle.}
To implement~\cref{eq:circuit-uf} in constant depth, we still need $U_F$ and $F_{\rm out}$.
For $U_F$ we need the $M$ bits of $F^{-1}$.
For $F_{\rm out}$ we need the $2n$ bits of the final Pauli frame.
Within each classical oracle layer, we use~\cref{thm:oracle} to evaluate all requested bits in parallel.

\begin{corollary}[Circuit compression via matrix products]\label{cor:correction-width}
Under the assumptions of~\cref{thm:reduction}, $U_F$, $F_{\rm out}$ and $U$ admit exact, clean implementations over $\{H,S,T,\CNOT,\FO\}$.
Each has constant depth and width at most
\[
    \poly(n,d)\,\ell^{\mO\left((d+1)\,4^{\log^* d}\right)}.
\]
In particular, for an $n$-qubit Clifford+$T$ circuit of depth $D$, the width is at most
\[
    \poly(n)\,2^{\mO\left(D\,4^{\log^* D}\right)}.
\]
\end{corollary}

\begin{proof}
For each formula in~\cref{lem:formula-product}, fanout prepares $k$ copies of $M(x)$ in constant depth.
We apply~\cref{thm:oracle}, XOR entry $(s,t)$ into the target, and reverse the computation and preparation.
Since $k\le 2^{\mO(d+1)}$, we have $\log^* k\le\log^* d+\mO(1)$.
Using $w\le\ell^{\mO(d+1)}$, we obtain width per bit at most
\[
    (kw)^{\mO\left(4^{\log^* k}\right)}
    \le \ell^{\mO\left((d+1)\,4^{\log^* d}\right)}.
\]
By~\cref{thm:reduction}, both the number of bits and the width outside the oracles are at most $\poly(n,d)\,\ell^{\mO(d+1)}$.
Multiplying the cost per bit by this bound gives the claimed width.

For $U_F$, we compute the quadratic map $F$, swap registers, and erase $x$ using $F^{-1}(F(x))=x$.
For $F_{\rm out}$, we compute the $2n$ frame bits, apply $Z^{f_z^{\rm out}}X^{f_x^{\rm out}}$, and uncompute the bits.
Both procedures use only constant additional depth by~\cref{sec:uf-needs}.

To implement $U$ cleanly, we apply the same construction to the flagged circuit of~\cref{sec:cleaning}.
Flagging changes $d+1$ and $\ell$ by at most constant factors.
The reverse pass erases $\ket\eta$ within the same width bound.
By~\cref{thm:reduction}, the remaining operations take constant depth and fit within this bound.
This restores every auxiliary qubit and preserves entanglement with any reference system.
For ordinary depth $D$, keeping each Clifford layer separate gives $d=\mO(D)$ and $\ell=\mO(1)$.
\end{proof}

The rest of this part proves~\cref{thm:oracle}.
In~\cref{part:main} we return to the correction formulas to remove the factor $4^{\log^* D}$.

\addtocounter{section}{-1}
\section{The catalytic identity}\label{sec:pivots}
\setcounter{theorem}{3}
Williams~\cite[Lemma~3.1]{williams26} extends Ragavan's scalar identity for odd cycles~\cite[\S4.3]{rag26} to matrix products.
The resulting catalytic identity expresses the product as the sum of two evaluations of one function.
Each summand of the function reads only one input matrix.
The two evaluations differ by a shift involving shorter products.
We derive the identity and show how Hadamard interference lets us extract the product without performing the shift.
In~\cref{sec:flattening} we use this construction to shorten the product, completing the proof of~\cref{thm:oracle} in~\cref{sec:constant-depth}.

\subsection{Three matrices and two evaluations}\label{sec:matrix-problem}\label{sec:williams}

In catalytic computation, an algorithm may borrow workspace in an arbitrary initial state as long as it restores that state at the end~\cite{bckls14}; we call these borrowed bit strings \emph{masks}.
As a warmup, let $M=(M_0,M_1,M_2)$ be three binary matrices of compatible dimensions, and pair each $M_i$ with an arbitrary binary mask $Y_i$ of the same shape, writing $Y=(Y_0,Y_1,Y_2)$.
Exposing one input matrix at a time, called the \emph{pivot}, while placing masks in the other two positions gives
\[
    A(Y)=M_0Y_1Y_2+Y_0M_1Y_2+Y_0Y_1M_2 .
\]

\begin{lemma}[Three matrices]\label{lem:three-matrix-pivot}
For all input matrices $M_i$ and matching masks $Y_i$ over $\F_2$,
\begin{equation}\label{eq:pivot-three}
    A(Y)+A(Y+M)=M_0M_1M_2 .
\end{equation}
\end{lemma}

\begin{proof}
Expanding $A(Y+M)$ and grouping terms by the number of masks, the two-mask terms recover $A(Y)$, while the remaining terms sum to
\[
    2\bigl(Y_0M_1M_2+M_0Y_1M_2+M_0M_1Y_2\bigr)+3M_0M_1M_2 .
\]
Each one-mask term appears twice (once for each choice of pivot outside that mask), and the full product appears three times, so reducing modulo two leaves $M_0M_1M_2$.
\end{proof}

The expansion uses distributivity alone and keeps the factors in order (for instance, both occurrences of $M_0Y_1M_2$ keep $Y_1$ in the middle).
Consequently, the identity holds for any noncommuting rectangular matrices of matching dimensions.

\paragraph{Catalytic evaluation and why order matters.}
Abstractly, suppose a subroutine shifts a register $Y$ of unknown initial contents by a vector $v$.
To extract a target value $t$ catalytically, it suffices that $A$ satisfy the following shift property.

\begin{lemma}[Catalytic evaluation]\label{lem:catalytic-evaluation}
Let $A\colon\F_2^u\to\F_2^m$, $v\in\F_2^u$, and $t\in\F_2^m$.
If $A(Y)+A(Y+v)=t$ for all $Y\in\F_2^u$, then two evaluations of $A$ and two shifts by $v$ implement
$(Y,Z)\mapsto(Y,Z+t)$.
\end{lemma}

\begin{proof}
Use the current contents of $Y$ at each evaluation. The successive register values are
\[
\begin{array}{lll}
\toprule
\text{Operation} & \text{Mask} & \text{Target}\\
\midrule
\text{Add the first evaluation} &Y&Z+A(Y)\\
\text{Shift the mask} &Y+v&Z+A(Y)\\
\text{Add the second evaluation} &Y+v&Z+A(Y)+A(Y+v)=Z+t\\
\text{Restore the mask} &Y&Z+t\\
\bottomrule
\end{array}
\]
The last shift restores $Y$ since $v+v=0$.
\end{proof}

In~\cref{lem:catalytic-evaluation}, the order of operations is essential: moving the first shift past the second evaluation would add $A(Y)$ twice and leave $Z$ unchanged, so the evaluation and the shift fail to commute whenever $t\ne0$.
For three matrices we can shift directly by the inputs; for seven matrices, the shift between the two evaluations consists of triple products.

\subsection{Keeping the matrices in order}\label{sec:tables}

The next step is a product of seven matrices, $M_0M_1\cdots M_6$.
Because $7 = 2\cdot 3 + 1$, each term can expose one input matrix as its pivot and cover the remaining six positions with two masks of three positions each.
The shift between the two evaluations then consists of products of three matrices, which~\cref{lem:three-matrix-pivot} already supplies.

Each term is fixed by its pivot $p$ and the two disjoint triples $U,V$ covering the remaining positions.
Consider the two splittings
\[
 \underbrace{M_0M_1M_2}_{012}\,
 \underbrace{M_3M_4M_5}_{345}\,M_6
 \qquad\text{and}\qquad
 \underbrace{M_0M_1}_{01}\,M_2\,
 \underbrace{M_3M_4M_5}_{345}\,\underbrace{M_6}_{6}.
\]
In the first splitting, the pivot is $M_6$ and the masks sit on $012$ and $345$; in the second, the pivot is $M_2$ and the masks sit on $345$ and $016$.
Sharing the mask $Y_{345}$ between consecutive terms is what makes cross terms cancel in~\cref{sec:pivot-identity}.
Contiguous triples alone cannot form the odd closed walk required there (their disjointness graph is a forest), so non-contiguous triples such as $016$ are unavoidable.
For $016$, however, the product $M_2 Y_{345}$ must be inserted into the gap between positions $1$ and $6$: replacing $M_0 M_1$ and $M_6$ by a single $w\times w$ matrix would close that gap, so we instead keep both ends of the gap open.

\begin{definition}[Joint table~\cite{williams26}]\label{def:joint-table}
Let $X\subseteq\{0,\dots,k-1\}$ be nonempty, and let $I_1,\ldots,I_r$ be its maximal intervals of consecutive positions, ordered from left to right.
For $u_i,v_i\in[w]$ define
\[
 T_X\bigl((u_1,v_1),\ldots,(u_r,v_r)\bigr)
   =\prod_{i=1}^r{\left(\prod_{p\in I_i}M_p\right)}_{u_i,v_i},
\]
where the inner products follow increasing position.
A mask $Y_X$ on $X$ is an arbitrary binary table indexed by the same tuples $((u_1,v_1),\ldots,(u_r,v_r))\in([w]\times[w])^r$.
\end{definition}

For example, $T_{016}((a,b),(c,d))={(M_0M_1)}_{a,b}{(M_6)}_{c,d}$, whereas a general mask $Y_{016}$ has $w^4$ independent binary entries and need not factor into two matrices.

To combine tables while keeping the matrices in order, we define a \emph{gluing} operation $\star$.
Informally, $P\star Q$ arranges two tables on disjoint sets of positions in position order and multiplies them.
Because each table remembers its own positions, the positions fix the order of the factors rather than the written order of $P$ and $Q$.
Formally, gluing tables $P$ and $Q$ on disjoint sets of positions yields a table $P\star Q$ on their union: whenever an interval of $P$ meets an interval of $Q$, we identify the two touching indices and sum the product of their entries over that common index.
All unmatched interval endpoints remain the outer indices of $P\star Q$.
For two matrices on neighboring intervals this is ordinary matrix multiplication, whereas for a two-interval table it fills the gap.
For example, inserting a matrix $B$ on positions $2345$ into $Y_{016}$ gives
\[
    {(Y_{016}\star B)}_{a,d}
    =\sum_{b,c\in[w]}Y_{016}((a,b),(c,d))\,B_{b,c}.
\]
Writing $Y_{016}[B]$ for this $w\times w$ matrix, a two-interval mask acts as a linear map from matrices on its gap to $w\times w$ matrices, with $T_{016}[B]=M_0M_1BM_6$.
\Cref{fig:seven-pivot}(b) illustrates gluing three factors.

\begin{lemma}[Ordered gluing~{\cite[\S3]{williams26}}]\label{lem:gluing}
On disjoint sets of positions, gluing is bilinear, associative and commutative.
Moreover, $T_U\star T_V=T_{U\cup V}$.
\end{lemma}

\begin{proof}
Fix the outer indices. Every gluing order sums the same product of scalar entries in $\F_2$ over the same internal indices, establishing bilinearity, associativity, and commutativity.
When $P=T_U$ and $Q=T_V$, each internal sum contracts two consecutive matrix products by ordinary matrix multiplication, giving $T_U\star T_V=T_{U\cup V}$.
\end{proof}

In particular, swapping the arguments of $\star$ does not swap the matrix factors: for instance, $T_{\{1\}}\star T_{\{0\}}=M_0M_1$, since $M_0$ remains attached to position $0$.

\subsection{The catalytic identity for longer products}\label{sec:pivot-identity}

We now extend~\cref{eq:pivot-three} to products of $2b+1$ matrices.
The scalar version extends the cube identity~\cite{cgks98} to an odd cycle~\cite[\S4.3]{rag26} (see also~\cite{hpr26}), and Williams~\cite[Lemma~3.1]{williams26} lifts it to matrices via joint tables.
Here we state the identity for an odd closed walk, allowing a table to be revisited so that we can keep every table to at most two intervals in~\cref{sec:catalytic-levels}.

\paragraph{Seven matrices.}
For $X=\{0,\ldots,6\}$, we walk through a sequence of triples (writing $012$ for $\{0,1,2\}$) in which consecutive triples are disjoint.
Each pair of consecutive triples leaves a unique position of $X$ uncovered, which serves as the \emph{pivot} of the arrow between them.
Starting with the two splittings from~\cref{sec:tables}, consider the seven-step closed walk
\[
 012\xrightarrow{6}345\xrightarrow{2}016\xrightarrow{5}234
 \xrightarrow{1}056\xrightarrow{4}123\xrightarrow{0}456\xrightarrow{3}012 .
\]
The seven visited triples are the \emph{children} of $X$, and each arrow $U\xrightarrow{p}V$ contributes one term $Y_U\star M_p\star Y_V$ (\cref{fig:seven-pivot}(a)).
Written out as $w\times w$ matrices, their sum is
\begin{equation}\label{eq:seven-terms}
\begin{aligned}
 A_X(Y)={}&Y_{012}Y_{345}M_6+Y_{016}[M_2Y_{345}]+Y_{016}[Y_{234}M_5]+Y_{056}[M_1Y_{234}]\\
 &+Y_{056}[Y_{123}M_4]+M_0Y_{123}Y_{456}+Y_{012}M_3Y_{456} .
\end{aligned}
\end{equation}

\begin{figure}[!tbp]
\centering
\begin{tikzpicture}[
    x=0.82cm, y=0.62cm,
    mask/.style={draw=qnavy, fill=qblue!25, rounded corners=1.5pt, line width=0.5pt},
    piv/.style={draw=qnavy, fill=qpink!55, rounded corners=1.5pt, line width=0.5pt},
    lnk/.style={qnavy, line width=0.5pt, densely dotted},
    lab/.style={font=\scriptsize, inner sep=0pt},
    bnd/.style={gray!60, line width=0.4pt},
]
\newcommand{\mbar}[5]{\draw[#4] (#1+0.06,#3-0.36) rectangle (#2+0.94,#3+0.36);
  \node[lab] at ({(#1+#2+1)/2},#3) {#5};}
\newcommand{\mlink}[3]{\draw[lnk] (#1+0.94,#3+0.36) .. controls (#1+1.4,#3+0.8) and (#2-0.4,#3+0.8) .. (#2+0.06,#3+0.36);}

\node[font=\small] at (-2.6,1.55) {(a)};
\foreach \p in {0,...,6} \node[font=\scriptsize, gray] at (\p+0.5,1.05) {$\p$};
\node[font=\scriptsize, gray, anchor=east] at (-0.15,1.05) {position};

\node[lab, anchor=east] at (-0.2,0) {$012\xrightarrow{6}345$};
\mbar{0}{2}{0}{mask}{$Y_{012}$}\mbar{3}{5}{0}{mask}{$Y_{345}$}\mbar{6}{6}{0}{piv}{$M_6$}
\node[lab, anchor=west] at (7.3,0) {$Y_{012}\,Y_{345}\,M_6$};
\node[lab, anchor=east] at (-0.2,-1.3) {$345\xrightarrow{2}016$};
\mbar{0}{1}{-1.3}{mask}{$Y_{016}$}\mbar{6}{6}{-1.3}{mask}{}\mlink{1}{6}{-1.3}
\mbar{2}{2}{-1.3}{piv}{$M_2$}\mbar{3}{5}{-1.3}{mask}{$Y_{345}$}
\node[lab, anchor=west] at (7.3,-1.3) {$Y_{016}[\,M_2\,Y_{345}\,]$};
\node[lab, anchor=east] at (-0.2,-2.6) {$016\xrightarrow{5}234$};
\mbar{0}{1}{-2.6}{mask}{$Y_{016}$}\mbar{6}{6}{-2.6}{mask}{}\mlink{1}{6}{-2.6}
\mbar{2}{4}{-2.6}{mask}{$Y_{234}$}\mbar{5}{5}{-2.6}{piv}{$M_5$}
\node[lab, anchor=west] at (7.3,-2.6) {$Y_{016}[\,Y_{234}\,M_5\,]$};
\node[lab, anchor=east] at (-0.2,-3.9) {$234\xrightarrow{1}056$};
\mbar{0}{0}{-3.9}{mask}{$Y_{056}$}\mbar{5}{6}{-3.9}{mask}{}\mlink{0}{5}{-3.9}
\mbar{1}{1}{-3.9}{piv}{$M_1$}\mbar{2}{4}{-3.9}{mask}{$Y_{234}$}
\node[lab, anchor=west] at (7.3,-3.9) {$Y_{056}[\,M_1\,Y_{234}\,]$};
\node[lab, anchor=east] at (-0.2,-5.2) {$056\xrightarrow{4}123$};
\mbar{0}{0}{-5.2}{mask}{$Y_{056}$}\mbar{5}{6}{-5.2}{mask}{}\mlink{0}{5}{-5.2}
\mbar{1}{3}{-5.2}{mask}{$Y_{123}$}\mbar{4}{4}{-5.2}{piv}{$M_4$}
\node[lab, anchor=west] at (7.3,-5.2) {$Y_{056}[\,Y_{123}\,M_4\,]$};
\node[lab, anchor=east] at (-0.2,-6.5) {$123\xrightarrow{0}456$};
\mbar{0}{0}{-6.5}{piv}{$M_0$}\mbar{1}{3}{-6.5}{mask}{$Y_{123}$}\mbar{4}{6}{-6.5}{mask}{$Y_{456}$}
\node[lab, anchor=west] at (7.3,-6.5) {$M_0\,Y_{123}\,Y_{456}$};
\node[lab, anchor=east] at (-0.2,-7.8) {$456\xrightarrow{3}012$};
\mbar{0}{2}{-7.8}{mask}{$Y_{012}$}\mbar{3}{3}{-7.8}{piv}{$M_3$}\mbar{4}{6}{-7.8}{mask}{$Y_{456}$}
\node[lab, anchor=west] at (7.3,-7.8) {$Y_{012}\,M_3\,Y_{456}$};

\draw[qnavy, line width=0.5pt] (7.2,-8.45) -- (10.2,-8.45);
\node[lab, anchor=west] at (7.3,-8.95) {sum $=A_X(Y)$};

\begin{scope}[yshift=-6.9cm]
\node[font=\small] at (-2.6,1.2) {(b)};
\foreach \b in {0,...,7} \draw[bnd] (\b,0.8) -- (\b,-3.0);
\foreach \b/\l in {0/a,7/d} \node[font=\scriptsize, qnavy] at (\b,-3.35) {$\l$};
\foreach \b/\l in {2/b,3/x,6/c} \node[font=\scriptsize, qpink] at (\b,-3.35) {$\l$};
\node[font=\scriptsize, gray, anchor=east] at (-0.15,-3.35) {index};
\foreach \b in {2,3,6} \draw[qpink, line width=1.3pt] (\b,0.8) -- (\b,-3.0);

\node[lab, anchor=east] at (-0.2,0) {mask};
\mbar{0}{1}{0}{mask}{$Y_{016}$}\mbar{6}{6}{0}{mask}{}\mlink{1}{6}{0}
\node[lab, anchor=east] at (-0.2,-1.1) {pivot};
\mbar{2}{2}{-1.1}{piv}{$M_2$}
\node[lab, anchor=east] at (-0.2,-2.2) {mask};
\mbar{3}{5}{-2.2}{mask}{$Y_{345}$}

\node[anchor=north] at (3.5,-3.75)
  {$\displaystyle\bigl(Y_{345}\star M_2\star Y_{016}\bigr)_{a,d}
   =\sum_{b,x,c}Y_{016}\bigl((a,b),(c,d)\bigr)\,(M_2)_{b,x}\,(Y_{345})_{x,c}$};
\end{scope}
\end{tikzpicture}
\caption{The seven-matrix identity.
(a)~The seven terms of $A_X(Y)$, one per arrow of the walk.
Each row covers the positions $0,\ldots,6$ once.
The pink cell is the pivot, the only input matrix in the term.
The blue bars are masks; a dotted arc joins the two intervals of one mask.
Consecutive rows share a mask: the right mask of a row is the left mask of the next.
On the right each term is written as a $w\times w$ matrix, with $Y_U[B]$ for a matrix $B$ inserted into the gap of $Y_U$.
(b)~How $\star$ glues the second term.
Every factor carries its positions.
At each pink boundary two factors meet; we identify their indices and sum.
The outer indices $a$ and $d$ remain, so the term is a $w\times w$ matrix.}
\label{fig:seven-pivot}
\end{figure}

Evaluating $A_X(Y)$ computes~\eqref{eq:seven-terms} from the seven inputs and the current contents of the seven masks, adding the result into a target register.
Because every summand reads only a single input matrix (its pivot) together with two masks, no term multiplies two inputs; the seven-fold product emerges only from the difference between $A_X(Y)$ and the shifted evaluation $A_X(Y+T_{\rm child})$, where the shift
\[
    T_{\rm child}=(T_{012},T_{345},T_{016},T_{234},T_{056},T_{123},T_{456})
\]
consists of three-matrix tables (with two intervals for $016$ and $056$).
Expanding each shifted term $(Y_U+T_U)\star M_p\star (Y_V+T_V)$ by~\cref{lem:gluing} yields four pieces: both masks kept, only $Y_U$ kept, only $Y_V$ kept, and no mask kept.
The two-mask pieces reproduce $A_X(Y)$, while each mask-free piece equals $T_U\star M_p\star T_V=T_X$.
The single-mask pieces cancel in pairs; for $Y_{345}$, for example, the two contributions are
\[
 \begin{aligned}
   T_{012}\star M_6\star Y_{345}&=M_0M_1M_2\,Y_{345}\,M_6,\\
   Y_{345}\star M_2\star T_{016}=T_{016}[M_2Y_{345}]&=M_0M_1M_2\,Y_{345}\,M_6 .
 \end{aligned}
\]
In general, every term keeping only $Y_U$ equals $Y_U\star T_{X\setminus U}$, regardless of which arrow produced it; since each child has one incoming and one outgoing arrow, these terms cancel, leaving seven (an odd number of) copies of $T_X$. Hence
\[
    A_X(Y)+A_X(Y+T_{\rm child})=M_0M_1\cdots M_6 .
\]
By~\cref{lem:catalytic-evaluation}, evaluating $A_X$, shifting every mask by its triple product, evaluating again, and shifting back implements
\[
    (Y,Z)\longmapsto\bigl(Y,\;Z+M_0M_1\cdots M_6\bigr),
\]
restoring all masks while adding the seven-fold product into the target.
To perform the shift itself, each triple table $T_U$ is computed by another catalytic identity for three matrices (\cref{lem:three-matrix-pivot}); nesting these levels is the subject of~\cref{sec:catalytic-levels}.

\paragraph{The general construction.}
More generally, let $|X|=2b+1$ with $b\ge1$, and take a closed walk on $b$-element subsets of $X$ in which consecutive subsets are disjoint.
Call the visited subsets the \emph{children} of $X$, assign one mask $Y_U$ to each distinct child $U$, and write $T_{\rm child}={(T_U)}_U$.
With $M_p$ placed at position $p$, define
\[
    A_X(Y)=\sum_{U\xrightarrow{p}V}Y_U\star M_p\star Y_V,
    \qquad \{p\}=X\setminus(U\cup V),
\]
counting each traversal of an edge separately.

\begin{lemma}[Catalytic identity]\label{lem:pivot-identity}
Let the input matrices and masks $Y$ have entries in $\F_2$.
For every odd closed walk as above,
\begin{equation}\label{eq:catalytic-identity}
    A_X(Y)+A_X(Y+T_{\rm child})=T_X .
\end{equation}
\end{lemma}

\begin{proof}
Expanding each edge term in $A_X(Y+T_{\rm child})$ using~\cref{lem:gluing}, the two-mask piece cancels against the corresponding term in $A_X(Y)$, leaving
\[
   Y_U\star T_{X\setminus U}
   +Y_V\star T_{X\setminus V}
   +T_X .
\]
At every visit to a child $U$ (including the closing vertex), the incoming and outgoing edges contribute the same term $Y_U\star T_{X\setminus U}$, so all single-mask terms cancel in pairs and an odd number of copies of $T_X$ remains.
\end{proof}

Thus the product length can grow arbitrarily while the degree in the masks stays two and every summand still reads only one original matrix.
To keep the number of mask entries polynomial, we next ensure that every child uses at most two intervals.

\subsection{How the classical evaluations depend on each other}\label{sec:catalytic-levels}\label{sec:odd-walk}

In the seven-matrix example, the first evaluation of $A_X$ reads the mask $Y_{345}$ and the second must read $Y_{345}+M_3M_4M_5$.
Adding $M_3M_4M_5$ to $Y_{345}$ via the three-matrix identity itself requires two evaluations separated by a shift, so both of those evaluations must take place between the two evaluations for seven matrices.
The same nesting repeats for longer products.
Before tracing the order in which the classical circuit visits the levels, we ensure that the masks stay small at every level.

\paragraph{An odd walk with two intervals.}
A child made of $r$ intervals requires $w^{2r}$ mask bits.
Williams re-indexes with a new cyclic order at each level to keep $r$ bounded~\cite[Lemma~2.1]{williams26}; by allowing closed walks to revisit vertices, we can keep $r\le 2$ throughout the entire recursion.

\begin{lemma}[Two intervals]\label{lem:two-interval-walk}
If $X$ consists of at most two intervals and $|X|=2b+1\ge3$, there is an odd closed walk
as in~\cref{lem:pivot-identity} of length at most $4b-1$.
Every child consists of at most two intervals.
\end{lemma}

\begin{proof}
The idea is to first build a chain of $b$-sets in which consecutive sets differ by only one position, and then insert a common disjoint neighbor between every consecutive pair.

Write $X=L\cup S$, where $L$ is the longer interval and $s=|S|\le b$ (allowing $S=\varnothing$), so $|L|=2b+1-s\ge b+1$.
Let $P_i(I)$ and $Q_i(I)$ denote the first and last $i$ positions of an interval $I$, respectively.
Starting from $P_b(L)$, we slide one position at a time from the prefix of $L$ to its opposite end, and then (when $s\ge 2$) move part of that suffix into $S$:
\[
 \begin{aligned}
   A_t&=P_{b-t}(L)\cup Q_t(L) &&(0\le t\le b),\\
   A_{b+u}&=Q_{b-u}(L)\cup P_u(S) &&(1\le u<s).
 \end{aligned}
\]
Since $|L|\ge b+1$, every set in this list has size $b$, consists of at most two intervals, and shares $b-1$ elements with the next set, so consecutive sets have union of size $b+1$.
Between each consecutive pair $(A_r,A_{r+1})$, we insert their common disjoint neighbor $X\setminus(A_r\cup A_{r+1})$, which has size $b$.
During the first stage this inserted set consists of $S$ together with a middle interval of $L$, and during the second stage it consists of a prefix of $L$ together with a suffix of $S$; in both stages it has at most two intervals.

The last set in the list is $Q_b(L)$ when $s\le 1$ (where $|L|\ge 2b$) and $Q_{b-s+1}(L)\cup P_{s-1}(S)$ when $s\ge 2$ (where $b-s+1=|L|-b$).
In either case, it uses at most $|L|-b$ positions at the end of $L$ and is therefore disjoint from $A_0=P_b(L)$.
Closing the walk directly from the last set back to $A_0$ with a single edge gives an odd closed walk of length $2(b+\max\{0,s-1\})+1\le4b-1$.
\end{proof}

\paragraph{One level for each product length.}
Pad the input word on the right with identity matrices to length $m=2^h-1$, where $h=\lceil\log(k+1)\rceil$.
Each parent on $2^j-1$ positions has children on $2^{j-1}-1$ positions; since several parents may share a child, we store each table once.
Specifically, at level $j$ we concatenate all tables $T_X$ with $|X|=2^j-1$ and at most two intervals (in a fixed order) into a binary column vector $T_j$, so that $T_1$ lists the $m$ input matrices and $T_h$ lists the entries of $B(M)$.
For $j\ge 2$, we fix a walk from~\cref{lem:two-interval-walk} for each such $X$ and stack the resulting functions $A_X$ into a map $A_j$.
Every child of $X$ has size $2^{j-1}-1$ and at most two intervals, so all required masks appear in the preceding column.

\begin{lemma}[Successive shifts]\label{lem:successive-shifts}
For $2\le j\le h$ and every mask column $Y$,
\[
    A_j(Y)+A_j(Y+T_{j-1})=T_j .
\]
Each column has $\mO(m^3w^4)$ entries.
\end{lemma}

\begin{proof}
Applying~\cref{lem:pivot-identity} coordinatewise (ignoring unused masks in $Y$) yields the identity.
For a subset $X$ made of at most two intervals of fixed total size, three endpoints determine the fourth, giving $\mO(m^3)$ subsets of at most $w^4$ entries each.
\end{proof}

\paragraph{The order of the classical evaluations.}
Following Williams~\cite[\S4]{williams26}, assign each level $j\in[h]$ a register $Y_j$ with arbitrary initial contents: visiting level $j>1$ adds $A_j(Y_{j-1})$ into $Y_j$, while visiting level $1$ adds the input $T_1$ into $Y_1$.
For seven matrices ($h=3$), $T_1$ lists the inputs, $T_2$ holds the triple tables, and $T_3$ holds the full product, satisfying
\[
    \begin{aligned}
        T_3 &= A_3(Y_2)+A_3(Y_2+T_2),\\
        T_2 &= A_2(Y_1)+A_2(Y_1+T_1).
    \end{aligned}
\]
The mask $Y_{345}$ from our example is one block of $Y_2$.
After adding $A_3(Y_2)$ to $Y_3$, we shift $Y_2$ by $T_2$ using the second equation: add $A_2(Y_1)$ to $Y_2$, shift $Y_1$ by $T_1$, and add $A_2(Y_1+T_1)$ to $Y_2$.
Only then does level $3$ see the shifted mask $Y_2+T_2$ it needs, so the visits must occur in the order
\[
    3,\quad
    \underbrace{2,\quad \underbrace{1}_{Y_1\gets Y_1+T_1},\quad 2}_{Y_2\gets Y_2+T_2},
    \quad 3 .
\]

\begin{lemma}[One sweep]\label{lem:catalytic-sweep}
A sweep from $h$ down to $1$ and back, visiting $1$ once, sends each $Y_j$ to $Y_j+T_j$.
\end{lemma}

\begin{proof}
The middle visit shifts $Y_1$ by $T_1$.
Inductively, the visits strictly between the two visits to level $j$ shift $Y_{j-1}$ by $T_{j-1}$, so by~\cref{lem:successive-shifts} the two additions to $Y_j$ sum to $T_j$.
\end{proof}

For $h>1$, running a second sweep with top level $h-1$ adds $T_j$ once more (independently of the current register contents) and thus restores every borrowed register $Y_1,\dots,Y_{h-1}$ below the target.
Classically, however, this sweep runs sequentially over $\Theta(h)=\Theta(\log k)$ steps: at each level $j>1$, both evaluations read $Y_{j-1}$, and evaluating them before the lower levels shift $Y_{j-1}$ would simply cancel.
Next, we show how a quantum circuit can extract the effect of this shift without waiting for it.

\subsection{Using the hidden shift to parallelize the evaluations}\label{sec:hidden-shift}

In a quantum circuit, all levels can act at once by placing the masks in a uniform superposition, so that a single phase evaluation acts simultaneously on $Y$ and on its unknown translate $Y+T_{j-1}$.
For seven matrices, for example, level $3$ can start at the same time as level $2$.
For each output coordinate $\alpha$, the amplitudes on $Y$ and $Y+T_2$ differ by the sign ${(-1)}^{T_3[\alpha]}$, and a final layer of Hadamards turns this symmetry into a binary row $r$ satisfying $r\cdot T_2 = T_3[\alpha]$ using only the original input matrices and fresh masks.

This is an instance of the \emph{hidden linear function problem} of Bravyi, Gosset, and K\"onig~\cite{bgk18}.
To formulate it cleanly, fix a coordinate $\alpha$ at level $j>1$ and set
\[
    q(Y)=A_j(Y)[\alpha],\qquad v=T_{j-1},\qquad t=T_j[\alpha].
\]
By~\cref{lem:successive-shifts}, shifting the mask by $v$ flips $q$ by the same bit $t$ for every $Y$:
\[
    q(Y+v)=q(Y)+t .
\]
Given only circuit access to $q$ (without knowing $v$ or $t$), we want a row $r$ satisfying $r\cdot v=t$.
Writing $D_q\ket Y={(-1)}^{q(Y)}\ket Y$, the following lemma shows how Hadamard interference produces such a row~\cite[Lemma~2 of the arXiv version]{bgk18}.

\begin{lemma}[Reading one parity]\label{lem:pivot-readout}
If $q(Y+v)=q(Y)+t$ for all $Y\in\F_2^u$, every supported label $r$ of
$H^{\otimes u}D_q H^{\otimes u}\ket{0^u}$ satisfies $r\cdot v=t$.
\end{lemma}

\begin{proof}
Unlike the classical construction, which shifts the mask by $v$ between two evaluations of $q$, the initial Hadamards already place every mask $Y$ and its translate $Y+v$ in the same superposition.
Applying $D_q$ once yields
\[
    \ket{\phi}
    =D_q\left(2^{-u/2}\sum_Y\ket Y\right)
    =2^{-u/2}\sum_Y{(-1)}^{q(Y)}\ket Y .
\]
This state is symmetric under translation by $v$: for every $Y$, the two amplitudes differ by the fixed sign ${(-1)}^t$,
\[
    \braket{Y+v}{\phi}
    =2^{-u/2}{(-1)}^{q(Y+v)}
    =2^{-u/2}{(-1)}^{q(Y)+t}
    ={(-1)}^t\braket{Y}{\phi}.
\]
Thus $\ket\phi$ already encodes the relative phase between the two classical evaluations without ever computing $v$ or applying the shift.

The final Hadamards convert this symmetry into a linear constraint on $r$.
Since $\bra r H^{\otimes u}\ket Y=2^{-u/2}{(-1)}^{r\cdot Y}$, the amplitude on $\ket r$ is
\[
    c_r=\bra r H^{\otimes u}\ket{\phi}
       =2^{-u}\sum_Y{(-1)}^{q(Y)+r\cdot Y}.
\]
Because $Y\mapsto Y+v$ permutes $\F_2^u$, relabeling the summation variable gives
\begin{align*}
    c_r
    &=2^{-u}\sum_Y{(-1)}^{q(Y+v)+r\cdot(Y+v)}\\
    &=2^{-u}\sum_Y{(-1)}^{q(Y)+t+r\cdot Y+r\cdot v}\\
    &={(-1)}^{t+r\cdot v}\,2^{-u}\sum_Y{(-1)}^{q(Y)+r\cdot Y}\\
    &={(-1)}^{t+r\cdot v}c_r .
\end{align*}
Whenever $r\cdot v\ne t$, the contributions from $Y$ and $Y+v$ cancel in pairs, so $c_r\ne0$ implies $r\cdot v=t$.
\end{proof}

Applying~\cref{lem:pivot-readout} to every entry of $T_j$ (with $v=T_{j-1}$) and stacking the resulting rows into a matrix $R_j$, every supported matrix satisfies $R_j T_{j-1}=T_j$.
Each row uses its own fresh mask register (reusing the same mask bits within that row whenever a child is revisited), and evaluates a single phase with two mask bits and one input bit per monomial.
For seven matrices, the two levels satisfy
\[
    R_2T_1=T_2,\qquad R_3T_2=T_3,\qquad T_3=R_3R_2T_1 .
\]
Because preparing $R_3$ depends neither on $T_2$ nor on $R_2$, we can prepare $R_2$ and $R_3$ simultaneously; in~\cref{sec:flattening} we keep these row matrices coherent and treat them as the factors of a shorter word.

\clearpage
\section{Multiplying binary matrices in small depth}\label{sec:flattening}

With unbounded fanout, two $w\times w$ binary matrices can be multiplied in constant depth: each output entry is a parity of pairwise products,
\[
    {(AB)}_{a,c}=\bigoplus_{b=1}^w A_{a,b}B_{b,c}.
\]
We fan out the matrix entries, compute all products in parallel using Toffoli gates, add their parities into the output register, and uncompute the Toffolis and fanouts.
Because all entries share the same layers, the depth is independent of $w$, and a balanced tree multiplies $k$ matrices in $\lceil\log k\rceil$ steps.

By allowing the matrix dimension $w$ to grow, we can cut down the number of factors much faster: in one constant-depth round, we replace $k$ matrices by $\lceil\log(k+1)\rceil$ larger matrices (for example, seven matrices become three, and a second round leaves two).
This gives two ways to finish the product:
\begin{enumerate}
    \item After one round, multiply the remaining factors in a balanced tree, achieving depth $\mO(\log\log k)$ and width $\poly(kw)$.
    \item Repeat the reduction until at most two factors remain and compress the resulting rounds to constant depth at width ${(kw)}^{\mO(L(k))}$, proving~\cref{thm:oracle}.
\end{enumerate}
Both circuits add $B(M)=M_0\cdots M_{k-1}$ into a target register and restore all auxiliary qubits.

\paragraph{Computing the whole product.}
Each formula in~\cref{thm:reduction} needs only one product entry by~\cref{lem:formula-product}.
Computing all $w^2$ entries in parallel takes the same depth and lets us use the output in further rounds.
Each input entry is a constant or a single record bit, so fanout prepares the matrices in constant depth.
We XOR the requested entry into its target and reverse the computation and preparation.

\subsection{All levels in one round}\label{sec:one-round}

Recall the columns $T_j$ from~\cref{sec:catalytic-levels}, obtained after padding the input word on the right with identity matrices to length $m=2^h-1$, where $h=\lceil\log(k+1)\rceil$.
Let $d_j$ be the number of entries of $T_j$, listing matrix entries in row-major order so that $T_1$ lists the $m$ input matrices ($d_1=mw^2$) and $T_h$ lists their product ($d_h=w^2$).

\begin{lemma}[One parallel round]\label{lem:parallel-round}
For $k\ge3$, a constant-depth circuit over $\{H,S,T,\CNOT,\FO\}$ of width $\poly(kw)$ prepares a superposition of factor tuples
\[
    R_h,\ R_{h-1},\ \ldots,\ R_2,\ T_1,
    \qquad R_j\in\F_2^{d_j\times d_{j-1}} ,
\]
while preserving the input $M$ and restoring all internal scratch qubits.
For each basis input, every tuple of factors with nonzero amplitude satisfies
\begin{equation}\label{eq:shorter-product}
    R_j T_{j-1}=T_j\quad(2\le j\le h),
    \qquad R_h R_{h-1}\cdots R_2 T_1=T_h .
\end{equation}
All dimensions are at most $\mO(k^3w^4)$.
\end{lemma}

Notice that the individual matrices $R_j$ may vary across the superposition, yet their product is fixed because each $R_j$ is constrained on the specific vector $T_{j-1}$; the circuit never computes the intermediate columns $T_2,\ldots,T_{h-1}$.

\begin{proof}
\textbf{Register allocation.}
For each level $j\ge 2$ and coordinate $\alpha\in[d_j]$, allocate a private register of $d_{j-1}$ mask qubits with basis label $Y$, and set $q_{j,\alpha}(Y)=A_j(Y)[\alpha]$.
Within a given row, every occurrence of the same child entry must read the same mask qubit (for example, both terms containing $Y_{345}$ in~\cref{eq:seven-terms} must share the same table so that their cross terms cancel).
Distinct rows, however, use disjoint mask registers even when they reference the same child; only the entries of the original input matrices serve as shared controls across rows.

\paragraph{Preparing the rows.}
Apply Hadamards to all mask qubits, and for each row $(j,\alpha)$ apply the diagonal phase ${(-1)}^{q_{j,\alpha}(Y)}$.
Each monomial in the exponent comes from one arrow of the walk and one choice of internal indices, taking the form $y_a x y_b$ where $y_a,y_b$ are mask bits and $x$ is an input entry.
This phase is implemented by a $CCZ$ gate (or a $CZ$ or identity gate when $x$ is a fixed $1$ or $0$ from the right-hand identity padding).
All of these diagonal gates commute and therefore run in constant depth by~\cref{cor:parallel-phases}, including the fanouts and their inverses.
Finally, apply Hadamards to all mask qubits again and retain the resulting rows coherently.

Fix a basis input $M$. By~\cref{lem:pivot-readout}, every supported row $r_{j,\alpha}$ satisfies
\[
    r_{j,\alpha}\cdot T_{j-1}=T_j[\alpha].
\]
Because the row registers are disjoint, these equations hold simultaneously for every supported tuple; stacking the rows gives $R_j T_{j-1}=T_j$, and substituting from $j=h$ down to $j=2$ yields~\cref{eq:shorter-product}.
The rightmost factor $T_1$ is simply a copy of the input entries in the prescribed order.

\paragraph{Counting the wires.}
By~\cref{lem:successive-shifts}, each dimension satisfies $d_j=\mO(m^3w^4)$, so each row uses $\mO(m^3w^4)$ mask qubits.
For a single arrow $U\xrightarrow{p}V$, the two children have at most two intervals each and the pivot adds one more; gluing these at most five intervals into the one or two intervals of $X$ sums over at most four internal indices, producing at most $w^4$ monomials per arrow for fixed outer indices.
Since each walk has $\mO(m)$ arrows by~\cref{lem:two-interval-walk}, each row uses $\mO(mw^4)$ phase gates and $\mO(mw^4)$ fanout wires.
Summing over all $\sum_{j=2}^h d_j$ rows with $m<2k+1$ gives total width $\poly(kw)$.
\end{proof}

\subsection{Seven matrices become three, then two}\label{sec:shortening}

Consider the two binary matrices
\[
    U=\begin{pmatrix}1&1\\0&1\end{pmatrix},
    \qquad V=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
They do not commute ($UV\ne VU$), so matrix order matters.
\Cref{fig:shorter-word} traces the product $U V I V U V U$ through two rounds.
In this example we omit triples not visited by the seven-matrix walk of~\cref{sec:pivot-identity}: their masks never enter the top-level phase, so the two Hadamard layers return the corresponding columns of $R_3$ to zero, allowing us to omit the matching rows of $R_2$ as well.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  factor/.style={gate,minimum width=1.04cm,minimum height=6.8mm,fill=qblue!16},
  rows/.style={factor,minimum width=2.15cm,fill=qpinklight!65},
  dim/.style={font=\footnotesize,text=qnavy},
  tag/.style={font=\small\sffamily\bfseries,text=qnavy,anchor=west}]
  \node[tag] at (0,0) {Input};
  \node[tag] at (0,-1.92) {Round 1};
  \node[tag] at (0,-3.84) {Round 2};
  \foreach \x/\letter in {2.65/U,3.83/V,5.01/I,6.19/V,7.37/U,8.55/V,9.73/U}{
    \node[factor,fill=white] at (\x,0) {$\letter$};
    \node[dim] at (\x,-.60) {$2\times 2$};
  }
  \node at (10.91,0) {$=$};
  \node at (12.36,0) {$\begin{pmatrix}1&1\\1&0\end{pmatrix}$};
  \foreach \x/\name/\size in {3.68/R_3/4\times52,6.19/R_2/52\times28}{
    \node[rows] at (\x,-1.92) {$\name$};
    \node[dim] at (\x,-2.52) {$\size$};
  }
  \node[factor,minimum width=2.15cm] at (8.70,-1.92) {$T_1$};
  \node[dim] at (8.70,-2.52) {$28\times1$};
  \node[rows,minimum width=3.12cm] at (4.39,-3.84) {$R$};
  \node[factor,minimum width=3.12cm] at (7.99,-3.84) {$x$};
  \node[dim] at (4.39,-4.44) {$4\times1692$};
  \node[dim] at (7.99,-4.44) {$1692\times1$};
  \foreach \y in {-1.92,-3.84}{
    \node at (10.91,\y) {$=$};
    \node at (12.36,\y) {$\left(\begin{smallmatrix}1\\1\\1\\0\end{smallmatrix}\right)$};
  }
  \foreach \y in {0,-1.92}{
    \draw[->,qnavy,thick] (6.19,\y-.86) -- (6.19,\y-1.42);
  }
\end{tikzpicture}
\caption{Two rounds for seven binary matrices.
Each line gives the factors in multiplication order, with their dimensions underneath.
Blue boxes list entries of the preceding factors.
Pink boxes contain rows prepared in parallel from those same factors.
Both rounds preserve the four entries of the original product in row order.}\label{fig:shorter-word}
\end{figure}

\paragraph{First round.}
Here $T_1$ has $7\cdot 4=28$ entries.
Five of the seven visited triples form a single interval and the remaining two ($016$ and $056$) have two intervals each, so $T_2$ has $5\cdot 2^2 + 2\cdot 2^4 = 52$ entries.
Preparing $R_3$ and $R_2$ in parallel guarantees $R_3R_2T_1=T_3$ on every supported branch, even though neither preparation ever reads the $52$ entries of $T_2$.

\paragraph{Second round.}
The output of the first round consists of three rectangular matrices $A=R_3$, $B=R_2$, and $C=T_1$.
To keep the dimensions small in this example, we apply~\cref{lem:three-matrix-pivot} directly without square padding (as noted in~\cref{sec:williams}, its proof requires only matching dimensions).
For masks $P,Q,S$ of matching shapes,
\[
    g(P,Q,S)=AQS+PBS+PQC,\qquad
    g(P,Q,S)+g(P+A,Q+B,S+C)=ABC .
\]
Let $x$ concatenate the entries of $A,B,C$ in order, giving length $4\cdot52+52\cdot28+28=1692$.
Applying~\cref{lem:pivot-readout} to each of the four output entries yields four rows forming a matrix $R$ such that every supported choice satisfies
\[
    Rx=ABC=R_3R_2T_1=T_3 .
\]
Four inner products now recover the answer; although $x$ varies across the superposition from the first round, every supported branch yields the same product $T_3$.

\paragraph{Repeating the reduction on a superposition.}
For the general iteration, we embed every rectangular factor into the upper-left corner of a common square matrix, padding unused entries with zeros.
Because adjacent inner dimensions match, the padded entries contribute nothing to the product, and the desired $w^2$ answer entries sit at the top of the first column.
After row-major flattening into the next round's $T_1$, those answer entries occupy fixed known positions, so after any number of rounds we locate the original answer by composing these fixed index maps.

Each new round uses the preceding factors only as controls and leaves their computational-basis labels untouched.
Writing $s$ for the basis labels of all preceding registers and $z$ for the new factors, the round acts as
\[
    \sum_s a_s\ket s\ket0
    \longmapsto
    \sum_s a_s\ket s\sum_z b_{z\mid s}\ket z .
\]
Because distinct labels $s$ remain orthogonal and~\cref{lem:parallel-round} applies conditional on each fixed $s$, every supported pair $(s,z)$ still yields the exact product of the original basis input $M$.
We retain all intermediate registers until the final answer has been copied out.

\subsection{Polynomial width}\label{sec:poly-matrix-width}

\begin{corollary}[One round followed by a balanced tree]\label{cor:matrix-poly-width}
The clean XOR oracle for $k$ binary $w\times w$ matrices has an exact implementation over
$\{H,S,T,\CNOT,\FO\}$ of depth $\mO(\log\log k)$ and width $\poly(kw)$.
\end{corollary}

Note that the depth depends only on the number of matrices $k$, not on their dimension $w$.

\begin{proof}
For $k\le 2$, we either copy the single matrix or multiply the two matrices directly in constant depth.
Otherwise, we apply~\cref{lem:parallel-round} once to obtain $h=\lceil\log(k+1)\rceil$ factors, then multiply neighboring pairs in parallel across $\lceil\log h\rceil$ balanced-tree levels (carrying any unpaired factor forward).
Each tree level has constant depth and width $\poly(kw)$, and we retain all intermediate inputs so the tree can be reversed.

Let $E$ denote this forward evaluator together with copying the answer into a fresh register.
For each basis word $M$, every supported branch produces the same product $B(M)$, which therefore factors out as
\[
    E\ket M\ket0\ket0=\ket M\ket{\eta_M}\ket{B(M)} ,
\]
where $\ket{\eta_M}$ may depend on $M$.
Applying parallel $\CNOT$ gates from the answer register into the target $\ket Z$ and then reversing $E$ yields
\begin{equation}\label{eq:matrix-clean}
    \ket M\ket0\ket0\ket Z
    \longmapsto
    \ket M\ket0\ket0\ket{Z\oplus B(M)} .
\end{equation}
Uncomputing $E$ erases all intermediate phases and auxiliary registers (including the prepared rows), and linearity extends the oracle to arbitrary superpositions and inputs entangled with a reference system.
\end{proof}

\subsection{Compressing a circuit with one matrix round per pass}\label{sec:matrix-pass}
To compress the $\log^* k$ rounds of matrix reduction into constant depth in~\cref{sec:constant-depth} without circularity, we first bootstrap a fixed-depth circuit compression lemma using only the single-round oracle of~\cref{cor:matrix-poly-width}.
We convert the formulas of~\cref{thm:reduction} to products via~\cref{lem:formula-product} and evaluate them using~\cref{cor:matrix-poly-width}.
This gives a shallower circuit over the same gates, so we can repeat until the depth reaches an absolute constant.

\begin{lemma}[Repeated passes]\label{lem:sharper-collapse}
There is an absolute constant $h_*$ such that every circuit of depth $a$ and width $p$ over $\{H,S,T,\CNOT,\FO\}$ has a clean implementation over the same gates of depth at most $h_*$ and width
\begin{equation}\label{eq:sharper-collapse}
    p^{\mO(a\log^2 a)} .
\end{equation}
\end{lemma}

Two applications explain the form of this bound.
In~\cref{sec:constant-depth} we compress groups of matrix rounds, each of fixed depth.
In~\cref{sec:permutation-budget} we need the dependence on $a$ to control the width of the permutation recursion.

\begin{proof}
By padding with an unused wire if necessary, assume $p\ge 2$; for $a\le h_*$ (chosen below with $h_*\ge 4$) no compression is needed, so assume $a\ge 2$.

\paragraph{One pass.}
Flagging every gate as in~\cref{sec:cleaning} gives a circuit of depth $\mO(a)$ on $\mO(pa)$ wires.
We keep each elementary Clifford layer separate, inserting empty $T$ layers where needed.
Even a fanout gate has symplectic spread at most $2p$ on the original wires, and its controlled version uses fanouts on $\mO(p)$ wires within a layer, so we may apply~\cref{thm:reduction} with $d=\mO(a)$ and $\ell=\mO(p)$.
By~\cref{lem:formula-product}, the resulting matrix products have length and dimension
\[
    k\le 2^{\mO(a)},\qquad w\le p^{\mO(a)} .
\]
Note that although a wide XOR adds vertices to a path graph, any single path visits only one summand, keeping the product length $k$ independent of $p$.

In each classical oracle layer we evaluate all matrix products in parallel using~\cref{cor:matrix-poly-width}.
This takes depth $\mO(\log\log k)=\mO(\log a)$ and width $\poly(kw)=p^{\mO(a)}$ per bit.
The constant number of oracle layers includes all reversals.
We count the $\poly(p,a)\,p^{\mO(a)}$ requested bits and fanout copies, absorbing polynomial factors in $a$ into the width exponent.
One pass therefore yields a circuit of depth $a'$ and width $p'$ satisfying
\begin{equation}\label{eq:matrix-pass}
    a'\le b(a):=c\lceil\log a\rceil,\qquad
    p'\le p^{ca}
\end{equation}
for an absolute integer $c$.

\paragraph{Repeating the pass.}
Since $b(a)=\mO(\log a)$, we can choose an absolute cutoff $h_*\ge 4$ large enough that for every $a>h_*$,
\[
    b(a)<a,\qquad c\,b(a)^2\le a .
\]
We repeat the pass until the depth is at most $h_*$, using $b(a)$ as the input depth bound for the next pass (padding with empty layers if needed).
Because each pass acts on the full preceding circuit and restores its own scratch, the final width is at most $p^{E(a)}$, where
\[
   E(a)=
   \begin{cases}
       1 & a\le h_*,\\
       ca\,E(b(a)) & a>h_* .
   \end{cases}
\]
Strong induction on $a$ first gives $E(a)\le a^2$: the base case $a\le h_*$ is immediate, and for $a>h_*$ we have
\[
   E(a)\le ca\,b(a)^2\le a^2 .
\]
Retaining the middle expression and substituting $b(a)=c\lceil\log a\rceil$ gives $E(a)=\mO(a\log^2 a)$, proving the lemma.
\end{proof}

\begin{corollary}[Fixed depth to depth $h_*$]\label{cor:fixed-depth}
For every fixed $a$ and $p\ge 2$, compression to depth $h_*$ costs width at most $p^{c_a}$
for a constant $c_a$ independent of $p$.
\end{corollary}

Because this corollary relies only on a single matrix round followed by a balanced tree, we can apply it in~\cref{sec:constant-depth} to compress constant-size groups of matrix rounds.

\subsection{Constant depth}\label{sec:constant-depth}

To achieve constant depth in~\cref{thm:oracle}, we repeat the parallel reduction of~\cref{lem:parallel-round} until at most two matrices remain, rather than finishing with a balanced tree.
Although all levels within a single round run in parallel, successive rounds are sequential because the rows prepared in one round become the input matrices to the next.
We bound the number of rounds and their widths, and then compress the rounds in constant-size groups without increasing the base of the width exponent.

\begin{proof}[Proof of~\cref{thm:oracle}]
If $k=1$, copying the single matrix takes constant depth and width $\mO(w^2)$, so assume $k\ge 2$ (hence $kw\ge 2$).
Write $k_i$ and $w_i$ for the word length and padded square matrix dimension after $i$ rounds (as in~\cref{sec:shortening}), starting from $k_0=k$ and $w_0=w$, and stop at the first $r\ge 0$ with $k_r\le 2$.
By~\cref{lem:parallel-round}, there is an absolute constant $C$ such that
\begin{equation}\label{eq:matrix-rounds}
    k_{i+1}=\lceil\log(k_i+1)\rceil,\qquad
    w_{i+1}\le Ck_i^3w_i^4 .
\end{equation}

\paragraph{Number of rounds.}
Let $u_i$ be the largest word length that drops to at most two factors in at most $i$ rounds.
Since one round maps length $k$ to $\lceil\log(k+1)\rceil$, a word reaches length at most $u_i$ in one round precisely when its length is at most $2^{u_i}-1$, so
\[
    u_0=2,\qquad u_{i+1}=2^{u_i}-1,\qquad
    (u_0,u_1,u_2,u_3,\ldots)=(2,3,7,127,\ldots).
\]
To compare $u_i$ with the tower function $s_0=1$, $s_{i+1}=2^{s_i}$, note that $u_0=s_0+1$ and $u_i\ge s_i+1$ implies $u_{i+1}\ge 2s_{i+1}-1\ge s_{i+1}+1$.
Since $k\le s_{\log^* k}$ by definition of $\log^*$, it follows that $r\le\log^* k$.

\paragraph{Width across rounds.}
Set $B=\log(kw)$. Since $k_i\le k$, iterating the dimension recurrence in~\cref{eq:matrix-rounds} gives
\[
    \log w_i
    \le 4^i\log w+\mO(B)\sum_{j=0}^{i-1}4^j
    =\mO(4^i B).
\]
Each round has width polynomial in its current length and dimension, so even while keeping all earlier registers, the uncompressed width through round $i$ is at most $2^{\mO(4^i B)}$ (the base $4$ comes from the four boundary indices of a two-interval table).

\paragraph{Grouping the rounds.}
By~\cref{cor:fixed-depth}, any fixed number of rounds compresses to depth at most $h_*$.
Appending and compressing one round at a time, however, would raise the accumulated width to a constant power at every step; if that power exceeds $4$, repeated compression would dominate the table growth.
Instead, let $c=c_{2h_*}$ be the fixed exponent from~\cref{cor:fixed-depth} for compressing the composition of two depth-$h_*$ circuits back to depth $h_*$, and choose a constant group size $b$ satisfying $4^b>2c$.
Partition the $r$ rounds into consecutive groups of size $b$ (placing any shorter remainder group first), and compress each group separately to depth $h_*$.
Each group has depth $\mO(b)$ before compression, so compressing a group ending at round $i$ raises its uncompressed width $2^{\mO(4^i B)}$ to a $b$-dependent power, giving width at most $2^{C_b 4^i B}$; here $C_b$ depends on $b$, whereas the exponent $c$ for joining groups remains fixed.

\paragraph{Joining the groups.}
Starting from the first group, we maintain a depth-$h_*$ circuit implementing the first $i$ rounds, introducing new wires only when appending the group that uses them.
Writing $W_i$ for its total width (including all retained registers and compression ancillas), composing the prefix with the next depth-$h_*$ group has depth at most $2h_*$, so compressing it back to depth $h_*$ gives
\[
    W_i\le {\bigl(W_{i-b}+2^{C_b4^i B}\bigr)}^c .
\]
Setting $J_i=\log W_i$ and adjusting the constant to $C'_b$, we obtain
\begin{align*}
    J_i &\le cJ_{i-b}+C'_b4^i B,\\
    \frac{J_i}{4^i B}
    &\le \frac{c}{4^b}\frac{J_{i-b}}{4^{i-b}B}+C'_b .
\end{align*}
The ratio $J_i/(4^i B)$ is bounded by a constant on the first group, and each subsequent group multiplies it by $c/4^b < 1/2$ and adds $C'_b$.
Summing the geometric series yields $J_r=\mO(4^r B)$, so all $r$ rounds compile to depth at most $h_*$ and width at most
\[
    2^{\mO(4^r B)}
    \le {(kw)}^{\mO(4^{\log^* k})}
    ={(kw)}^{\mO(L(k))}.
\]

\paragraph{Reading the product and restoring the workspace.}
Finally, we multiply the remaining two factors in constant depth (covering $r=0$ without compression), using width $\poly(w_r)$, which fits inside the same bound.
Extracting the $w^2$ designated answer bits, adding them into $Z$, and reversing the entire evaluator as in~\cref{eq:matrix-clean} restores all auxiliary qubits in constant depth and completes the proof.
\end{proof}

\clearpage

\part{Evaluating Boolean formulas in~constant~depth}\label{part:main}
\section{From Boolean formulas to permutation products}\label{sec:width}

\subsection{The remaining gap to logarithmic depth}\label{sec:formula-gap}

For a depth-$D$ Clifford+$T$ circuit, \cref{cor:correction-width} gives constant depth and width
\[
    \poly(n)\,2^{\mO\left(D\,4^{\log^* D}\right)}.
\]
This guarantees polynomial width when $D\,4^{\log^* D}=\mO(\log n)$.
At $D=\Theta(\log n)$, the exponent of $n$ in this bound still grows with $n$.

To remove the factor $4^{\log^* D}$, we return to the correction formulas of~\cref{thm:reduction}.
Each has size $S\le 2^{\mO(D)}$.
Suppose every binary Boolean formula of size $S$ admits a clean constant-depth XOR oracle of width $\poly(S)$.
Running these oracles in parallel within each classical oracle layer gives total width
\[
    \poly(n,D)\,2^{\mO(D)}\,\poly(S)=\poly(n)\,2^{\mO(D)}.
\]
At $D=\mO(\log n)$ this is polynomial in $n$.

\subsection{From Boolean formulas to products over \texorpdfstring{$A_5$}{A5}}\label{sec:formula-target}

We first balance a binary formula of size $S$ to depth $b=\mO(\log S)$~\cite{spira71,brent74,bb}.
After collapsing unary chains, descend from the root to the larger child at each step.
Stop at a subtree containing between one third and two thirds of the leaves.
Evaluate it in parallel with both restrictions of the remaining formula, setting the subtree to zero and one.
The subtree's output selects the corresponding result.
After simplifying constants, each recursive call has at most two thirds of the original leaves.
Keeping both polarities lets us express each binary gate in constant depth using AND, OR and negated inputs.

\paragraph{Barrington's theorem.}
Let $f(x)$ be the output bit of the balanced formula and fix the five-cycle $\sigma=(1\,2\,3\,4\,5)$.
Barrington's construction~\cite[Theorem~1 and Lemma~1]{barrington89} gives a word of length $N\le 4^b=\poly(S)$.
All letters are even since the construction starts with five-cycles and identities and preserves parity.
Position $i$ specifies an input index $j_i$ and two permutations $g_{i,0},g_{i,1}\in A_5$.
The bit $x_{j_i}$ selects the letter $g_i(x)=g_{i,x_{j_i}}$.
With the rightmost permutation acting first, the product satisfies
\[
    P(x)=g_{1,x_{j_1}}\cdots g_{N,x_{j_N}}
    =\sigma^{f(x)}
    =\begin{cases}
        1 & \text{if } f(x)=0,\\
        \sigma & \text{if } f(x)=1.
    \end{cases}
\]
Thus distinguishing the identity from $\sigma$ gives the output bit $f(x)$.
We compute $P(x)$, XOR $[P(x)=\sigma]$ into the target, and uncompute the product and the letters.

\paragraph{Computing the full permutation.}
The promise $P(x)\in\{1,\sigma\}$ applies to the full word.
Intermediate block products can take any of the $60$ values in $A_5$.
We need the full block products as inputs to the next round.
Fix a six-bit encoding $\groupcode$ of $A_5$, decoding the four unused strings as the identity.
For a word $g=(g_1,\ldots,g_N)$, we seek the clean product oracle
\[
    \prodoracle_N\ket g\ket y=\ket g\ket{y\oplus\groupcode(g_1\cdots g_N)} .
\]
\Cref{lem:two-products} reduces each of these six output bits to a new word of length $\mO(N)$.
Its product is the identity for bit zero and the double transposition $\tau=(12)(34)$ for bit one.
We use $\tau$ here because $\tau^2=1$ lets us pair the elements of $A_5$ by left multiplication.

\subsection{The recursive depth-width target}\label{sec:recursive-target}

In~\cref{sec:permutation-bit,sec:three-oracle-layers} we reduce a product of length $N$ to three successive classical oracle layers.
Each layer evaluates products of length $\mO(N^{1/4})$ in parallel.
After $j$ expansions, we obtain $3^j$ classical oracle layers, each evaluating products of length at most $s=\lceil C_j N^{1/4^j}\rceil$.

Let $W(N)$ be the minimum width sufficient for clean product oracles of all lengths up to $N$.
We use the gate set $\{H,S,T,\CNOT,\FO\}$ and require exact global phase $1$.
The depth must be at most the absolute constant $h_*$ from~\cref{lem:sharper-collapse}.

For each fixed $j$, the expanded circuit should have depth $a$ and width $p$ satisfying
\begin{equation}\label{eq:permutation-target}
    a\le C\cdot 3^j,\qquad
    p\le N^{A_j} W(s)^C ,
\end{equation}
including the recursive calls, zero tests and amplitude amplification of~\cref{sec:full-permutation}.
Here $A_j$ may depend on $j$, but $C$ must be absolute.
We compress the circuits between classical oracle layers before inserting the recursive calls.
Only $A_j$ depends on the cost of compressing these circuits.

\paragraph{Controlling a compressed circuit.}
The recursion uses controlled product oracles.
A global phase allowed by~\cref{def:clean} becomes a relative phase under an external control.
We remove it using the uncomputation trick of Kretschmer and Tang~\cite[Theorem~5.22]{kt26}.
First construct controlled-$U$ using fanout and the controlled gates of~\cref{sec:cleaning}.
Within each layer we distribute the control to disjoint gates and then undo the fanout.
Compressing this circuit gives a clean implementation $V$ of controlled-$U$ with some global phase $e^{i\theta}$.
Starting with a fresh control set to $\ket1$, we obtain
\[
    \ket1\ket\psi
    \xrightarrow{V} e^{i\theta}\ket1 U\ket\psi
    \xrightarrow{X} e^{i\theta}\ket0 U\ket\psi
    \xrightarrow{V^\dagger}\ket0 U\ket\psi .
\]
The flip resets the control to $\ket0$, so $V^\dagger$ cancels the phase while leaving $U\ket\psi$ intact.
We can now control every gate of the resulting implementation of $U$ without introducing a relative phase.
Both steps cost constant factors in depth and width.
We absorb the depth overhead into the absolute constant $h_*$ throughout the recursion.

\subsection{Why the compression bound suffices}\label{sec:permutation-budget}

The recursion uses~\cref{lem:sharper-collapse}, which relies on just one matrix round per compression pass.
For a depth-$a$ circuit of width $p$, its width bound is $p^{\mO(a\log^2 a)}$.
To see why this suffices, suppose inductively that $W(s)\le s^E$.
Ignoring rounding and constant factors, a recursive call then costs $N^{E/4^j}$ wires.
Let $F_j$ denote the exponent on $W(s)$ after compression, including the factor $C$ in~\cref{eq:permutation-target}.
The calls consume a fraction $F_j/4^j$ of the exponent $E$.
We need this fraction small enough to accommodate the polynomial overhead.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Compression at depth $\mO(3^j)$ & Bound on $F_j$ & Bound on $F_j/4^j$\\
\midrule
Quadratic estimate~\cite{fs26} & $\mO(9^j)$ & $\mO({(9/4)}^j)$\\
Repeated passes (\cref{lem:sharper-collapse}) & $\mO(3^j j^2)$ & $\mO({(3/4)}^j j^2)$\\
\bottomrule
\end{tabular}
\end{center}
The quadratic estimate gives no guarantee that $F_j/4^j$ falls below one.
The bound from~\cref{lem:sharper-collapse} tends to zero after division by $4^j$.

\begin{lemma}[Width of the recursive construction]\label{lem:permutation-budget}
Suppose~\cref{eq:permutation-target} holds for every fixed $j\ge1$ and all sufficiently large $N$.
Then there is a constant $E$ such that $W(N)\le N^E$ for all $N\ge 2$, so $W(N)$ is polynomial in $N$.
\end{lemma}

\begin{proof}
Apply~\cref{lem:sharper-collapse} to the expanded circuit and cancel the global phase as in~\cref{sec:recursive-target}.
By~\cref{eq:permutation-target}, $a=\mO(3^j)$, so $a\log^2 a=\mO(3^j j^2)$.
Substituting the width bound from~\cref{eq:permutation-target} gives
\[
    W(N)\le N^{B_j} W(s)^{F_j},\qquad
    F_j\le K\,3^j j^2 ,
\]
for an absolute constant $K$.
The exponent ratio therefore satisfies
\[
    \frac{F_j}{4^j}\le K j^2{\left(\frac34\right)}^j\longrightarrow0 .
\]
Fix $j$ large enough that $2F_j/4^j\le 1/2$.
For all sufficiently large $N$, we have $2\le s<N$ and $s\le N^{2/4^j}$.
Assuming inductively that $W(s)\le s^E$, we obtain
\[
    W(N)\le N^{B_j+2EF_j/4^j}
        \le N^E
    \qquad\text{for }E\ge2B_j .
\]
For each remaining length, multiply directly, compress via~\cref{cor:fixed-depth}, and cancel the phase as in~\cref{sec:recursive-target}.
Increasing $E$ to cover these finitely many base cases completes the induction.
\end{proof}

\paragraph{Constructing the oracle.}
We prove~\cref{eq:permutation-target} in two steps.
In~\cref{sec:permutation-bit,sec:product-column,sec:retained-product,sec:three-oracle-layers} we first assume access to a uniform superposition over the $60$ elements of $A_5$.
We recover a long product from two short column products while retaining workspace.
Overlapping the computation with its erasure lets us finish in three classical oracle layers.
In~\cref{sec:independent-zero,sec:group-sampler,sec:group-repair,sec:full-permutation} we remove the uniform-superposition assumption and correct the amplitudes exactly.
To avoid circularity, we construct the required zero test independently of the permutation oracle.

\clearpage
\section{Permutation products in \texorpdfstring{$A_5$}{A5}}\label{sec:permutation-products}

In the previous section, we reduced Boolean formula evaluation to computing permutation products over $A_5$.
We now prove that these products admit constant-depth quantum circuits with fanout and polynomial width.

\begin{theorem}[Permutation products]\label{thm:permutation-product}
The clean XOR oracle $\prodoracle_N$ for words over $G=A_5$ has an exact implementation over
$\{H,S,T,\CNOT,\FO\}$ of absolute constant depth and polynomial width in $N$.
\end{theorem}

Combining this theorem with the reduction of~\cref{sec:formula-target} removes the remaining factor $4^{\log^* D}$ from the width exponent.

\begin{corollary}[Linear exponent for Clifford+$T$]\label{cor:linear-compression}
Every bounded-arity Clifford+$T$ circuit on $n$ wires of depth $D$ has an exact clean implementation
of constant depth and width $\poly(n)\,2^{\mO(D)}$ over $\{H,S,T,\CNOT,\FO\}$.
\end{corollary}

\begin{proof}
By~\cref{sec:formula-target}, each binary Boolean formula $f$ of size $S$ gives an $A_5$ word of length $\poly(S)$.
We prepare its letters in parallel and compute their product $P(x)=\sigma^{f(x)}$ using~\cref{thm:permutation-product}.
We XOR $[P(x)=\sigma]$ into the target and uncompute the product and the letters.
This gives a clean formula oracle of constant depth and width $\poly(S)$.
For $d=\mO(D)$ and $\ell=\mO(1)$, the formulas in~\cref{thm:reduction} have size $2^{\mO(D)}$.
Evaluating them in parallel within each classical oracle layer gives constant depth and total width $\poly(n)\,2^{\mO(D)}$.
\end{proof}

In the remainder of this section, we prove~\cref{thm:permutation-product} by establishing the depth and width bounds in~\cref{eq:permutation-target}.

\subsection{Reading one bit of a permutation product}\label{sec:permutation-bit}

We first reduce each of the six output bits of $\groupcode(g_1\cdots g_N)$ to the same promise problem.
Given a word with product $P\in\{1,\tau\}$, we must distinguish the identity from the double transposition $\tau=(12)(34)$.

\paragraph{Pairing elements by $\tau$.}
Because $\tau^2=1$ and $\tau\ne 1$, left multiplication by $\tau$ partitions $G$ into $30$ pairs $\{g,\tau g\}$.
We choose the six-bit encoding $\groupcode$ so that these pairs receive consecutive codes $2i$ and $2i+1$ ($0\le i<30$), with $\groupcode(1)=0$.
Writing $\gamma(g)$ for the low bit of $\groupcode(g)$, we have $\gamma(\tau g)=1\oplus\gamma(g)$ and hence, for \emph{every} $g\in G$,
\begin{equation}\label{eq:permutation-sign}
    \gamma(g)\oplus\gamma(Pg)=[P=\tau] .
\end{equation}
Because this identity holds for arbitrary $g\in G$, we will be able to evaluate it on a uniform superposition over $G$.

\begin{lemma}[Two possible products]\label{lem:two-products}
For each bit of $\groupcode(g_1\cdots g_N)$, there is a word of length $\mO(N)$ over $G$, whose letters are constants or functions of a single input letter, that multiplies to $1$ when the bit is $0$ and to $\tau$ when the bit is $1$.
\end{lemma}

\begin{proof}
We adapt Barrington's commutator construction~\cite[proofs of Theorems~1 and~5]{barrington89} to obtain the prescribed output $\tau$.
To keep the word length linear in $N$, we combine only a constant number of copies of the input word.
Put $g=g_1\cdots g_N$ and fix a target value $v\in G$.
We build a word that detects $g=v$ by ruling out each $b\ne v$ in turn.
The word for $gb^{-1}$ evaluates to $1$ when $g=b$ and to a known nonidentity permutation $x$ when $g=v$; we first convert $x$ into a three-cycle while keeping the value at $g=b$ equal to $1$.

Every nonidentity element of $A_5$ is a three-cycle, a double transposition, or a five-cycle.
A three-cycle needs no modification; in the remaining two cases, relabel the five points so that $x$ has one of the forms below, and write $[x,y]=xyx^{-1}y^{-1}$:
\begin{itemize}
    \item For $x=(12)(34)$, taking $xhxh^{-1}$ with $h=(12)(45)$ cancels both copies of $(12)$ and leaves the three-cycle $(34)(35)=(354)$.
    \item For $x=(12345)$, taking $[x,(123)]$ yields the three-cycle $(142)$.
\end{itemize}
Relabeling preserves evenness, and inverting a word simply reverses its order and inverts each letter.

We now combine the $59$ tests for $b\ne v$ pairwise via a binary tree of commutators: at $g=v$, relabeling the two three-cycles to $(123)$ and $(145)$ produces the three-cycle $[(123),(145)]=(124)$, whereas for any $g\ne v$ at least one test evaluates to $1$, which propagates to the root since $[1,x]=[x,1]=1$.
Multiplying two relabeled copies of the resulting word gives $(132)(134)=\tau$ when $g=v$ and $1$ otherwise.
Finally, concatenating these detector words over all $v\in G$ whose requested bit is $1$ yields a word of length $\mO(N)$ (since $|G|=60$ is constant and at most one detector contributes).
\end{proof}

\subsection{Generalizing the catalytic identity to permutation products}\label{sec:product-column}

Recall the catalytic identity from~\cref{sec:hidden-shift}.
For each input $x$, we sought a Boolean function $q_x$ satisfying
\[
    q_x(Y)\oplus q_x(Y+v_x)=f(x)
\]
for every mask $Y$.
We now replace the additive shift $Y\mapsto Y+v_x$ by an arbitrary input-dependent bijection $\Phi_x$.
The identity becomes
\[
    q_x(Y)\oplus q_x(\Phi_x(Y))=f(x).
\]

Consider a word from~\cref{lem:two-products} with product $P\in\{1,\tau\}$.
\Cref{eq:permutation-sign} already gives such an identity for the bijection $g\mapsto Pg$,
\[
    \gamma(g)\oplus\gamma(Pg)=[P=\tau].
\]
However, applying this bijection directly requires computing the very product we wish to simplify.

\paragraph{Replacing one mask by an array.}
Pad the word on the right with identities to length $t^2$, where $t=\mO(\sqrt N)$.
Split it into $t$ blocks of $t$ letters with products $X_0,\ldots,X_{t-1}$, so $P=X_0\cdots X_{t-1}$.
Replace the single mask $g$ by a $t\times t$ array $z$ over $G$.
Write $B(z)$ for the product down its first column.
We construct a bijection $F_X$ satisfying $B(F_X(z))=P B(z)$.
By~\cref{lem:group-array}, we can evaluate both $F_X$ and $F_X^{-1}$ using parallel products of length $\mO(\sqrt N)$.
Taking $q(z)=\gamma(B(z))$ gives the generalized catalytic identity
\begin{equation}\label{eq:array-catalytic}
    \boxed{q(z)\oplus q(F_X(z))=[P=\tau].}
\end{equation}

\paragraph{Two blocks.}
For a $2\times2$ array consider the change of variables
\[
   z=\begin{pmatrix}r&s\\v&w\end{pmatrix}
   \quad\longmapsto\quad
   u=\begin{pmatrix}X_0s&X_1r\\s^{-1}X_1rv&r^{-1}X_0sw\end{pmatrix}.
\]
Each output cell uses only a single block, yet multiplying down the first column cancels the two occurrences of $s$ in the middle:
\[
   B(u)=(X_0s)(s^{-1}X_1rv)=X_0X_1rv=P B(z).
\]
The next lemma arranges the same cancellation between every pair of consecutive rows for general $t$.

\begin{lemma}[Array permutation]\label{lem:group-array}
There is a bijection $F_X$ on $t\times t$ arrays over $G$ such that
\begin{equation}\label{eq:array-column}
    B(F_X(z))=P B(z).
\end{equation}
Each cell of $F_X$ or $F_X^{-1}$ is a product of length at most $3t$ in the original letters,
array entries and their inverses.
\end{lemma}

\begin{proof}
Number the rows from $1$ to $t$ and the columns from $0$ to $t-1$, taking column indices and block subscripts modulo $t$.
First replace each column of $z$ by its prefix products $a_{i,j}$; next shift row $i$ cyclically by $i$ columns and multiply on the left by $i$ consecutive blocks:
\[
    a_{i,j}=z_{1,j}\cdots z_{i,j},\qquad
    D_{i,j}=X_j\cdots X_{j+i-1},\qquad
    b_{i,j}=D_{i,j}a_{i,j+i}.
\]
Here the empty prefixes $a_{0,j}$, $b_{0,j}$, and $D_{0,j}$ equal $1$.
Finally, recover individual array entries via $u_{i,j}=b_{i-1,j}^{-1}b_{i,j}$.
All three steps are bijections, and the last row shifts by a full turn, so $B(u)=b_{t,0}=D_{t,0}a_{t,0}=P B(z)$.

\paragraph{Short expressions for the cells.}
In $u_{i,j}=b_{i-1,j}^{-1}b_{i,j}$, the first $i-1$ blocks of $D_{i,j}$ cancel against $D_{i-1,j}^{-1}$.
Similarly, inverting gives $a_{i,j}=D_{i,j-i}^{-1}b_{i,j-i}$, and since $D_{i,j-i}=X_{j-i}D_{i-1,j-i+1}$, the common suffix of blocks cancels in $z_{i,j}=a_{i-1,j}^{-1}a_{i,j}$.
Thus
\begin{equation}\label{eq:array-cells}
\begin{aligned}
    u_{i,j}&=a_{i-1,j+i-1}^{-1}\, X_{j+i-1}\, a_{i,j+i},\\
    z_{i,j}&=b_{i-1,j-i+1}^{-1}\, X_{j-i}^{-1}\, b_{i,j-i}.
\end{aligned}
\end{equation}
Each cell uses two column prefixes and a single block, expanding to at most $(i-1)+t+i\le 3t$ letters.
\end{proof}

The long block products $D_{i,j}$ appear only in the proof; the circuit computes~\cref{eq:array-cells} directly.
For example, the bottom entry of column zero is
\[
   u_{t,0}={(z_{1,t-1}\cdots z_{t-1,t-1})}^{-1}\,X_{t-1}\,(z_{1,0}\cdots z_{t,0}),
\]
so all cells can be computed in parallel by passing the $t$ letters of each block and the relevant array entries directly to shorter product oracles.

\subsection{Comparing two columns in one classical oracle layer}\label{sec:retained-product}

We use~\cref{eq:array-catalytic} to recover $[P=\tau]$ by comparing the phases of two branches.
One branch computes $F_X$ and the other computes $F_X^{-1}$.
For now, assume we can prepare and unprepare the uniform superposition over $G$,
\[
   \ket G=\frac{1}{\sqrt{60}}\sum_{g\in G}\ket{\groupcode(g)} .
\]
We remove this assumption in~\cref{sec:group-sampler}.
In each classical oracle layer, we call clean product oracles or their inverses in parallel on disjoint registers.
Fanout supplies private copies of the input letters.

\begin{lemma}[One classical oracle layer with retained workspace]\label{lem:retained-product}
With these preparations, one classical oracle layer evaluating products of length $\mO(\sqrt L)$ implements
\[
   \retainedprod_L\ket{g,0,0}
    =\ket{g,\groupcode(g_1\cdots g_L)}\ket{\eta_g}.
\]
The additional width is polynomial in $L$ and the additional depth is constant.
Keeping the entire output lets us undo the computation in one classical oracle layer.
\end{lemma}

For each basis word $g$, the answer register holds $\groupcode(g_1\cdots g_L)$ deterministically, whereas the workspace state $\ket{\eta_g}$ may depend on $g$ and must be retained until the inverse runs.

\begin{proof}
Using~\cref{lem:two-products}, we run the six bit tests in parallel.
For a single test, pad the word to length $t^2$ with $t=\mO(\sqrt L)$, and prepare a selector qubit in $\ket+$, a uniform $t\times t$ array $r$ of copies of $\ket G$, and an empty $t\times t$ array.
We construct the same pair of arrays in two ways, controlled on the selector:

\begin{enumerate}
    \item On selector $0$, write $F_X(r)$ into the empty array; on selector $1$, write $F_X^{-1}(r)$ instead.
    To do this in one call per cell, expand each block and prefix in~\cref{eq:array-cells} into its letters, pad both letter lists to length $3t$, and select between the two lists conditioned on the selector (a fixed lookup on constantly many bits per letter).
    \item In the \emph{same classical oracle layer}, call the length-$t$ product oracle on the first column of $r$.
    Set the low target bit to $\ket-$ and all other target bits to $\ket+$.
    Only the low bit contributes a sign, giving the phase $(-1)^{\gamma(B(r))}$.
    \item Undo the preparation of the query letters and swap the two arrays on selector one.
\end{enumerate}
Writing $z$ for the uniform array $r$ on the $\ket 0$ branch and $u$ on the $\ket 1$ branch, the resulting state (up to common normalization) is
\begin{align*}
    &\ket0\sum_z {(-1)}^{\gamma(B(z))}\ket{z,F_X(z)}\\
    {}+{}&\ket1\sum_u {(-1)}^{\gamma(B(u))}\ket{F_X^{-1}(u),u}.
\end{align*}
Substituting $u=F_X(z)$ in the second sum pairs each term bijectively with the matching term of the first sum.
By~\cref{eq:array-column,eq:permutation-sign}, the two exponents satisfy
\[
    \gamma(B(F_X(z)))=\gamma(P B(z))=\gamma(B(z))\oplus[P=\tau],
\]
so the relative sign is independent of $z$.
Restoring normalization yields the product state
\[
   \frac{\ket0+{(-1)}^{[P=\tau]}\ket1}{\sqrt2}
   \ \otimes\
   \frac{1}{\sqrt{|G|^{t^2}}}\sum_z {(-1)}^{\gamma(B(z))}\ket{z,F_X(z)} .
\]
Applying a Hadamard to the selector recovers $[P=\tau]$ with certainty while leaving the arrays as retained workspace.
\end{proof}

\subsection{Computing and erasing in three classical oracle layers}\label{sec:three-oracle-layers}

Computing the answer of~\cref{lem:retained-product}, copying it and reversing the computation takes two classical oracle layers.
Each layer evaluates products of length $\mO(\sqrt N)$.
Repeating this reduction would require four layers to reach length $\mO(N^{1/4})$.
The recursion in~\cref{sec:permutation-budget} requires fewer than four.
We save one layer by erasing the old column prefixes while computing the new ones.

\begin{proposition}[Three classical oracle layers for a fourth root]\label{prop:three-oracle-layers}
With the uniform preparations, $\prodoracle_N$ uses three classical oracle layers.
Each layer makes parallel calls to clean product oracles on words of length $\mO(N^{1/4})$.
The remaining gates have constant depth and polynomial width in $N$.
\end{proposition}

\begin{proof}
Consider one of the six bit tests from~\cref{lem:two-products}, padded to $q^2$ letters with $q=\mO(\sqrt N)$.
Conjugating the target bit $c$ by Hadamards reduces the target XOR to implementing the controlled phase
\[
    {(-1)}^{c[P=\tau]}
    ={(-1)}^{c\gamma(B(z))}\,{(-1)}^{c\gamma(B(u))},
    \qquad u=F_X(z).
\]
We maintain the block products $X=(X_0,\dots,X_{q-1})$ together with the two prefix arrays $a(z)$ and $b(u)$ from~\cref{eq:array-cells}.
Every entry of $X$, $a(z)$ and $b(u)$ is a product of at most $q$ letters.
In~\cref{fig:array-oracle-layers}, each computation runs $\retainedprod_q$ and each erasure runs its adjoint $\retainedprod_q^\dagger$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
    act/.style={gate,minimum width=2.05cm,minimum height=6mm,font=\small\sffamily,fill=qblue!16},
    undo/.style={act,fill=qpinklight!65}]
    \foreach \x/\layerindex in {0/1,4/2,8/3}{
        \node[lbl,font=\sffamily\footnotesize\bfseries] at (\x,.76) {Classical oracle layer \layerindex};
    }
    \foreach \y/\name in {0/{Blocks $X$},-0.88/{Prefixes $a(z)$},-1.76/{Prefixes $b(u)$}}{
        \node[lbl,anchor=east] at (-1.25,\y) {\name};
    }
    \foreach \y/\start/\finish in {0/0/8,-0.88/0/4,-1.76/4/8}{
        \node[act] (s) at (\start,\y) {Compute};
        \node[undo] (f) at (\finish,\y) {Erase};
        \draw[wire,->] (s.east) -- (f.west);
    }
    \node[lbl,fill=white] at (4,0) {Keep};
    \node[lbl] at (2,-2.36) {Write $u$};
    \node[lbl] at (6,-2.36) {Clear $z$};
\end{tikzpicture}
\caption{Each column represents one classical oracle layer.
The middle layer erases $a(z)$ and computes $b(u)$ in parallel because both $z$ and $u$ are available.
Each arrow indicates that we retain the answer and its workspace until erasure.}\label{fig:array-oracle-layers}
\end{figure}

\begin{enumerate}
    \item \textbf{Write the new array.}
    Starting from a uniform array $z$ and an empty array $u$, compute $X$ and $a(z)$ in parallel, apply the first phase ${(-1)}^{c\gamma(B(z))}$ using $B(z)=a_{q,0}$, and write all cells of $u=F_X(z)$ in parallel (each cell now multiplies only three known group elements via~\cref{eq:array-cells}).
    \item \textbf{Clear the old array.}
    In parallel, erase $a(z)$ from $z$ and compute $b(u)$ from $u$.
    Apply the second phase ${(-1)}^{c\gamma(B(u))}$ using $B(u)=b_{q,0}$, then XOR $F_X^{-1}(u)$ from~\cref{eq:array-cells} into $z$, returning the $z$ register to zero.
    \item \textbf{Clear the remaining products.}
    Erase $b(u)$ using $u$ and erase $X$ using the original input word.
    The combined phase ${(-1)}^{c[P=\tau]}$ is independent of $z$; since $F_X$ is bijective, $u$ is uniformly distributed over $G^{q^2}$, so swapping $u$ back onto the preparation register and undoing the $\ket G$ preparations restores all workspace to zero.
\end{enumerate}
The gates between classical oracle layers use the computed products only as controls.
Thus each adjoint $\retainedprod_q^\dagger$ receives the exact output state and workspace of $\retainedprod_q$.
Running all six tests in parallel uses three classical oracle layers with products of length $\mO(\sqrt q)=\mO(N^{1/4})$.
\end{proof}

\subsection{An independent test for zero}\label{sec:independent-zero}

The three classical oracle layers in~\cref{prop:three-oracle-layers} assume a uniform superposition over the $60$ elements of $G$.
Six Hadamards produce $64$ equally likely strings.
To keep a record of the unwanted outcomes and correct their effect once across the entire circuit, we need a coherent zero test on an arbitrary register.
Invoking the formula oracle here would be circular, so we first build an independent constant-depth test for Hamming weight using only the matrix-based compression of~\cref{sec:matrix-pass}.

\begin{lemma}[Exact weight tests]\label{lem:independent-zero}
For $0\le j\le u$, the predicate $[|x|=j]$ on $u$ bits has a clean XOR oracle
of constant depth and polynomial width over $\{H,S,T,\CNOT,\FO\}$.
\end{lemma}

Setting $j=0$ gives the zero test, and negating inputs or outputs yields unbounded-arity AND and OR gates as well.

\begin{proof}
We closely follow H{\o}yer and {\v{S}}palek's OR reduction and its extension to exact weight tests~\cite[Lemma~5.1 and Theorem~5.2]{hs}.
They use one probe for each power of two, with rotation angles $2\pi/2^k$.
We replace these rotations by controlled shifts on the catalyst from~\cite[Section~3.5]{fs26}, allowing an arbitrary number of registers.
The main challenge is to prepare these states in constant depth as the input size grows.

\paragraph{One probe for each power of two.}
Let $\ket{C_b}$ be the uniform superposition over all $s$-tuples of residues modulo $2^k$ whose sum is $b \bmod 2^k$.
Adding shifts whose total is $d$ maps $\ket{C_b}$ to $\ket{C_{b+d}}$, so for the state
\[
   \ket{\kappa_{s,k}}=\frac{\ket{C_0}-\ket{C_{2^{k-1}}}}{\sqrt2} ,
\]
a total shift of $0 \pmod{2^k}$ preserves the state, whereas a total shift of $2^{k-1} \pmod{2^k}$ negates it.

Given access to these auxiliary states, allocate for each $1\le k\le\lceil\log(u+1)\rceil$ a probe qubit in $\ket+$ and a copy of $\ket{\kappa_{u+1,k}}$.
Controlled on the probe qubit being $\ket 1$, translate the $u+1$ registers modulo $2^k$ by $(x_1,\ldots,x_u,-j)$, and then apply a Hadamard to the probe.
If $|x|=j$, the total shift is zero modulo every $2^k$, so every probe returns $0$.
Otherwise, write $|x|-j=2^a v$ with $v$ odd; the probe for $k=a+1$ sees a total shift of $2^a \pmod{2^{a+1}}$, acquires a minus sign, and returns $1$ with certainty.
(For example, when $|x|-j=6$, the $k=1$ probe sees $0\pmod 2$ while the $k=2$ probe sees $2\pmod 4$ and deterministically returns $1$, which already rules out equality regardless of the remaining probes.)
A zero test on the $\lceil\log(u+1)\rceil$ probe qubits therefore evaluates to $[|x|=j]$ on every supported outcome; we add that bit into the target and reverse the probe circuit, restoring all supplied states $\ket{\kappa_{u+1,k}}$.

\paragraph{Preparing the states.}
To prepare $\ket{\kappa_{s,k}}$ at scale $m$ (with $s\le m$ and $2^k\le 2m$), prepare $s-1$ uniform residues modulo $2^k$, initialize the last register in $(\ket0-\ket{2^{k-1}})/\sqrt2$, subtract the sum of the first $s-1$ residues from the last register modulo $2^k$, and uncompute the sum.
Each assignment to the first $s-1$ registers then appears once in $\ket{C_0}$ with sign $+1$ and once in $\ket{C_{2^{k-1}}}$ with sign $-1$.

For the small arithmetic on $\mO(\log m)$ bits (both the probe translations and the final zero test on the probes), a zero test or addition of two numbers has bounded-arity depth $a=\mO(\log\log m)$ and width $\poly(\log m)$, using balanced carry-lookahead trees of generate and propagate bits (with subtraction clearing the old value for an in-place update).
Compressing these small circuits via~\cref{lem:sharper-collapse} (whose width exponent is $\mO(a^2)$) yields constant depth and width $2^{\mO(\log^3\log m)}=\poly(m)$.

\paragraph{Adding many residues.}
To add $s-1$ residues in constant depth, fix a small constant $\theta>0$ and sum them in a tree of arity $B=2^{\lfloor\theta\log m\rfloor}$; for large $m$, both the tree height and the number of base-$B$ digits are $\mO_\theta(1)$.
At each node we add $B$ numbers digit by digit from low to high: for each of the $B$ digits and the incoming carry (at most $B-1$), we repeat its bit of significance $2^i$ exactly $2^i$ times, forming a binary list of length
\[
    (B+1)(B-1)=B^2-1
\]
whose Hamming weight equals the digit sum.
Testing all possible weights $0,\dots,B^2-1$ in parallel (which needs auxiliary states $\ket{\kappa}$ only up to scale $B^2$), bit $i$ of the sum is the XOR of the indicators for weights whose $i$-th bit is $1$.
The low $\log B$ bits give the output digit and the remaining bits give the next carry (at most $B-1$); for example, with $B=4$, adding digits $3,2,1,3$ and incoming carry $2$ produces a $15$-bit list of weight $11 = 3 + 4\cdot 2$, yielding digit $3$ and carry $2$.
After copying the sum truncated modulo $2^k$, we reverse all scratch computations.

\paragraph{Closing the preparation recursion.}
We compress the preparation in two steps so that the recursive exponent stays independent of $\theta$.
First, supply private copies of the scale-$B^2$ states as inputs and compress only the arithmetic tree via~\cref{cor:fixed-depth} (which preserves those restored inputs), bringing its depth to $h_*$ and its width to $m^{\mO_\theta(1)}$.
Second, place the depth-$h_*$ child preparations before this compressed arithmetic and their inverses after it; the resulting circuit has depth at most $3h_*+\mO(1)$ independently of $\theta$, so compressing it once more via~\cref{cor:fixed-depth} raises the width only to an absolute constant power $F$.

Writing $P(m)$ for the preparation width through scale $m$ at depth at most $h_*$, we obtain
\[
    P(m)\le {\bigl[m^{A_\theta}P(B^2)\bigr]}^F ,
\]
where $A_\theta$ depends on $\theta$ while $F$ is absolute.
Choosing $\theta$ so that $2\theta F<1/2$, the induction hypothesis $P(B^2)\le B^{2E}\le m^{2\theta E}$ yields $P(m)\le m^E$ for $E\ge 2FA_\theta$.
Increasing $E$ to cover the finitely many small base scales (where direct reversible addition suffices) gives polynomial width for preparing $\ket{\kappa_{s,k}}$ and hence for the weight tests.
\end{proof}

Notice that neither application of~\cref{cor:fixed-depth} uses permutation products: the first absorbs the $\theta$-dependent depth of the arithmetic tree into $m^{A_\theta}$, while the second sees a fixed depth independent of $\theta$.

\subsection{Replacing the uniform group states}\label{sec:group-sampler}

Fix the expansion count $j$ in~\cref{eq:permutation-target}.
We now replace every preparation and removal of $\ket G$ in the expanded circuit with a finite sampler circuit whose combined effect on the zero-work subspace is a single known scalar factor.

For any unitary $A$ on data and work registers, define its \emph{zero block} by
\[
    \workblock A=(I\otimes\bra0) A (I\otimes\ket0),
\]
where $\ket 0$ denotes the all-zero state on the entire workspace; this operator tracks the amplitude returning to clean work without measuring the workspace.

\paragraph{Sampling a group element.}
To sample $\ket G$, prepare $r$ six-bit slots via Hadamards and locate the first slot whose integer value is strictly below $60$ (or set a failure bit if no slot qualifies).
For each position, we test in parallel via~\cref{lem:independent-zero} that the slot is valid ($<60$) and all earlier slots are invalid ($\ge 60$), record the winning index, and uncompute the temporary test bits.
Because at most one slot is selected, we can XOR the selected slot into an empty output register (using parallel products and parity) and then use that output register to clear the selected slot.

Let $U$ denote this sampler and $P$ the projector onto its successful records.
Each slot fails independently with probability $4/64=1/16$, so
\[
   PU\ket0=\sqrt{\rho}\ket G\ket\xi,\qquad \rho=1-16^{-r}.
\]
Conditioned on any successful index and fixed contents of the other slots, all $60$ valid values occur with equal amplitude; clearing the selected slot therefore leaves a private record state $\ket\xi$ independent of the sampled element of $G$.

\begin{lemma}[The effect of all samplers]\label{lem:group-sampler}
Suppose the expanded circuit uses $M$ pairs of uniform preparations and removals.
Replacing them by samplers and their inverses with failure flags gives a circuit $A$ with
\[
    \workblock A=\rho^M\prodoracle_N .
\]
\end{lemma}

\begin{proof}
Each preparation of $\ket G$ in~\cref{lem:retained-product} is paired with its removal when erasing the retained workspace, and in~\cref{prop:three-oracle-layers} the final uniform array $u$ is routed back onto the original preparation wires.
Assigning fresh workspace to every expanded call (including inverse calls, since $\prodoracle_N$ is self-inverse), all $M$ preparation--removal pairs are unconditional.

For each pair, copy the sampler's failure bit into separate flag qubits immediately after preparation and immediately before removal, retaining both flags and the sampler's private wires as part of the workspace.
Projecting onto all-zero workspace enforces success at both ends; writing $K$ for the intervening circuit, the pair acts as
\[
    \bra0 U^\dagger P K P U\ket0
      =\rho\,\bra{G,\xi}K\ket{G,\xi}
      =\rho\,\bra G K\ket G ,
\]
since $K$ never touches the private state $\ket\xi$.
Because this holds as an operator identity on all remaining registers, we can substitute the $M$ pairs one at a time even when their lifetimes overlap, leaving $\workblock A=\rho^M\prodoracle_N$.
\end{proof}

\subsection{Restoring the missing amplitude exactly}\label{sec:group-repair}

To restore the missing fraction $1-\rho^M$ of $\prodoracle_N$, we construct a second circuit $A'$ with zero block $(1-\rho^M)\prodoracle_N$ by guessing the entire sequence of prefix products in superposition.

\paragraph{A unique correct guess.}
Prepare $k=6(N-1)$ qubits in $\ket+$ to guess the six-bit codes of the first $N-1$ prefix products $p_1,\ldots,p_{N-1}$ (setting $p_0=1$).
Check in parallel that every guess is a valid group code and satisfies
\[
    p_i=p_{i-1}g_i\qquad (1\le i<N),
\]
and record whether any check fails into a retained failure flag via~\cref{lem:independent-zero}.
We unconditionally XOR $\groupcode(p_{N-1}g_N)$ into the target, clear the checking scratch, and undo the guessing Hadamards.
In the zero block (where the failure flag must be $0$), only the unique valid prefix sequence $p_i=g_1\cdots g_i$ survives, contributing $2^{-k/2}$ at each end and yielding zero block $2^{-k}\prodoracle_N$.

\paragraph{Choosing the amplitude.}
Take $r=k+M+1$ slots in every sampler and set
\[
    t=2^k(1-\rho^M)\le 2^k M16^{-r}\le\tfrac12 .
\]
Because $2^{4rM}t$ is an integer, we can realize the amplitude $t$ exactly: for $M=0$ we always reject, and otherwise we prepare $4rM$ qubits in $\ket+$, set a rejection flag on basis integers at least $2^{4rM}t$ (comparing against the fixed integer via parallel tests for the first differing bit using~\cref{lem:independent-zero}), and undo the Hadamards.
Running this rejection circuit alongside the guessed-history circuit gives a second branch $A'$ with
\[
    \workblock{A'}=2^{-k}t\prodoracle_N=(1-\rho^M)\prodoracle_N .
\]

\paragraph{One amplification step.}
Using a selector qubit initialized in $\ket+$ to choose between $A$ and $A'$ on disjoint workspaces, then applying a Hadamard to the selector and treating it as part of the workspace, we obtain a unitary $V$ with zero block
\[
   B=\workblock V=\tfrac12\bigl(\workblock A+\workblock{A'}\bigr)=\tfrac12\prodoracle_N .
\]
Let $\Pi$ project onto the all-zero workspace and set $R=I-2\Pi$, implemented by computing the zero test of~\cref{lem:independent-zero}, applying $Z$, and uncomputing the test.
By oblivious amplitude amplification~\cite{bhmt02,bccks14}, expanding $-VRV^\dagger RV$ gives
\begin{align*}
    -V R V^\dagger R V
      &=-V+2V\Pi+2\Pi V-4V\Pi V^\dagger\Pi V,\\
    \workblock{-V R V^\dagger R V}
      &=3B-4BB^\dagger B=\prodoracle_N .
\end{align*}
Because $\prodoracle_N$ is unitary, the zero block already preserves the full norm, so no amplitude remains outside the all-zero workspace.
Here $V^\dagger$ reverses the actual finite circuit (including all failure branches) and the overall minus sign can be supplied by $XZXZ=-I$; thus a single amplification step corrects all $M$ group-state preparations simultaneously.

\subsection{Closing the recursion}\label{sec:full-permutation}

\begin{proof}[Proof of~\cref{thm:permutation-product}]
We verify the depth and width bounds~\cref{eq:permutation-target} required by~\cref{lem:permutation-budget}.
The compilation order is important because only the recursive calls have unknown width $W(s)$.

\paragraph{Expand the calls.}
Fix $j\ge 1$ and apply~\cref{prop:three-oracle-layers} recursively $j$ times.
This gives $3^j$ successive classical oracle layers with calls on words of length at most $s=\lceil C_j N^{1/4^j}\rceil$.
We pad shorter words with identities.
Because each expansion introduces polynomially many calls and wires, for fixed $j$ both the total number of calls and the number $M$ of sampler pairs are polynomial in $N$, so all sampler slots, guessed histories, and comparison registers of~\cref{sec:group-sampler,sec:group-repair} take width $\poly_j(N)$.

\paragraph{Compress between classical oracle layers.}
Replace every uniform preparation with its sampler while leaving the length-$s$ product calls as black boxes exposing only their input and output registers.
For fixed $j$, the circuit segments between consecutive classical oracle layers have constant depth.
The same holds for the initial and final segments.
Apply~\cref{cor:fixed-depth} and the phase-cancellation step of~\cref{sec:recursive-target} to each segment.
This gives phase-exact implementations of depth at most $h_*$ and width $N^{\mO_j(1)}$.

\paragraph{Insert the shorter products.}
To form branch $A$, insert the disjoint recursive calls in each classical oracle layer.
Each call has exact phase, depth at most $h_*$ and width at most $W(s)$.
Because every compiled segment and every recursive call is phase-exact, both $A$ and the constant-depth guessed branch $A'$ have exact global phase $1$, so no relative phase enters when combining them into $V$.
Selecting between $A$ and $A'$ multiplies the depth by an absolute constant via~\cref{sec:recursive-target}.
Finally, the amplification step $-VRV^\dagger RV$ uses three copies of $V$ or $V^\dagger$ together with two zero tests from~\cref{lem:independent-zero}; each zero test adds constant depth and raises the total width to a fixed absolute polynomial while clearing its own scratch.
Consequently, the complete circuit has depth $a$ and width $p$ satisfying
\[
   a\le C\cdot 3^j,\qquad
   p\le N^{A_j} W(s)^C
\]
for an absolute constant $C$, with all $j$-dependent exponents absorbed into $A_j$.
This establishes~\cref{eq:permutation-target}, so~\cref{lem:permutation-budget} yields polynomial width at depth at most $h_*$.
\end{proof}

By~\cref{cor:linear-compression}, Clifford+$T$ circuits of depth $D=\mO(\log n)$ now compile to constant depth and polynomial width over $\{H,S,T,\CNOT,\FO\}$.
In~\cref{sec:full-equality}, we extend this exact equality to arbitrary one-qubit gates as in~\cref{def:qnc0f-w}.

\clearpage
\section{Exact compression for arbitrary one-qubit gates}\label{sec:full-equality}

We now allow an arbitrary one-qubit unitary at each gate location, returning to the clean polynomial-width classes $\QNCone$ and $\QNCzf$ from~\cref{def:qnc0f-w}.

\begin{theorem}[Exact compression]\label{thm:full-equality}
For nonuniform families,
\[
    \boxed{\QNCzf=\QNCone}.
\]
More generally, a depth-$D$ circuit with $s$ gates on $w$ wires admits a clean constant-depth implementation
with fanout and width $\poly(w,s)\,2^{\mO(D)}$.
\end{theorem}

Approximating every arbitrary gate over $\ctG$ would leave a nonzero error.
Instead, we supply each rotation angle exactly in a separate auxiliary qubit and use a $\ctG$ circuit to attempt each rotation while recording whether it succeeded.
Because each gate begins as soon as its own inputs arrive, independent gates continue to advance while a rotation on another wire retries.

\begin{proof}
For $\QNCzf\subseteq\QNCone$, expand each fanout by copying its control through a balanced binary tree of $\CNOT$ gates and reversing the tree afterward.
For the reverse inclusion, \cref{lem:rotation-block} yields a unitary $W$ on $\poly(w,s,D)$ wires whose all-zero work block is
\[
    \workblock W=U/2 .
\]
The circuit for $W$ uses only a constant number of layers of arbitrary one-qubit gates, separated by $\ctG$ subcircuits of depth $\mO(D+\log(w+s))$.

Let $\Pi$ project onto the all-zero state of the work register and put $R=I-2\Pi$.
By the oblivious amplitude-amplification identity~\cite{bhmt02,bccks14} from~\cref{sec:group-repair},
\[
    \workblock{-WRW^\dagger RW}
       =3(U/2)-4(U/2)(U^\dagger/2)(U/2)=U .
\]
Because this zero block already preserves the entire norm, every auxiliary qubit returns cleanly to zero, including on inputs entangled with a reference system.
Each reflection $R$ can be implemented over $\ctG$ using a balanced Toffoli tree, a phase gate, and the inverse tree on separate scratch wires, fitting within the same depth bound $\mO(D+\log(w+s))$.

Apply~\cref{cor:linear-compression} separately to each of the constantly many $\ctG$ subcircuits between the arbitrary-angle layers (including the two reflections).
Since each compressed subcircuit acts cleanly on arbitrary quantum inputs, including the angle registers, their composition implements $U$ cleanly in constant depth with fanout and total width at most
\[
    \poly(w,s,D)\,2^{\mO(D+\log(w+s))}
    =\poly(w,s)\,2^{\mO(D)} ,
\]
which is polynomial in $n$ for logarithmic depth and polynomial width.
\end{proof}

\begin{corollary}[Collapse of the quantum circuit hierarchy]\label{cor:hierarchy}
For every fixed integer $i\ge 0$ and clean, nonuniform polynomial-width unitary families with arbitrary one-qubit gates and $\CNOT$,
\[
    \mathsf{QNC}^i_f = \mathsf{QAC}^i_f = \mathsf{QTC}^i = \mathsf{QTC}^i_f = \mathsf{QNC}^{i+1}.
\]
\end{corollary}

\begin{proof}
Every $\FO_k$, $\TOF_k$, or $\mathsf{TH}_{k,t}$ gate of polynomial arity $k$ admits a clean bounded-arity implementation of depth $\mO(\log n)$ (via balanced $\CNOT$, Toffoli, or carry-save addition trees), so expanding each layer places $\mathsf{QNC}^i_f$, $\mathsf{QAC}^i_f$, $\mathsf{QTC}^i$, and $\mathsf{QTC}^i_f$ inside $\mathsf{QNC}^{i+1}$.
Conversely, partitioning a circuit in $\mathsf{QNC}^{i+1}$ into $\mO(\log^i n)$ blocks of depth $\mO(\log n)$ and compressing each block via~\cref{thm:full-equality} (reusing the cleanly restored auxiliary qubits across blocks) gives $\mathsf{QNC}^{i+1}\subseteq\mathsf{QNC}^i_f$.
Finally, $\mathsf{QNC}^0_f=\mathsf{QAC}^0_f=\mathsf{QTC}^0=\mathsf{QTC}^0_f$~\cite{tt,gm25,gmw26tc} lets us replace each fanout layer by a clean constant-depth $\mathsf{QTC}^0$ subcircuit, giving $\mathsf{QNC}^i_f\subseteq\mathsf{QTC}^i\subseteq\mathsf{QTC}^i_f$ and $\mathsf{QNC}^i_f\subseteq\mathsf{QAC}^i_f\subseteq\mathsf{QTC}^i_f$.
\end{proof}

\paragraph{Restricting the output gate set.}
The exact equality above allows arbitrary one-qubit gates on both sides; if the output circuit must use only Clifford+$T$ and fanout, \cref{sec:approximation} gives an approximation with explicit error.
In~\cref{sec:uniformity}, we establish $\logL$-uniform versions of both~\cref{cor:linear-compression} and~\cref{thm:full-equality}, together with a characterization of constant $T$-depth.

\clearpage
\section{Uniform compression and \texorpdfstring{$T$}{T}-depth}\label{sec:uniformity}

In this section we make the depth reductions uniform, establishing deterministic logspace uniformity for ordinary logarithmic depth (both over Clifford+$T$ and with arbitrary one-qubit gates) and parity-logspace uniformity for constant $T$-depth.

\subsection{Ordinary depth and \texorpdfstring{$T$}{T}-depth}\label{sec:ct-classes}

How much classical computation is needed to write down the compressed circuit?
For ordinary logarithmic depth, a deterministic logspace machine suffices; at constant $T$-depth, where the intervening Clifford blocks can still have polynomial depth, the construction uses a parity-logspace oracle to process those Clifford blocks.

Recall from~\cref{def:qnc0f-w} that $\ctG=\{H,S,T,\CNOT\}$, and that $\ctLog$ and $\ctFan$ denote the polynomial-width clean unitary classes of logarithmic depth over $\ctG$ and constant depth over $\ctG\cup\{\FO\}$, respectively.
A circuit of $T$-depth $d$ is supplied with a decomposition
\[
    U=C_d T_d C_{d-1}\cdots T_1 C_0 ,
\]
where each $C_j$ is given as a list of elementary Clifford gates; we measure description length by the total circuit description, including every target of each fanout gate.

\begin{theorem}[Fixed gate set]\label{thm:uniform-ct}
For clean polynomial-width circuit families of polynomial description length, the following equalities hold:
\begin{enumerate}
\item $\ctLog=\ctFan$, also with $\logL$-uniformity on both sides.
\item Constant $T$-depth over $\ctG$ gives exactly $\ctFan$,
also with $\parityL$-uniformity on both sides.
\end{enumerate}
\end{theorem}

The second item states a sufficient uniformity condition (a parity oracle may not be necessary for every family).
Notice that both statements restrict to the fixed gate set $\ctG$, whereas $\QNCzf$ in~\cref{def:qnc0f-w} also permits arbitrary one-qubit gates (handled uniformly in~\cref{sec:uniform-full}).

\paragraph{The width bound.}
Let $w$ be the number of source wires and let $\ell\ge 2$ bound the spread of every block $C_j$.
By~\cref{thm:reduction}, every requested correction bit has a Boolean formula of size $\ell^{\mO(d+1)}$.
In each classical oracle layer, we run the formula oracles of~\cref{sec:formula-target,thm:permutation-product} in parallel.
These oracles restore their workspace after each layer, giving total width
\begin{equation}\label{eq:linear-spread}
    \poly(w,d)\,\ell^{\mO(d+1)} .
\end{equation}
For constant $d$, even the maximum possible spread $\ell=2w$ yields polynomial width; for ordinary depth $D$, keeping each elementary layer separate gives $\ell=\mO(1)$ and $d=\mO(D)$, recovering~\cref{cor:linear-compression}.

\paragraph{The reverse inclusions.}
In the reverse direction, for ordinary depth we expand each fanout by copying its control through a balanced binary tree of $\CNOT$ gates and reversing the tree afterward; this takes logarithmic depth, and all parent--child indices are computable in logspace.
For $T$-depth, replacing each fanout by a sequence of $\CNOT$ gates sharing its control adds no $T$ gates.
Together with~\cref{eq:linear-spread}, this establishes both nonuniform equalities.

\subsection{What the circuit generator must compute}\label{sec:uniform-model}

A circuit family is \emph{$\logL$-uniform} if a deterministic Turing machine with a write-only output tape prints the $n$-th circuit on input $1^n$ using $\mO(\log n)$ work bits.
Recall that a language lies in $\parityL$ if a nondeterministic logspace machine accepts every yes-instance on an odd number of paths and every no-instance on an even number of paths.
A family is \emph{$\parityL$-uniform} if the printer has oracle access to $\parityL$; since $\logL^{\parityL}=\parityL$~\cite[Section~V]{ag04}, this is equivalent to each bit of the polynomially bounded circuit description being computable in $\parityL$.
Circuits are encoded as layered gate lists with explicit wire indices and delimiters, and in the $T$-depth model the source printer also marks the $T$-layer boundaries.

\begin{proposition}[Uniform compression with bounded spread]\label{prop:uniform-spread}
Suppose a $\parityL$-uniform circuit family on $n$ qubits has polynomial description length and satisfies
\begin{equation}\label{eq:uniform-spread}
    (d+1)\log\ell=\mO(\log n).
\end{equation}
Then it admits a $\parityL$-uniform clean implementation in $\ctFan$.
Moreover, for $\logL$-uniform elementary circuits of logarithmic depth, the construction runs in deterministic logspace alone.
\end{proposition}

For example, spread $\ell=\mO(\log n)$ permits $T$-depth $d=\mO(\log n/\log\log n)$; intuitively, $(d+1)\log\ell$ counts the bits needed to specify one path of branch choices through a correction graph.

\paragraph{Access by address.}
To look up a single entry of a generated list, we rerun its printer and count entries until reaching the requested address, allowing us to compose any fixed number of logspace printers.
For recursive constructions we also bound the total space held by all suspended calls along a recursion branch.
We start with the fixed-depth compression subroutine used by both uniformity proofs.

\begin{lemma}[Printing a fixed-depth compression]\label{lem:print-fixed}
For every fixed $a$, the compression of~\cref{sec:matrix-pass} has a logspace printer.
The output depth $h_*$ and the width exponent in~\cref{eq:sharper-collapse} remain unchanged.
\end{lemma}

\begin{proof}
Consider a single pass on $p$ wires, flagging every elementary gate as in~\cref{sec:cleaning}.
We address each vertex of a correction graph by its site, its sequence of copy/child indices across layers, and a local vertex label.
Although a fanout gate can yield $\mO(p)$ branches, a path crosses only $\mO(a)$ layers, so for fixed $a$ every vertex address takes $\mO(\log p)$ bits.

Given two vertex addresses, we test for an edge by tracing both addresses through their shared graph copies (exchanging endpoints on reversed copies, and comparing the old vertex address against the suffix of an exit label at exits).
For an inverse formula in~\cref{eq:inverse-tree}, scanning the switch lists locates the unique parent of any vertex, so membership in a given tree can be checked by walking back to the proposed root.

For frame bits we can use the existing graphs of~\cref{lem:graph-sizes} directly.
For inverse bits we apply the path rules of~\cref{sec:paths} to~\cref{eq:inverse-tree} with wide XOR gates.
Both have path length $2^{\mO(a)}$.
Add the sink loop from~\cref{lem:formula-product} and pad with isolated vertices to a common polynomial vertex count.
Because the matrix-product length $k$ depends only on the fixed depth $a$, all interval sets and odd walks from~\cref{sec:pivots} fit into constant-size lookup tables.
Looping over rows, columns, and gluing indices prints every phase gate in~\cref{lem:parallel-round} (reusing the same mask address for repeated visits to a child within the same row, without needing to know any readout value).
Both the subsequent balanced multiplication tree and the total number of passes in~\cref{sec:matrix-pass} have height depending only on $a$, so composing these printers uses $\mO(\log p)$ space.
\end{proof}

\subsection{Printing the zero tests and permutation products}\label{sec:print-oracles}

When a circuit contains many copies of a smaller circuit, the printer visits them one at a time rather than simultaneously.
If a call at size $N$ uses $\mO(\log N)$ bits and invokes children of size at most $N^\alpha$ for a fixed $\alpha\in(0,1)$, the workspace along any recursion branch forms a geometric series summing to $\mO(\log N)$.

\begin{lemma}[Uniform zero tests]\label{lem:print-zero}
The zero test of~\cref{lem:independent-zero} admits a $\logL$-uniform implementation of constant depth and polynomial width.
\end{lemma}

Because the small additions in~\cref{sec:independent-zero} compressed circuits whose depth grew slowly with the input size, we give a modified recursion in which every call to~\cref{lem:print-fixed} has fixed input depth.

\begin{proof}
Let $Z_m$ be the zero test on $2^m-1$ bits (padding shorter lists with zeros), and let $K_m(k)$ prepare the state $\ket{\kappa_{2^m,k}}$ of~\cref{sec:independent-zero} for $1\le k\le m$.
At each scale $m$, we construct $K_m$ first and then $Z_m$.

\paragraph{Small arithmetic.}
Fix a sufficiently large integer $J$ and an absolute constant $C$, and set
\[
    b=\lfloor m/J\rfloor,\qquad q=\lceil\log(Cm)\rceil
\]
above a fixed cutoff (below which we use direct reversible circuits).
Any zero test on $\mO(m)$ bits fits inside $Z_q$, and negating inputs or outputs also gives unbounded AND and OR on $\mO(m)$ bits.
For two $m$-bit integers with generate bits $g_i=x_i y_i$ and propagate bits $p_i=x_i\oplus y_i$, the carry into position $i$ is
\[
    c_i=\bigvee_{j<i}\left(g_j\wedge\bigwedge_{j<t<i}p_t\right).
\]
Hence a constant number of layers of $Z_q$ tests suffice for $m$-bit addition, subtraction, the probe translations, and the final zero test on the probes.

\paragraph{Preparing the larger states.}
We run the sum tree of~\cref{sec:independent-zero} with radix $2^b$, so each digit sum uses weight tests on $2^{2b}-1$ bits whose probes consume states $K_{2b}(k')$ ($k'\le 2b$).
First supply those child states as inputs and compress the arithmetic tree together with its $Z_q$ subcircuits via~\cref{lem:print-fixed}; both the tree height and the digit count depend only on $J$.
Next place the child preparations $K_{2b}$ before this compressed arithmetic and their inverses after it, and compress again via~\cref{lem:print-fixed} at depth at most $3h_*+\mO(1)$ (independently of $J$).
To obtain $Z_m$, prepare all $K_m(k)$ in parallel, run the probes, undo the preparations, and compress once more via~\cref{lem:print-fixed}.

\paragraph{Width and space.}
Let $U_m$ and $V_m$ denote the logarithms of the widths of $K_m$ and $Z_m$, respectively.
The first compression charges a $J$-dependent power only to the small arithmetic, whereas the second raises the width of $K_{2b}$ only to an absolute power $F$.
Counting the $\poly(2^m)$ parallel copies at input length $2^m-1$ (which contributes $\mO(m)$ to the log-width) yields
\[
    U_m\le A_J(m+V_q)+F U_{2b},\qquad
    V_m\le C_0(m+U_m+V_q),
\]
for absolute constants $F,C_0$ and a constant $A_J$ depending on $J$.
Choose $J$ with $2F/J<1/4$, set $B=4(C_0+1)$, and choose the cutoff large enough that $A_J Bq\le m/4$ and $Bq\le m$.
Reserving $Em$ and $BEm$ wire-address bits for $K_m$ and $Z_m$, respectively, with $E\ge\max\{1,2A_J\}$, induction gives
\[
 U_m\le Em/2+Em/4+Em/4,\qquad
 V_m\le C_0(m+2Em)\le BEm .
\]
Increasing $E$ covers the finite base cases.
Although a call to $Z_m$ may invoke $K_m$ at the same scale, after at most two recursive steps the scale drops to $2b$ or $q$, both at most $m/2$ above the cutoff; the printer therefore uses $\mO(m)$ work bits, which is logarithmic in the input length $2^m-1$.
\end{proof}

\begin{lemma}[Uniform permutation products]\label{lem:print-word}
The clean $A_5$ product oracle of~\cref{thm:permutation-product} has a $\logL$-uniform implementation
of constant depth and polynomial width.
\end{lemma}

\begin{proof}
\textbf{Indexing the shorter words.}
Fix the expansion count $j$ as in~\cref{lem:permutation-budget}.
The six tests of~\cref{lem:two-products} use fixed lookup lists of copies, inverses, and constants, while the block, prefix, and column indices of~\cref{sec:product-column,sec:three-oracle-layers} have loop nesting depth depending only on $j$ and use $\mO_j(\log N)$ bits.
Fixing an integer $C_j$, we compute $s=\lceil C_j N^{1/4^j}\rceil$ by integer comparisons, and a single traversal of these loops counts the total number $M$ of sampler pairs before inserting the recursive calls.

\paragraph{Avoiding a long binary threshold.}
In~\cref{sec:group-repair}, the rejection circuit compared a register against the fixed integer $2^{4rM}t$, which has up to $4rM+1$ bits and is expensive to expand in logspace.
Instead, we generate the exact same acceptance probability directly.
Recall that $k=6(N-1)$, $r=k+M+1$, and $\rho=1-2^{-4r}$.
If $M=0$, we always reject; otherwise set $u=\lceil\log M\rceil$, prepare independent fair bits using Hadamards, and accept precisely when all three conditions hold:
\begin{enumerate}
    \item A $u$-bit index $i$ satisfies $i<M$.
    \item A separate string of $4r-k-u$ bits is zero.
    \item Among $M$ further blocks of $4r$ bits, each block numbered below $i$ is nonzero.
\end{enumerate}
(For $M=1$ the index is identically zero; note that $4r-k-u\ge 0$, and an empty list of blocks passes vacuously.)
Because the choices of $i$ are disjoint, the acceptance probability is
\[
    \sum_{i=0}^{M-1}2^{-u}2^{-(4r-k-u)}\rho^i
    =2^{k-4r}\frac{1-\rho^M}{1-\rho}
    =2^k(1-\rho^M).
\]
Implementing the zero tests via~\cref{lem:print-zero} and index comparisons by their first differing bit, keeping the rejection bit, and undoing the Hadamards produces the exact zero block required in~\cref{sec:group-repair}.

\paragraph{Allocating wires before recursion.}
We apply~\cref{lem:print-fixed} and the phase-cancellation step of~\cref{sec:recursive-target} between classical oracle layers.
We apply them again after inserting the length-$s$ calls.
In both cases the depth depends only on the fixed $j$.
Phase cancellation is logspace-uniform since flagging each gate is local.
The amplification step uses the actual adjoint.
Rather than computing minimum widths, we pad each length-$N$ oracle ($N\ge 2$) to $N^E$ wire positions (with $E$ from~\cref{lem:permutation-budget}); the induction of~\cref{lem:permutation-budget} relies only on this upper bound.
Each parent retains its own loop counters while answering one child query and reuses that space afterward, so the maximum live workspace $H(N)$ satisfies
\[
    H(N)\le \mO_j(\log N)+H(s)=\mO(\log N),
\]
since $\log s\le\alpha\log N$ for a fixed constant $\alpha<1$ above the cutoff.
\end{proof}

\subsection{Where the parity oracle enters}\label{sec:print-spread}

\begin{proof}[Proof of~\cref{prop:uniform-spread}]
Using the $T$-layer boundaries supplied with the input (without searching for a minimum-$T$-depth decomposition), the printer must generate each Clifford block, each correction graph, and the $A_5$ letters of each formula; only the first step requires $\parityL$ queries.

\paragraph{Reading an arbitrary Clifford block.}
Each column of $M_C$ is the binary Pauli label of $CX_iC^\dagger$ or $CZ_iC^\dagger$.
Because every elementary Clifford updates this label by a fixed $\F_2$-linear map ($H_i$ swaps $x_i$ and $z_i$, $S_i$ adds $x_i$ to $z_i$, and $\CNOT_{i\to j}$ adds $x_i$ to $x_j$ and $z_j$ to $z_i$), individual coordinates of $M_C$ reduce to CNOT-circuit evaluation and can be queried in $\parityL$~\cite[Section~V]{ag04}.

The clean implementation of~\cref{lem:clean-clifford} also needs the Pauli phases.
Writing each Pauli as $i^t X^x Z^z$, conjugation by $H_i$ adds $2x_i z_i$ to $t \pmod 4$, conjugation by $S_i$ adds $x_i$, and $\CNOT$ leaves $t$ unchanged.
Rescanning the gate list and querying the incoming coordinates after each prefix therefore computes $t$ with a two-bit accumulator; applying the same procedure to the suffixes after each teleportation and scanning wires gives the coefficients $b_i\cdot a_j$ in~\cref{lem:clean-clifford}.
Flagging only the $T$ gates as in~\cref{sec:cleaning} increases $d+1$ and $\ell$ by at most constant factors, and using the supplied polynomial-length gate lists directly (including their concatenation for $C_{\rm off}$) yields polynomial-width Clifford implementations.

\paragraph{Following one graph address.}
We locate the $r$-th nonzero entry of any row or column of $M_C$ by scanning its coordinates (for example, if a row has support $\{4,17,93\}$, storing the branch index $2$ lets us recover coordinate $17$ by rescanning).
Rows specify which graph copies enter a site and columns specify where an existing edge propagates next, so each branch choice costs $\mO(\log\ell)$ bits.
A vertex name records its site, its sequence of copy choices across stages, and a local vertex label (prefixing the old vertex name by an exit tag for exit vertices), giving total address length
\begin{equation}\label{eq:spread-address}
    \mO\bigl(\log w+(d+1)\log\ell\bigr).
\end{equation}
Rather than storing a separate $\mO(\log w)$-bit wire index for every layer, the printer keeps only the current wire and replays the branch choices whenever an earlier wire is needed.

\paragraph{Printing the final frame.}
Using the contraction formulas for $\mathcal R_G(u,v)$ from~\cref{sec:phase-correction}, we balance each XOR over at most $\ell$ children (padding missing children with zeros), so descending through graph copies makes $\mO(\log\ell)$ binary choices per stage.
At an exit, the path may enter the local sum over vertices, where a binary tree over padded vertex addresses selects a term at a one-time cost of $\mO((d+1)\log\ell)$ choices (since a local term contains no further graph contraction).

At a formal input leaf, we trace a single coordinate back toward the root: a crossing link restricts the coordinate or supplies a constant, reversal exchanges $u$ and $v$, and an exit applies the substitution
\[
    v_i\longmapsto v_i+v_{c_i}+m_i(v_{d_i}+v_{t'}).
\]
Each step either hits a record bit or passes one coordinate up to the next level, ending with $u=e_s$ and $v=e_t$ at the root.
The resulting binary formula therefore has depth $\mO((d+1)\log\ell)$, with printer workspace bounded by~\cref{eq:spread-address}.

\paragraph{Printing the inverse permutation.}
For each coordinate $(F^{-1})_i$ in~\cref{eq:inverse-tree}, we include $y_i$ once.
To group the remaining terms, we follow the edge labeled $i$ from its creation to every switch it controls.
This edge starts as a raw edge for a Bell bit or an exit for a gadget record.
At each graph component, there are two kinds of contributions:
\begin{enumerate}
    \item For a switch with endpoints $a,c$, include $(F^{-1})_a(y)(F^{-1})_c(y)$.
    \item For each copy sent to the next stage, continue along that copy of the edge.
\end{enumerate}
Because distinct graph copies have distinct histories, every actual switch appears once, and a balanced XOR combines the $\mO(\ell)$ alternatives at each stage.
Descending into either factor takes us to an endpoint record whose next use lies in a strictly later stage.
Thus each formula path crosses each stage only a constant number of times.
The depth and workspace bounds therefore match those for the final frame.

\paragraph{From a formula address to a letter.}
Expanding each binary gate into a constant-size Boolean formula, pushing negations to the leaves, and applying Barrington's construction~\cite[Theorem~1]{barrington89} to the resulting depth-$b$ formula produces a word of length $2^{\mO(b)}=\ell^{\mO(d+1)}$ over $A_5$.
Padding the four subwords of every commutator to equal lengths with identities, an index into the word directly determines which subword to enter at each level.
Tracking the current target five-cycle and traversal direction (where inversion reverses subword order and inverts letters) takes constant space per level since $A_5$ is fixed, so each letter is computable within workspace~\cref{eq:spread-address}.

Applying~\cref{lem:print-word} to each correction bit and printing the fanout of each shared record by scanning its occurrences yields a complete circuit printer whose addresses have logarithmic length and whose lists have polynomial length by~\cref{eq:uniform-spread}.
Because $\parityL$ is closed under logspace oracle reductions~\cite[Section~V]{ag04}, querying a $\parityL$-uniform source stays inside $\parityL$.

\paragraph{Ordinary logarithmic depth.}
For elementary circuits of logarithmic depth, we flag every elementary gate as in~\cref{sec:cleaning}.
Each elementary Clifford layer has constant spread with an explicit local action, and the circuit with all flags off is the identity, eliminating both the $\parityL$ prefix queries and the long-Clifford compiler; for a $\logL$-uniform source, every step now runs in deterministic logspace.
\end{proof}

\begin{proof}[Proof of~\cref{thm:uniform-ct}]
Ordinary logarithmic depth $D=\mO(\log n)$ follows from the last case of~\cref{prop:uniform-spread}, while constant $T$-depth follows by taking $\ell\le 2w$ with $w=\poly(n)$ in~\cref{eq:uniform-spread}.
Both reverse constructions in~\cref{sec:ct-classes} preserve the respective uniformity conditions.
\end{proof}

\begin{corollary}[Clean Boolean computation]\label{cor:uniform-classical}
Every $\logL$-uniform $\NCone$ family has a $\logL$-uniform clean XOR oracle in $\ctFan$.
\end{corollary}

\begin{proof}
Unfold a bounded-fan-in logarithmic-depth circuit into one polynomial-size formula per output bit; a path from the output records one child choice per level and can be replayed in logarithmic space.
Generating the $A_5$ letters as above, evaluating the product via~\cref{lem:print-word}, testing the resulting permutation, adding the bit into the target, and reversing the computation gives the clean oracle.
\end{proof}

\subsection{Uniform compression for arbitrary one-qubit gates}\label{sec:uniform-full}

The proof of~\cref{thm:full-equality} adjusts the success amplitude using a final one-qubit gate determined by the fraction of histories that finish on time, which a logspace printer may not be able to compute.
We avoid this gate by reversibly selecting successful histories of total squared weight exactly $1/2$, using only gates from $\ctG$.

\paragraph{Naming an angle.}
An exact uniform statement requires a convention for specifying rotation angles.
Writing $P(\theta)=\operatorname{diag}(1,e^{i\theta})$, we specify each one-qubit gate by a global phase and an Euler decomposition as in~\cref{sec:inject-angle}, and require that a logspace printer on either side can name $P(\pm2^j\theta)$ for $j=\mO(\log n)$.
For rational multiples of $\pi$ given in binary, it suffices to flip a sign and append zeros to the numerator; alternatively, an angle name may carry an explicit signed power-of-two multiplier.

\begin{corollary}[Exact uniform equality]\label{cor:uniform-full}
With this representation, $\QNCzf=\QNCone$ also holds for $\logL$-uniform families.
\end{corollary}

\begin{proof}
In~\cref{sec:uniform-angles}, each history is paired with an independent uniform seed, and the resulting pairs are partitioned into equal-size groups.
Every group contains at least half successful pairs, and keeping exactly the first half in a fixed order yields a unitary $W$ with the same zero block $\workblock W=U/2$.
This circuit uses only the supplied scalar phases and rotations $P(\pm2^j\theta)$, while all intervening $\ctG$ subcircuits and the two reflections $R$ from~\cref{thm:full-equality} have logarithmic depth and logspace printers.
Applying~\cref{thm:uniform-ct} to each $\ctG$ block and reflection yields a $\logL$-uniform circuit with zero block $\workblock{-WRW^\dagger RW}=U$ (hence a clean implementation of $U$) in $\QNCzf$.
The reverse inclusion uses logspace-uniform fanout trees.
\end{proof}

In~\cref{cor:nisq}, this uniform construction is used to compress each circuit chosen by a classical algorithm after seeing previous measurement outcomes.

\clearpage
\section{Consequences}\label{sec:consequences}

In this section we develop several consequences of the compression theorems: a compression bound in terms of interaction depth with applications to bounded-$T$ rounds and fermionic linear optics, followed by bounds for Boolean matrix products and logspace classes (\cref{sec:interaction,sec:applications}), and results on measurement-based computation, topological ground states, and noisy quantum circuits (\cref{sec:measurement-depth,sec:topological-states,sec:nisq}).

\subsection{Interaction depth and ordered Pauli rotations}\label{sec:interaction}

Returning to nonuniform circuits, two consecutive $T$ gates may sit far apart in a circuit description, yet their relative order matters only when they fail to commute.
To see these dependencies directly, move all Clifford gates to the output; this conjugates each $Z$ axis by the preceding Clifford product and gives
\[
 U=C R_{\epsilon_m}(P_m)\cdots R_{\epsilon_1}(P_1),\qquad
 R_\epsilon(P)=\frac{I+P}{2}+\omega^\epsilon\frac{I-P}{2},
 \qquad \omega=e^{i\pi/4}.
\]
Here each $P_i$ is a signed Hermitian Pauli and $\epsilon_i\in\{1,-1\}$, with the rightmost rotation acting first (for instance, $R_1(Z)=T$ and $R_{-1}(Z)=T^\dagger$).

Draw a directed edge $j\to i$ whenever $j<i$ and $P_jP_i=-P_iP_j$, and define the \emph{interaction depth} $h$ to be the number of vertices on a longest directed path.
Set
\[
    p_i=1+\sum_{j\to i}p_j,\qquad
    q_i=1+\sum_{i\to j}q_j,\qquad
    M=\max_i\{p_i,q_i\},
\]
so $p_i$ counts directed paths ending at $i$ and $q_i$ counts directed paths starting at $i$, including the single-vertex path.

\begin{corollary}[Ordered rotations]\label{cor:ordered-rotations}
For $m\ge1$ the circuit above has a clean constant-depth implementation with fanout of width
\[
    \poly(n,m)\,2^{\mO(h+\log M)} .
\]
\end{corollary}

When all axes commute we have $h=M=1$, even if every axis acts on all $n$ wires.
If the interaction graph is a union of directed chains, then $M=h$, so logarithmic chain length suffices for polynomial width.

\begin{proof}
We lift the rotations onto $m$ auxiliary wires via a Clifford isometry and then schedule the required copies and parities so that their depths telescope along every directed path.

\paragraph{One wire per rotation.}
Prepare the Clifford isometry
\[
 E\ket\psi=2^{-m/2}\sum_{x\in\F_2^m}\ket x\,P_m^{x_m}\cdots P_1^{x_1}\ket\psi
\]
by applying Hadamards to $m$ fresh $\ket0$ wires followed by controlled Paulis in the displayed product order (each controlled Pauli is Clifford, including any phase from its sign).
When we apply $P_i$ before $E$, moving $P_i$ left past the earlier factors $P_1^{x_1},\dots,P_{i-1}^{x_{i-1}}$ contributes $(-1)^{\sum_{j\to i}x_j}$, and the remaining $P_i$ toggles $x_i$ in the product.
Relabeling that summation bit gives
\[
    EP_i=\widehat P_i E,\qquad
    \widehat P_i=X_i\prod_{j\to i} Z_j .
\]
Because $R_\epsilon(P)$ is linear in $I$ and $P$, the same intertwining relation holds for each rotation.
We can therefore apply $E$, execute the lifted rotations $R_{\epsilon_1}(\widehat P_1),\dots,R_{\epsilon_m}(\widehat P_m)$ on the auxiliary wires, reverse $E$, and finish with $C$.
By~\cref{lem:clean-clifford}, $E$, its inverse, and $C$ all have constant depth with fanout.

\paragraph{Scheduling the lifted rotations.}
To implement $R_{\epsilon_i}(\widehat P_i)$, compute the parity of the predecessor labels $x_j$ ($j\to i$), apply $H$ to wire $i$, XOR this parity into wire $i$, apply $T^{\epsilon_i}$ to wire $i$, and reverse the XOR and $H$.
This phases precisely the $-1$ eigenspace of $\widehat P_i$.
Only the rotation at $i$ changes wire $i$'s computational-basis value; once it finishes, we can copy that value to all successors of $i$.
Because incomparable rotations commute, any schedule respecting the directed edges implements the product correctly.

We use binary trees to fan out each post-rotation value and to collect the predecessor parity at each target.
For an edge $i\to j$, assign the respective leaf depths
\[
   \left\lceil\log(q_i/q_j)\right\rceil,\qquad
   \left\lceil\log(p_j/p_i)\right\rceil .
\]
At each source $i$, the outgoing Kraft sum is at most $\sum_{i\to j}q_j/q_i<1$, and at each target $j$, the incoming sum is at most $\sum_{i\to j}p_i/p_j<1$, so Kraft's inequality guarantees both trees.
Retaining only the prefixes of used leaves and allocating fresh wires for partial sums yields trees of polynomial size, since each tree has at most $m$ leaves and depth at most $\lceil\log M\rceil\le m$.

Along any directed path, the two sums of logarithms telescope separately to at most $\log M$, while rounding adds at most two layers per edge.
Since each tree node takes constant bounded-arity depth, running every operation as soon as its inputs are ready gives total depth $\mO(h+\log M)$.
After all rotations finish, reversing the copy and parity trees clears all scratch wires, because every wire $i$ still holds its post-rotation label.
Applying~\cref{cor:linear-compression} to this bounded-arity circuit completes the proof.
\end{proof}

\subsection{Applications}\label{sec:applications}

\paragraph{Clifford circuits with a few non-Clifford gates per round.}
Suppose $d\ge1$ rounds each contain at most $b$ parallel $T^{\pm1}$ gates, separated by arbitrary Clifford circuits.
Axes within a single round commute (the same preceding Clifford conjugates their original $Z$ operators), so any directed path visits at most one vertex per round.
For a fixed endpoint, each of the other $d-1$ rounds offers at most $b+1$ choices (picking one vertex or omitting the round), giving $h\le d$ and $M\le(b+1)^{d-1}$.
By~\cref{cor:ordered-rotations}, the compressed width is at most
\[
      \poly(n,bd)\,(b+1)^{\mO(d)} .
\]
For example, one $T$ gate per round permits $d=\mO(\log n)$ even with dense intervening Cliffords; more generally, $d\log(b+1)=\mO(\log n)$ suffices for polynomial width.
Here the number of rotations per round takes the place of the Clifford block spread.

\paragraph{A fermionic linear-optics example.}
In the occupation basis, consider the adjacent two-mode mixing gate
\[
    B=\exp\!\left(-\frac{i\pi}{8}(X\otimes X+Y\otimes Y)\right),
\]
which fixes $\ket{00}$ and $\ket{11}$ and maps $\ket{01}$ to $(\ket{01}-i\ket{10})/\sqrt2$.
Because the two Pauli axes commute and satisfy $R_1(X\otimes X)R_1(Y\otimes Y)=\omega B$, a round of $b$ disjoint such gates decomposes into at most $2b$ commuting rotations.
A fermionic swap is a swap followed by $CZ$ and is therefore Clifford, so arbitrary mode permutations between rounds preserve the preceding width bound with $b$ replaced by $2b$.
This example uses a fixed mixing angle.

\paragraph{Boolean matrix products and short paths.}
Consider multiplying $k\ge2$ Boolean matrices of dimension $w$.
Each entry of a Boolean product is an OR of $w$ pairwise ANDs, which we implement on separate copies using~\cref{lem:independent-zero} for the OR.
Organizing the $k-1$ products into a balanced binary tree, copying the answer, and reversing the tree gives a circuit with fanout of depth $\mO(\log k)$ and width $\poly(kw)$.
Expanding each fanout into $\CNOT$ gates preserves the $T$-depth $d=\mO(\log k)$ while keeping the Clifford spread $\ell=\poly(kw)$, so~\cref{eq:linear-spread} yields a constant-depth circuit of width
\[
     (kw)^{\mO(\log k)} .
\]
For a Boolean adjacency matrix $A$, the power $(I\lor A)^k$ decides reachability within $k$ steps (with the identity self-loops padding shorter walks).
If the graph has bandwidth $b$ in a given vertex ordering, every step shifts the vertex index by at most $b$, so any $k$-step walk from $v$ remains within $[v-kb,v+kb]$.
Running the power on that submatrix for each source $v$ and filling all other entries with zeros costs width $\poly(n)(k^2b)^{\mO(\log k)}$ for an $n$-vertex graph.
Over $\F_2$, the product of adjacency matrices counts walks modulo two, and~\cref{thm:oracle} gives the sharper width $(kw)^{\mO(L(k))}$.

\paragraph{Logspace classes.}
Iterating the parallel matrix-reduction round of~\cref{lem:parallel-round} a constant number of times also gives iterated-logarithmic fanout depth for $\mathsf{L}$ and $\oplus\mathsf{L}$.

\begin{corollary}[Logspace classes]\label{cor:logspace}
For every fixed positive integer $c$, every language in $\mathsf{L}$ or $\oplus\mathsf{L}$ is decided exactly by a family of clean quantum circuits over $\{H,S,T,\CNOT,\FO\}$ of polynomial width and depth $\mO(\log^{(c)} n)$, where $\log^{(c)}$ denotes the $c$-fold iterated logarithm.
\end{corollary}

\begin{proof}
Since $\mathsf{L}\subseteq\oplus\mathsf{L}$, it suffices to decide any language in $\oplus\mathsf{L}$.
For a fixed input length $n$, unrolling the logspace nondeterministic Turing machine over its $k_0=\poly(n)$ time steps gives a layered configuration graph of width $w_0=\poly(n)$ with a unique start vertex $s$ and accepting vertex $t$.
The parity of the number of accepting paths is the $(s,t)$ entry of a product of $k_0$ binary $w_0\times w_0$ transition matrices over $\F_2$, where each entry is constant or depends on a single input bit.

If $c=1$, we multiply all $k_0=\poly(n)$ factors directly in a balanced binary tree as in~\cref{cor:matrix-poly-width}, taking depth $\mO(\log k_0)=\mO(\log n)$ and width $\poly(n)$.
For $c\ge 2$, apply~\cref{lem:parallel-round} sequentially $c-1$ times as in~\cref{sec:shortening}, embedding the rectangular factors into common square matrices and retaining all intermediate registers (stopping early if at most two factors remain).
The first round reduces $k_0=\poly(n)$ factors to $\lceil\log(k_0+1)\rceil=\mO(\log n)$ factors, and each subsequent round replaces $k$ factors by $\lceil\log(k+1)\rceil$ factors while increasing the matrix dimension at most polynomially ($w\mapsto\mO(k^3w^4)$).
Since $c$ is fixed, after $c-1$ rounds the depth is $\mO(1)$, the dimension and width remain $\poly(n)$, and at most $\mO(\log^{(c-1)} n)$ factors remain; multiplying them in a balanced binary tree then takes depth $\mO(\log^{(c)} n)$ and width $\poly(n)$.
In all cases, copying the $(s,t)$ entry from its fixed output position into the target qubit and reversing the evaluator restores all auxiliary qubits cleanly.
\end{proof}
\clearpage
\subsection{Measurements and classical feedforward}\label{sec:measurement-depth}

For a circuit class $\mathcal C$, write $\StateClass{\mathcal C}$ for the families of pure states prepared exactly from the all-zero state by nonuniform polynomial-width circuits in $\mathcal C$, where designated wires carry the output and the remaining wires may be discarded (since the output is pure, any discarded wires are unentangled with it).

In $\LAQCC$, a constant number of rounds alternate between constant-depth quantum circuits on a nearest-neighbor grid and classical $\NCone$ circuits~\cite[Notation~3.3]{bfln}, with each classical circuit reading earlier measurement outcomes to control subsequent gates.

\begin{corollary}[Parity feedforward]\label{cor:state-laqcc}
With arbitrary one-qubit gates,
\[
    \StateClass{\LAQCC}=\StateClass{\QNCzf}=\StateClass{\QNCone}.
\]
The same collapse holds for decision problems (whether bounded-error or exact) on classical inputs, preserving the acceptance probability identically.
In both settings, restricting classical feedforward from $\NCone$ to parities of earlier measurement outcomes (or their complements) leaves the class unchanged:
\[
    \LAQCC(\QNCz,\NCone,\mO(1))=\LAQCC(\QNCz,\oplus,\mO(1)).
\]
\end{corollary}

Thus a larger grid and simple parity corrections suffice to replace all of the classical $\NCone$ computations.

\begin{proof}
By the measurement-deferral simulation of Buhrman et al.~\cite[Lemma~3.19]{bfln}, any $\LAQCC$ protocol can be simulated in $\QNCone$: each measurement outcome is copied coherently into a fresh record qubit, reversible Boolean formulas evaluate the classical $\NCone$ controls in logarithmic depth (duplicating inputs as needed), and discarding the record qubits at the end preserves the reduced output state.
Applying~\cref{thm:full-equality} to this full unitary, including the record qubits, yields an exact constant-depth implementation in $\QNCzf$.

Conversely, to simulate a $\QNCzf$ circuit on a polynomial-size nearest-neighbor grid, implement each fanout layer and the required wire permutations by Clifford teleportation~\cite[Lemmas~3.8 and~3.12]{bfln}.
The Bell measurements introduce Pauli corrections whose binary labels transform linearly over $\F_2$ under Clifford conjugation (up to an irrelevant global phase), so each correction bit applied before the next layer of one-qubit gates is a fixed parity of earlier measurement outcomes.
The total number of measurement rounds remains constant.

For decision problems on a classical input $x\in\{0,1\}^n$, initialize the input wires to $\ket{x}$ and defer all measurements as above, computing both the $\NCone$ controls and any final $\NCone$ post-processing coherently onto a designated output qubit.
Treating the deferred measurement records and classical scratch as part of this unitary's data register (to be discarded at the end) yields a $\QNCone$ unitary whose output qubit has the exact same acceptance probability.
Compressing it via~\cref{thm:full-equality} (which restores its own ancillas cleanly) and teleporting the resulting $\QNCzf$ circuit on the grid implements the protocol in constantly many rounds with only parity feedforward.
\end{proof}

\paragraph{Measurement patterns.}
We next compare exact decision problems on classical inputs for nonuniform families over the Clifford+$T$ gate set.
Write $\QMNC^k$ for polynomial-size one-way measurement patterns of depth $\mO(\log^k n)$ with parity corrections and measurement angles in $(\pi/4)\mathbb Z$.

\begin{corollary}[Measurement depth]\label{cor:measurement-depth}
For every fixed integer $k\ge0$, $\QMNC^k=\mathsf{QNC}^{k+1}$ under these conventions.
\end{corollary}

\begin{proof}
The depth-preserving translations of Browne, Kashefi, and Perdrix~\cite[Lemmas~5 and~6]{bkp} equate $\QMNC^k$ with $\mathsf{QNC}^k_f$ over the Clifford+$T$ gate set: their measurement patterns for $H$, $CZ$, and phase rotations use angles in $(\pi/4)\mathbb Z$, while in the reverse direction coherent measurements require only Hadamards and powers of $T$, with fanout implementing the parity corrections.
Partitioning a depth-$\mO(\log^{k+1} n)$ circuit into $\mO(\log^k n)$ logarithmic-depth blocks and compressing each block via~\cref{cor:linear-compression} puts $\mathsf{QNC}^{k+1}\subseteq\mathsf{QNC}^k_f$, whereas expanding each fanout layer into binary $\CNOT$ trees gives the reverse inclusion.
\end{proof}

\clearpage
\subsection{Exact preparation of topological ground states}\label{sec:topological-states}

Returning to arbitrary one-qubit gates, we now consider exact ground-state preparation, measuring depth with unrestricted fanout independently of the geometry of the Hamiltonian.

\begin{corollary}[String nets and quantum doubles]\label{cor:topological-states}
The fixed-point string-net states of K{\"o}nig, Reichardt and Vidal~\cite{krv09} with constant-size top register admit exact $\QNCzf$ preparation.
This includes the doubled Fibonacci model.
For every fixed finite group $G$, a ground state of Kitaev's quantum double $D(G)$ also admits exact $\QNCzf$ preparation.
\end{corollary}

In particular, the quantum double construction applies to the nonsolvable group $A_5$, and both constructions return all auxiliary qubits to zero.

\begin{proof}
In each case we construct a clean logarithmic-depth circuit and apply~\cref{thm:full-equality}.
For string nets, reverse the exact renormalization circuit of~\cite[pp.~3--4]{krv09}, starting from the chosen ground state on the top register and introducing vacuum labels at each of the $\mO(\log n)$ finer scales.
For a fixed model, each label occupies a constant number of qubits, and each scale applies a constant number of bounded-arity layers of local isometries.
Extending these local isometries to unitaries on registers with zero ancillas and decomposing each into constantly many one-qubit gates and $\CNOT$s~\cite{barenco95} gives logarithmic depth.
The same argument applies to any logarithmic-depth multiscale entanglement renormalization ansatz with bounded local dimensions and arity.

For the quantum double, take a connected lattice with vertices $V$, oriented edges $E$, and root $r$.
We prepare the state
\[
    \ket{\psi_G}
    = |G|^{-(|V|-1)/2}
      \sum_{\substack{g\in G^V\\g_r=1_G}}
      \bigotimes_{(u,v)\in E}\ket{g_u^{-1}g_v}.
\]
Reading an edge backward inverts its label, so products along paths telescope in traversal order and every plaquette has trivial flux.
At a vertex $v\neq r$, substituting $g_v\mapsto g_v h^{-1}$ left-multiplies outgoing edge labels by $h$ and right-multiplies incoming edge labels by $h^{-1}$; for the same transformation at the root $r$, multiplying every $g_u$ on the left by $h$ restores $g_r=1_G$ without changing any edge label.
Each vertex transformation therefore permutes the summands, so all vertex and plaquette projectors fix $\ket{\psi_G}$~\cite[Section~4]{kitaev03}.

To prepare $\ket{\psi_G}$, initialize independent uniform superpositions over $G$ at every vertex $v\neq r$ (with $g_r=1_G$) and compute all edge labels $\ket{g_u^{-1}g_v}$ reversibly.
Fixing a spanning tree rooted at $r$, compute the ordered product along the tree path from $r$ to each vertex $v$ in parallel; this product equals $g_v$, which also confirms that the summands are distinct and properly normalized.
We then use these products to uncompute the vertex registers and reverse the tree-product circuits using the unchanged edge registers.
Because $G$ is fixed, binary copy trees and balanced ordered products run in logarithmic depth and polynomial width.
\end{proof}

\clearpage
\subsubsection{Measurement rounds and the placement of ancillas}\label{sec:topological-shots}

Combining~\cref{cor:state-laqcc,cor:topological-states} gives deterministic preparation from a product state on a two-dimensional nearest-neighbor grid.
Following~\cite{psc21,llkh22}, Tantivasadakarn, Vishwanath, and Verresen~\cite{tvv23} count each round of parallel single-site measurements as one \emph{shot}, allowing finite-depth local unitaries between shots that may depend on earlier outcomes.
The grid implementation above uses $\mO(1)$ shots: each Bell measurement is a local $\CNOT$ and Hadamard followed by two single-qubit measurements, the Pauli corrections depend only on parities of outcomes (which may come from distant sites), and every branch of nonzero probability produces the same state on the designated output wires.

\paragraph{Which lattice carries the state?}
For an $L\times L$ target lattice, this construction uses $\poly(L)$ physical qubits, so the number of ancillas per target spin may grow with $L$, and we freely choose where to place both the ancillas and the output qubits on the enlarged grid.
Every quantum gate couples neighboring physical qubits, but spins that are adjacent in the target lattice may sit far apart on the grid.
The output state is exact under the specified identification of target spins with output wires, without requiring that identification to preserve distances.

\paragraph{Fibonacci order.}
Tantivasadakarn et al.~\cite[Conjecture~1]{tvv23} (following the published numbering; Conjectures~1 and~2 appear as~9 and~12 in arXiv v2) predict that deterministic preparation of chiral Fibonacci order requires unboundedly many shots, and immediately afterward extend this prediction to doubled Fibonacci order.
This protocol rules out that obstruction for the doubled model when polynomial workspace and freely chosen output sites are permitted.
The conjecture for a single chiral Fibonacci phase remains open.

\paragraph{Quantum doubles.}
Conjecture~2 of~\cite{tvv23} places quantum doubles of distinct perfect centerless groups in different measurement-equivalent phases, where Definition~1 of~\cite{tvv23} requires deterministic conversion in both directions.
Under the spatial assumptions above, the ground states in~\cref{cor:topological-states} admit such conversions in $\mO(1)$ shots: measure every input qubit in the computational basis in one shot, discard the measured qubits, and prepare the target ground state on fresh product ancillas (and interchange the groups for the reverse direction).
For example, $A_5$ and $A_6$ are distinct perfect centerless groups, so the protocol connects the specified ground states of $D(A_5)$ and $D(A_6)$ in constantly many shots, though it need not preserve an unknown logical state.

\paragraph{Fixed output geometry.}
Neither conjecture in~\cite{tvv23} specifies an explicit asymptotic ancilla bound.
A more restrictive model allows only a fixed number of ancillary copies of the target lattice~\cite[Fig.~1]{llkh22}, bounding the number of ancillas near each site independently of $L$, or additionally requires each output spin to occupy its prescribed site on the original lattice.
Neither condition is guaranteed by a total width bound of $\mO(L^2)$ alone, so this construction leaves both the doubled Fibonacci prediction and the quantum double conjecture open under such geometric restrictions.

\clearpage
\subsection{The power of noisy quantum circuits}\label{sec:nisq}

We work in the model of Chen et al.~\cite[Definitions~A.3--A.7 and A.14--A.15]{cchl23}, where a randomized polynomial-time classical algorithm adaptively queries quantum circuits and receives a full computational-basis measurement sample from each query.
Each queried circuit starts in the all-zero state and consists of layers of disjoint, efficiently specified two-qubit gates on arbitrary qubit pairs.
For input length $n$, $\BPPQNC$ grants access to noiseless circuits of depth $\mO(\log n)$, whereas $\NISQ$ allows polynomial-depth circuits subject to independent single-qubit depolarizing noise $\mathcal D_\lambda(\rho)=(1-\lambda)\rho+\lambda I/2$ on every qubit before the first layer and after every layer.
We write $\NISQ_\lambda$ for a fixed, efficiently computable noise rate $\lambda\in(0,1)$, and $\NISQ$ for the union over all such rates.

\begin{corollary}[Noisy quantum computation]\label{cor:nisq}
There is an absolute constant $\lambda_*>0$ such that every fixed, efficiently computable depolarizing rate $\lambda\in(0,\lambda_*)$ satisfies $\NISQ_\lambda=\NISQ=\BPPQNC$.
Moreover, the simulations preserve adaptive sampling transcripts to within any inverse-polynomial total variation error (so for search problems, the success probability changes by at most this error).
\end{corollary}

\begin{proof}
We establish the chain $\NISQ\subseteq\BPPQNC\subseteq\NISQ_\lambda\subseteq\NISQ$ for every allowed $\lambda\in(0,\lambda_*)$.
Fix an inverse-polynomial target error $\delta\le 1/100$ and a polynomial query bound $q\ge 1$.
If each query is simulated within total variation distance $\eps=\delta/q$ conditioned on the preceding transcript, then coupling the ideal and simulated transcripts until their first disagreement bounds the overall transcript error by $q\eps=\delta$; for decision problems, standard repetition and majority voting restore the acceptance gap.

\paragraph{Simulating noisy circuits.}
Consider a noisy query of width $w$ and depth $D$ with output distribution $P$.
By~\cite[Lemmas~D.15 and D.16]{cchl23} together with Pinsker's inequality, its distance from the uniform distribution $U_w$ satisfies
\[
    d_{\TV}(P,U_w)\le \sqrt{w{(1-\lambda)}^D/2}.
\]
Whenever $D$ exceeds a cutoff of $\mO(\log(w/\eps))=\mO(\log n)$ (so that this bound is at most $\eps$), the simulator simply outputs a uniformly random string.
Otherwise $D=\mO(\log n)$, and we simulate the query in $\BPPQNC$ by classically sampling independent Pauli errors at all $w(D+1)$ noise locations and inserting them into the noiseless circuit: each $\mathcal D_\lambda$ applies $I,X,Y,Z$ with probabilities $1-3\lambda/4,\lambda/4,\lambda/4,\lambda/4$, respectively, and rounding each local distribution to within $\eps/(w(D+1))$ in total variation keeps the total simulation error at most $\eps$.

\paragraph{Simulating noiseless circuits.}
Conversely, given a noiseless $\BPPQNC$ query of depth $\mO(\log n)$, pad its width to at least $n$ and decompose each two-qubit gate into $\mO(1)$ one-qubit gates and $\CNOT$ gates, rounding the rotation angles to total error at most $\eps/3$.
Applying~\cref{cor:uniform-full} compiles the query into a constant-depth circuit with fanout; because the uniform construction reads the current query description directly, the classical algorithm computes the compressed circuit in polynomial time.

Apply the fault-tolerant compiler of Anshu et al.~\cite[Theorem~5.5]{aclnp26} to this compressed circuit, decomposing each time step into a constant number of layers of disjoint two-qubit gates on the same qubit supports.
In the resulting $\NISQ_\lambda$ circuit, each spacetime location (an initialization before layer~$1$, a physical gate of constant arity, or an idle wire during one time step) receives a disjoint set of at most $C=\mO(1)$ single-qubit depolarizing channels.
The noise after the final layer is included in the last step before measurement.
Because these channel sets are disjoint, faults at distinct locations occur independently and with probability at most $C\lambda$ by a union bound, giving local stochastic noise of strength at most $C\lambda$.
Choose $\lambda_*>0$ so that $C\lambda_*$ lies below the threshold of~\cite[Theorem~5.5]{aclnp26}.
If the compressed circuit has size $s$, we invoke~\cite[Lemma~5.4]{aclnp26} with synthesis precision $\eps/(3s)$, and choose the code length $n_L=\Theta(\log(n/\eps))$ with a sufficiently large constant so that the failure bound $\poly(n)e^{-\Omega(n_L)}$ in~\cite[Equation~(33)]{aclnp26} is at most $\eps/3$.
By~\cite[Equation~(32)]{aclnp26}, the encoded circuit still has depth $\mO(\log n)$, so delayed initialization uses polynomial width by~\cite[Lemma~5.1]{aclnp26}; all physical qubits start initialized at time zero, and the classical algorithm decodes the final measurement outcomes.
The three error contributions (angle rounding, gate synthesis, and decoding failure) sum to at most $\eps$, establishing $\NISQ\subseteq\BPPQNC\subseteq\NISQ_\lambda\subseteq\NISQ$ for every allowed $\lambda<\lambda_*$.
\end{proof}

\section{Open problems}\label{sec:open}
\begin{enumerate}
    \item \emph{General binary matrix products.} Can we remove the factor $4^{\log^* k}$ from the width exponent in~\cref{thm:oracle}? The formula argument eliminates the corresponding factor for circuit compression, but it relies on the special structure of the correction bits.
    \item \emph{Logspace uniformity for constant $T$-depth.} Does the characterization of constant-$T$-depth Clifford+$T$ circuits in~\cref{thm:uniform-ct} hold with deterministic logspace ($\logL$) uniformity instead of $\parityL$-uniformity?
    \item \emph{Tightening the constant depth and width exponent.} Both the constant depth $h_*$ and the polynomial width exponent in~\cref{thm:full-equality,cor:linear-compression} are large constants inherited from the nested compression passes. How small can these constants be made?
\end{enumerate}

\clearpage
\appendix
\section{Exact implementation of arbitrary rotations}\label{sec:rotations}

This appendix constructs the rotation-injection block used to extend exact compression from Clifford+$T$ to arbitrary one-qubit gates in~\cref{thm:full-equality}, together with its logspace-uniform version for~\cref{cor:uniform-full}.

\begin{lemma}[Rotation block]\label{lem:rotation-block}
Let $U$ be a depth-$D$ circuit on $w$ wires using $s$ one-qubit and $\CNOT$ gates in total.
Then there is a unitary $W$ on $\poly(w,s,D)$ wires with $\workblock W=U/2$ that uses a constant number of layers of arbitrary one-qubit gates, while all remaining gates belong to $\ctG$ and have total depth $\mO(D+\log(w+s))$.
\end{lemma}

The factor $1/2$ is the amplitude required by the two reflections in~\cref{thm:full-equality}; we first obtain an amplitude $p\ge3/4$ while retaining every branch coherently, and then reduce it to $1/2$.

\subsection{One rotation and its record}\label{sec:inject-angle}

Write $P(\theta)=\operatorname{diag}(1,e^{i\theta})$.
Up to a global phase, every one-qubit gate has the form
\[
  P(\alpha) S H P(\beta) H S^\dagger P(\gamma).
\]
Indeed, $e^{-i\beta/2}SHP(\beta)HS^\dagger$ is the real rotation through $\beta/2$: the first column fixes $\beta$ and the relative phase $\alpha$, orthogonality leaves only the phase $\gamma$ on the second column, and a scalar gate restores the overall phase.
This decomposition changes circuit size and depth by at most constant factors.

Prepare the angle state $\ket{M_\phi}=P(\phi)\ket+=(\ket0+e^{i\phi}\ket1)/\sqrt2$.
For the gate injection of~\cite[Figure~1]{ztkgg}, apply a $\CNOT$ with the data qubit as control and $\ket{M_\phi}$ as target; its exact coherent action is
\begin{equation}\label{eq:inject-angle}
 \CNOT\ket\psi\ket{M_\phi}
 =\frac{P(\phi)\ket\psi\ket0+e^{i\phi}P(-\phi)\ket\psi\ket1}{\sqrt2}.
\end{equation}
When the data bit is $1$, the $\CNOT$ exchanges the two target amplitudes, proving the identity on basis states and hence on arbitrary entangled inputs; both record outcomes have squared weight $1/2$, independently of the data.

A record of $0$ completes the rotation, whereas a record of $1$ leaves $P(-\phi)$ so that the remaining correction is $P(2\phi)$.
For example, records $110$ apply total angle $-\theta-2\theta+4\theta=\theta$, and in general $j$ failures followed by a success yield
\[
    -\sum_{i=0}^{j-1}2^i\theta+2^j\theta=\theta .
\]
We retain all records coherently.
Omitting the $\CNOT$ leaves the exact same two scalar amplitudes on the record qubit, which will allow us to erase the records without reversing $U$.

\subsection{Scheduling retries}\label{sec:rotation-clock}

Join consecutive gates along each wire to form a directed acyclic graph, placing one identity gate on any unused wire.
Let $m=\mO(w+s)$ be the number of vertices and $d=\mO(D)$ an upper bound on the number of vertices along any directed path.
We run a fixed circuit for $L$ time steps, called \emph{ticks}.

\paragraph{Waiting only for the inputs.}
Assign each gate input port a fresh qubit and a readiness bit; initially, swap the input data into the initial ports and mark them ready.
A gate starts on the first tick at which all of its inputs are ready: an ordinary gate finishes on that tick, whereas a rotation attempts once per tick and leaves the data in place after a failure.
Once a gate finishes, its outputs are swapped into the next ports (using the vacated input register as the destination for the last gate on each wire).
Because every port has a unique sender and receives data at most once, all intermediate ports are empty on every completed branch.

Each tick computes fresh start, retry, completion, and readiness bits while retaining the earlier bits (for example, a retry requires both an active attempt and a record of $1$).
All flag updates are bounded-size Boolean functions, the controlled injection is a Toffoli gate, and controlled swaps and controlled $H$ have exact constant-depth implementations over $\ctG$ as in~\cref{sec:cleaning}; with only constantly many local conflicts per port, each tick takes constant depth.

\paragraph{Delivering a state without searching.}
A rotation that starts at tick $\tau$ needs angle $2^{t-\tau}\theta$ if it is still active at tick $t$.
For each rotation, we prepare all resource qubits
\[
    R_{\tau,t}=\ket{M_{2^{t-\tau}\theta}},\qquad 1\le\tau\le t\le L,
\]
in parallel before the first tick, allocate a fresh $\ket0$ delivery qubit $B_t$ for each tick $t$, and retain the start bits $b_\tau$.
Exactly one start bit is set if the rotation starts, and every candidate $R_{\tau,t}$ needs a separate opportunity to reach $B_t$.

To schedule these deliveries without conflicts, divide each tick into two slots.
Compute $b_\tau$ at the beginning of slot $2\tau$, swap $R_{\tau,t}$ with $B_t$ controlled by $b_\tau$ in slot $\tau+t$, and at the end of slot $2t$ use $B_t$ for the active attempt and update the flags.
For $L=4$, the table below shows the slot number $\tau+t$ of each swap:
\[
\begin{array}{c|cccc}
 \tau\backslash t&1&2&3&4\\ \hline
 1&2&3&4&5\\
 2&&4&5&6\\
 3&&&6&7\\
 4&&&&8
\end{array}
\]
Equal slot numbers lie in distinct rows and columns, so simultaneous swaps share neither a control $b_\tau$ nor a target $B_t$.
Moreover, $2\tau\le\tau+t\le2t$ ensures that every control is ready before use and every delivery arrives on time.
Retaining all unused resources and deliveries in the workspace, the schedule uses $\mO(mL^2)$ wires and depth $\mO(L)$ after the initial angle layer.

\subsection{Bounding the time for the whole circuit}\label{sec:rotation-horizon}

Let $p$ be the squared weight of the branches on which every gate finishes by tick $L$.
Each attempt consumes a fresh angle state, so by~\cref{eq:inject-angle} its record is fair conditioned on all earlier records, and simultaneous attempts are jointly fair because each branch operator is a scaled unitary.
For the analysis, we may therefore couple each rotation to an independent stream of fair bits.

Let $G_g$ be the number of ticks spent at gate $g$ after it starts, so $G_g=1$ for an ordinary gate and $\Pr[G_g=j]=2^{-j}$ ($j\ge1$) for a rotation.
The finishing tick satisfies $T_g=G_g+\max_{u\to g}T_u$ (with empty maximum zero), so the total completion time equals the maximum sum of waiting times over all directed paths.
For a rotation,
\[
   \mathbb E[(4/3)^{G_g}]=\sum_{j\ge1}(2/3)^j=2 ,
\]
and the expectation for an ordinary gate is smaller.
For any fixed directed path $\pi$, independence and Markov's inequality give
\[
    \Pr\!\left[\sum_{g\in\pi}G_g>L\right]\le (3/4)^L\,2^d .
\]
Because each vertex has at most two successors, there are at most $m2^d$ directed paths, so a union bound yields
\begin{equation}\label{eq:angle-tail}
    1-p\le m4^d(3/4)^L\le\tfrac14,\qquad
    L=4(2+\lceil\log m\rceil+2d),
\end{equation}
using $(3/4)^4<1/2$.
Thus the logarithmic waiting time is added only once for the entire circuit.

\subsection{Erasing the successful histories}\label{sec:angle-erase}

\begin{proof}[Proof of~\cref{lem:rotation-block}]
Let $A$ comprise the angle preparations and all $L$ ticks, and let $\Pi_{\rm ok}$ project onto work registers in which every gate has finished.
Construct a work-only unitary $B$ with the same angle preparations, deliveries, and flag updates, but omitting all operations on data (transfers and injection $\CNOT$ gates) and using the delivered angle qubits themselves as records on active attempts.

Fix any successful history.
Each failed attempt contributes $e^{i\phi}/\sqrt2$ and each successful attempt contributes $1/\sqrt2$ in both $A$ and $B$.
All flags therefore make identical decisions, all unused resources coincide, and all intermediate data ports are empty in both circuits, leaving $U$ on the designated data wires as the only extra factor in $A$.
Summing over orthogonal histories gives
\[
    (I\otimes\Pi_{\rm ok})A\ket{\psi,0}
       =U\ket\psi\otimes\Pi_{\rm ok}B\ket0,\qquad
    \|\Pi_{\rm ok}B\ket0\|^2=p .
\]

After $A$, compute a failure flag into a fresh qubit via a balanced tree (clearing the tree) and apply $B^\dagger$ to the work register while leaving that flag untouched; call the resulting unitary $V$.
Projecting onto all work qubits in $\ket0$ (including the failure flag) selects the successful histories:
\[
   \workblock V=\bra0 B^\dagger\Pi_{\rm ok}B\ket0\,U=pU .
\]
The amplitude is $p$ because each successful history appears once as a ket and once as a bra.

For a nonuniform family, $p$ is determined independently of the quantum input by counting successful bit strings under $L$ fair bits per rotation.
Setting $a=1/(2p)\le2/3$ and taking
\[
    W=V\otimes
       \begin{pmatrix}a&-\sqrt{1-a^2}\\ \sqrt{1-a^2}&a\end{pmatrix}
       \quad\text{on one additional work qubit}
\]
gives $\workblock W=apU=U/2$.
The extra one-qubit gate runs alongside the initial angle preparation, while the inverse preparation in $B^\dagger$ supplies the only other layer of arbitrary one-qubit gates; all remaining operations, including the failure test, belong to $\ctG$ and have depth $\mO(L)=\mO(D+\log(w+s))$.
\end{proof}

\subsection{Selecting exactly half the histories in logspace}\label{sec:uniform-angles}

For a logspace-uniform source of logarithmic depth, computing the exact success probability $p$ may be expensive.
We therefore replace the final one-qubit adjustment by a reversible selection among the successful histories whose total squared weight is exactly $1/2$.

\paragraph{Giving every history the same length.}
Using the source layer count after Euler decomposition as an upper bound on $d$, \cref{eq:angle-tail} gives $L=\mO(\log n)$ by integer arithmetic alone.
For each vertex $g$ and tick $t$, supply an auxiliary qubit $h_{g,t}$ in $\ket+$; on an active rotation, swap its record into $h_{g,t}$ and use that bit for the flag updates, and otherwise leave $h_{g,t}$ untouched.
Perform the same swaps in $B$ (omitting the injection $\CNOT$ as before).
By conditional fairness, every string $h\in\F_2^N$ of length $N=mL$ has squared weight $2^{-N}$ in both computations.
Write $C(h)$ for the Boolean predicate that the schedule finishes by tick $L$.

\paragraph{Grouping histories.}
We will construct a polynomial-size list of masks $M_z\in\F_2^N$ indexed by $\ell$-bit seeds such that
\begin{equation}\label{eq:angle-masks}
    \#\{z:C(x\oplus M_z)=1\}\ge 2^{\ell-1}
       \qquad\text{for every }x\in\F_2^N .
\end{equation}
Prepare an independent uniform seed $z$ using Hadamards and set $x=h\oplus M_z$; the change of variables $(h,z)\mapsto(x,z)$ is bijective.
For each $x$, keep the first $2^{\ell-1}$ successful seeds in binary order.
Every kept pair satisfies $C(h)=1$ (since $x\oplus M_z=h$), and exactly half of all pairs survive even when different groups contain different numbers of successes.

\paragraph{Why a short list suffices.}
Fix all tick bits $h_{g,t}$ and follow a single directed path in isolation, ignoring all other incoming edges.
A rotation that becomes ready after tick $u$ finishes at the first $t>u$ with $h_{g,t}=0$ (or $\infty$ if no such tick exists), while an ordinary gate finishes at $u+1$.
Because both finishing times are nondecreasing in $u$, they preserve maxima; induction over the gate graph shows that the latest finishing time equals the maximum over isolated paths, so every late circuit has a late path.

A single path inspects at most one bit per tick, so its lateness is decided by a binary decision tree of depth at most $L$, where each leaf fixes a pattern on at most $L$ distinct positions.
Under independent fair bits, the path is late with probability at most $2^d(3/4)^L$ by~\cref{sec:rotation-horizon}.

Suppose every nonempty parity of the mask bits has bias at most $\delta$, meaning
\[
   \left|\mathbb E_z(-1)^{\sum_{i\in I}(M_z)_i}\right|\le\delta
   \qquad (\varnothing\ne I\subseteq [N]).
\]
XORing with a fixed $x$ changes only the sign of each parity.
The indicator of a prescribed pattern on $k$ positions expands as a product of $k$ factors $(1\pm(-1)^{h_i})/2$, with constant term $2^{-k}$ and remaining coefficients of total absolute value $1-2^{-k}$, so its probability shifts by at most $\delta$ relative to independent fair bits.
Summing over at most $2^L$ leaves per path and $m2^d$ paths gives, for every $x$,
\[
   \Pr_z[C(x\oplus M_z)=0]
   \le m4^d(3/4)^L + m2^{d+L}\delta
   \le\tfrac12
   \quad\text{for }\delta=\frac{1}{4m2^{d+L}} ,
\]
which establishes~\cref{eq:angle-masks} for any such mask family.

\paragraph{Generating the masks.}
We use the powering construction of Alon, Goldreich, H{\aa}stad, and Peralta~\cite[Construction~3]{aghp92}.
Choose the least $r$ with $2^r\ge N/\delta$, take each seed $z=(a,b)$ to be a pair of elements of $\mathbb F_{2^r}$ (so $\ell=2r$), and in a fixed binary basis set
\[
     (M_z)_i=\langle b,a^{i-1}\rangle_{\F_2},
       \qquad 1\le i\le N,\qquad a^0=1 ,
\]
where the bracket denotes the dot product of coordinate strings.
Averaging any nonempty parity over $b$ cancels unless $\sum_{i\in I}a^{i-1}=0$; this nonzero polynomial has at most $N-1$ roots in $\mathbb F_{2^r}$, giving bias at most $(N-1)/2^r\le\delta$.

Since $r=\mO(\log n)$, there are $2^\ell=2^{2r}=\poly(n)$ seeds and the mask table has polynomial size.
Enumerating monic binary polynomials of degree $r$ until finding one with no monic divisor of degree $1$ through $\lfloor r/2\rfloor$ yields an irreducible modulus, and trial division, modular multiplication, and repeated powering use only a constant number of $r$-bit registers.

\paragraph{Implementing the selection.}
For all $2^\ell=\poly(n)$ indices $j$ in parallel, compute $c_j=C(x\oplus M_j)$ and accept when
\[
    c_z=1\qquad\text{and}\qquad
    \sum_j [j<z]\,c_j<2^{\ell-1}.
\]
Only the classical flags are simulated for the other seeds, while the quantum data follow their actual history throughout.

Binary copy trees, equality tests, and balanced OR trees select $M_z$ and distribute $x$ in logarithmic depth; each flag has bounded use at the next tick, so the parallel simulations take depth $\mO(L)$.
To compute the sum, carry-save levels repeatedly replace triples of binary integers by two integers of the same total (column parities in one word and shifted column majorities in the other), reducing to two words after $\mO(\ell)$ levels, which a carry tree then adds.
Retaining all intermediate values, copying the rejection bit, and reversing the computation cleans all scratch registers.

All indices for vertices, ports, ticks, masks, and arithmetic levels have logarithmic length, and rescanning the source locates consecutive gates on each wire, giving logspace printers for both schedules and the selection circuit.
Include the fair bits $h_{g,t}$ and seed $z$ in both $A$ and $B$, and replace the failure flag in~\cref{sec:angle-erase} by this rejection bit.
Accepted histories still match with their exact phases, so their total squared weight $1/2$ gives $\workblock V=U/2$.
Taking $W=V$ uses only the supplied phases, their signed doublings, and any source scalar phases.

\clearpage
\section{Approximating the arbitrary gates over a fixed gate set}\label{sec:approximation}

The exact construction of~\cref{thm:full-equality} keeps a constant number of arbitrary rotation layers.
Here we ask what happens if the output circuit must also use only the fixed gate set $\ctG\cup\{\FO\}$.
We measure the error on the full output state, including all auxiliary qubits, up to a common phase.

\begin{lemma}[{One-qubit synthesis~\cite[Theorem~8 and Lemma~6]{vas}}]\label{lem:vas-bounded}
For every one-qubit unitary $U$ and $0<\delta\le1/4$, there is a bounded-arity circuit $C$ over $\ctG$
with $a=\mO(\log(1/\delta))$ auxiliary qubits and a phase $\varphi$ such that
\[
   \left\|C\ket{0^a}\ket\psi-e^{i\varphi}\ket{0^a}U\ket\psi\right\|\le\delta
\]
for every input state.
The depth is $\mO(\log\log(1/\delta))$ and the gate count is $\mO(\log(1/\delta))$.
\end{lemma}

The rotation result extends to arbitrary one-qubit gates via three Euler rotations at error $\delta/3$ each, and the auxiliary gates in the synthesis have constant-size exact Clifford+$T$ implementations~\cite{selinger13}.
Because this is an operator-norm bound on the initialized subspace, it remains valid when the input is entangled with a reference system.

\begin{corollary}[Approximate fixed-gate-set output]\label{cor:approximate-output}
For $0<\eps<1$, the unitary in~\cref{thm:full-equality} has a constant-depth approximation over
$\ctG\cup\{\FO\}$ with error at most $\eps$ and width
\[
    \poly\bigl(w,s,\log(1/\eps)\bigr)\,2^{\mO(D)} .
\]
\end{corollary}

\begin{proof}
Start with the exact constant-depth circuit of~\cref{thm:full-equality} and let $G$ count its arbitrary one-qubit gates.
If $G=0$, we are done; otherwise $G\ge1$, so setting $\delta=\eps/(4G)$ satisfies $0<\delta\le1/4$.
Allocating separate scratch for each replacement and applying~\cref{cor:linear-compression} to each synthesis circuit of~\cref{lem:vas-bounded} gives constant depth and width
\[
    \poly(\log(1/\delta))\,2^{\mO(\log\log(1/\delta))}
      =\poly(\log(1/\delta)) .
\]
Replacing all arbitrary gates within each layer in parallel (with each replacement acting on fresh scratch and all subsequent gates preserving norms), a hybrid argument changing one gate at a time bounds the total error by $G\delta\le\eps$.
Because the exact circuit has constant depth, $G$ is at most a constant multiple of its width $\poly(w,s)\,2^{\mO(D)}$, so $\log(1/\delta)=\mO(\log(w+s)+D+\log(1/\eps))$, whose polynomial factor is absorbed into the stated width bound.
\end{proof}

This final replacement returns the synthesis scratch to zero only within the stated error; it is optional and plays no role in the exact class equality.

\bibliographystyle{alphaurl}
\bibliography{bibliography}

\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{BWCHS26}

\bibitem[ACL{\etalchar{+}}26]{aclnp26}
Anurag Anshu, Sitan Chen, Yunchao Liu, Quynh~T. Nguyen, and Christopher~A. Pattison.
\newblock Factoring on noisy quantum computers without mid-circuit fresh qubits, 2026.
\newblock URL: \url{https://arxiv.org/abs/2612.27326}, \href {https://arxiv.org/abs/2612.27326} {\path{arXiv:2612.27326}}.

\bibitem[AG04]{ag04}
Scott Aaronson and Daniel Gottesman.
\newblock Improved simulation of stabilizer circuits.
\newblock {\em Physical Review A}, 70:052328, 2004.
\newblock \href {https://arxiv.org/abs/quant-ph/0406196} {\path{arXiv:quant-ph/0406196}}, \href {https://doi.org/10.1103/PhysRevA.70.052328} {\path{doi:10.1103/PhysRevA.70.052328}}.

\bibitem[AGHP92]{aghp92}
Noga Alon, Oded Goldreich, Johan H{\aa}stad, and Ren{\'e} Peralta.
\newblock Simple constructions of almost $k$-wise independent random variables.
\newblock {\em Random Structures \& Algorithms}, 3(3):289--304, 1992.
\newblock URL: \url{https://www.math.tau.ac.il/~nogaa/PDFS/aghp4.pdf}, \href {https://doi.org/10.1002/rsa.3240030308} {\path{doi:10.1002/rsa.3240030308}}.

\bibitem[Bar89]{barrington89}
David A.~Mix Barrington.
\newblock Bounded-width polynomial-size branching programs recognize exactly those languages in {$\mathrm{NC}^1$}.
\newblock {\em Journal of Computer and System Sciences}, 38(1):150--164, 1989.
\newblock URL: \url{https://people.cs.umass.edu/~barring/publications/bwbp.pdf}, \href {https://doi.org/10.1016/0022-0000(89)90037-8} {\path{doi:10.1016/0022-0000(89)90037-8}}.

\bibitem[BB94]{bb}
Maria~Luisa Bonet and Samuel~R. Buss.
\newblock Size-depth tradeoffs for {B}oolean formulae.
\newblock {\em Information Processing Letters}, 49(3):151--155, 1994.
\newblock \href {https://doi.org/10.1016/0020-0190(94)90093-0} {\path{doi:10.1016/0020-0190(94)90093-0}}.

\bibitem[BBC{\etalchar{+}}93]{bbcjpw}
Charles~H. Bennett, Gilles Brassard, Claude Cr{\'e}peau, Richard Jozsa, Asher Peres, and William~K. Wootters.
\newblock Teleporting an unknown quantum state via dual classical and {E}instein-{P}odolsky-{R}osen channels.
\newblock {\em Physical Review Letters}, 70:1895--1899, 1993.
\newblock \href {https://doi.org/10.1103/PhysRevLett.70.1895} {\path{doi:10.1103/PhysRevLett.70.1895}}.

\bibitem[BBC{\etalchar{+}}95]{barenco95}
Adriano Barenco, Charles~H. Bennett, Richard Cleve, David~P. DiVincenzo, Norman Margolus, Peter Shor, Tycho Sleator, John~A. Smolin, and Harald Weinfurter.
\newblock Elementary gates for quantum computation.
\newblock {\em Physical Review A}, 52(5):3457--3467, 1995.
\newblock \href {https://arxiv.org/abs/quant-ph/9503016} {\path{arXiv:quant-ph/9503016}}, \href {https://doi.org/10.1103/PhysRevA.52.3457} {\path{doi:10.1103/PhysRevA.52.3457}}.

\bibitem[BCC{\etalchar{+}}14]{bccks14}
Dominic~W. Berry, Andrew~M. Childs, Richard Cleve, Robin Kothari, and Rolando~D. Somma.
\newblock Exponential improvement in precision for simulating sparse {H}amiltonians.
\newblock In {\em Proceedings of the 46th Annual ACM Symposium on Theory of Computing (STOC 2014)}, pages 283--292, 2014.
\newblock \href {https://arxiv.org/abs/1312.1414} {\path{arXiv:1312.1414}}, \href {https://doi.org/10.1145/2591796.2591854} {\path{doi:10.1145/2591796.2591854}}.

\bibitem[BCK{\etalchar{+}}14]{bckls14}
Harry Buhrman, Richard Cleve, Michal Kouck{\'y}, Bruno Loff, and Florian Speelman.
\newblock Computing with a full memory: catalytic space.
\newblock In {\em STOC 2014}, pages 857--866, 2014.

\bibitem[Ben73]{bennett73}
Charles~H. Bennett.
\newblock Logical reversibility of computation.
\newblock {\em IBM Journal of Research and Development}, 17(6):525--532, 1973.
\newblock \href {https://doi.org/10.1147/rd.176.0525} {\path{doi:10.1147/rd.176.0525}}.

\bibitem[BFLN24]{bfln}
Harry Buhrman, Marten Folkertsma, Bruno Loff, and Niels M.~P. Neumann.
\newblock State preparation by shallow circuits using feed forward.
\newblock {\em Quantum}, 8:1552, 2024.
\newblock \href {https://arxiv.org/abs/2307.14840} {\path{arXiv:2307.14840}}, \href {https://doi.org/10.22331/q-2024-12-09-1552} {\path{doi:10.22331/q-2024-12-09-1552}}.

\bibitem[BFSS13]{bfss}
Harry Buhrman, Serge Fehr, Christian Schaffner, and Florian Speelman.
\newblock The garden-hose model.
\newblock In {\em Proceedings of the 4th Conference on Innovations in Theoretical Computer Science (ITCS 2013)}, pages 145--158, 2013.
\newblock \href {https://arxiv.org/abs/1109.2563} {\path{arXiv:1109.2563}}, \href {https://doi.org/10.1145/2422436.2422455} {\path{doi:10.1145/2422436.2422455}}.

\bibitem[BGK18]{bgk18}
Sergey Bravyi, David Gosset, and Robert K{\"o}nig.
\newblock Quantum advantage with shallow circuits.
\newblock {\em Science}, 362(6412):308--311, 2018.
\newblock URL: \url{https://arxiv.org/abs/1704.00690}, \href {https://arxiv.org/abs/1704.00690} {\path{arXiv:1704.00690}}, \href {https://doi.org/10.1126/science.aar3106} {\path{doi:10.1126/science.aar3106}}.

\bibitem[BHMT02]{bhmt02}
Gilles Brassard, Peter H{\o}yer, Michele Mosca, and Alain Tapp.
\newblock Quantum amplitude amplification and estimation.
\newblock In {\em Quantum Computation and Information}, volume 305 of {\em Contemporary Mathematics}, pages 53--74. American Mathematical Society, 2002.
\newblock \href {https://arxiv.org/abs/quant-ph/0005055} {\path{arXiv:quant-ph/0005055}}, \href {https://doi.org/10.1090/conm/305/05215} {\path{doi:10.1090/conm/305/05215}}.

\bibitem[BKP11]{bkp}
Dan~E. Browne, Elham Kashefi, and Simon Perdrix.
\newblock Computational depth complexity of measurement-based quantum computation.
\newblock In {\em Theory of Quantum Computation, Communication, and Cryptography (TQC 2010)}, volume 6519 of {\em Lecture Notes in Computer Science}, pages 35--46, 2011.
\newblock \href {https://arxiv.org/abs/0909.4673} {\path{arXiv:0909.4673}}, \href {https://doi.org/10.1007/978-3-642-18073-6_4} {\path{doi:10.1007/978-3-642-18073-6_4}}.

\bibitem[Bre74]{brent74}
Richard~P. Brent.
\newblock The parallel evaluation of general arithmetic expressions.
\newblock {\em Journal of the ACM}, 21(2):201--206, 1974.
\newblock \href {https://doi.org/10.1145/321812.321815} {\path{doi:10.1145/321812.321815}}.

\bibitem[BWCHS26]{bwchs26}
Adam Bene~Watts, Charles~R. Chen, J.~William Helton, and Joseph Slote.
\newblock Quantum precomputation: Parallelizing cascade circuits and the {M}oore--{N}ilsson conjecture is false.
\newblock In {\em Proceedings of the 58th Annual ACM Symposium on Theory of Computing (STOC 2026)}, pages 1085--1091, 2026.
\newblock \href {https://arxiv.org/abs/2510.04411} {\path{arXiv:2510.04411}}, \href {https://doi.org/10.1145/3798129.3800820} {\path{doi:10.1145/3798129.3800820}}.

\bibitem[Cao26]{cao26}
Chenfeng Cao.
\newblock Mid-circuit measurements and feedforward implement every unitary exactly in constant depth, 2026.
\newblock \href {https://arxiv.org/abs/2610.06551} {\path{arXiv:2610.06551}}.

\bibitem[CCHL23]{cchl23}
Sitan Chen, Jordan Cotler, Hsin-Yuan Huang, and Jerry Li.
\newblock The complexity of {NISQ}.
\newblock {\em Nature Communications}, 14:6001, 2023.
\newblock URL: \url{https://arxiv.org/abs/2210.07234}, \href {https://arxiv.org/abs/2210.07234} {\path{arXiv:2210.07234}}, \href {https://doi.org/10.1038/s41467-023-41217-6} {\path{doi:10.1038/s41467-023-41217-6}}.

\bibitem[CGKS98]{cgks98}
Benny Chor, Oded Goldreich, Eyal Kushilevitz, and Madhu Sudan.
\newblock Private information retrieval.
\newblock {\em Journal of the ACM}, 45(6):965--981, 1998.
\newblock \href {https://doi.org/10.1145/293347.293350} {\path{doi:10.1145/293347.293350}}.

\bibitem[DDM03]{ddm03}
Jeroen Dehaene and Bart De~Moor.
\newblock {C}lifford group, stabilizer states, and linear and quadratic operations over {$\mathrm{GF}(2)$}.
\newblock {\em Physical Review A}, 68:042318, 2003.
\newblock \href {https://arxiv.org/abs/quant-ph/0304125} {\path{arXiv:quant-ph/0304125}}, \href {https://doi.org/10.1103/PhysRevA.68.042318} {\path{doi:10.1103/PhysRevA.68.042318}}.

\bibitem[FS26]{fs26}
Marten Folkertsma and Florian Speelman.
\newblock Shallow quantum circuits are deeper than you think, 2026.
\newblock \href {https://arxiv.org/abs/2612.02413} {\path{arXiv:2612.02413}}.

\bibitem[GC99]{gc}
Daniel Gottesman and Isaac~L. Chuang.
\newblock Demonstrating the viability of universal quantum computation using teleportation and single-qubit operations.
\newblock {\em Nature}, 402:390--393, 1999.
\newblock \href {https://arxiv.org/abs/quant-ph/9908010} {\path{arXiv:quant-ph/9908010}}.

\bibitem[GHMP02]{ghmp02}
Frederic Green, Steven Homer, Cristopher Moore, and Christopher Pollett.
\newblock Counting, fanout and the complexity of quantum {ACC}.
\newblock {\em Quantum Information and Computation}, 2(1):35--65, 2002.
\newblock \href {https://arxiv.org/abs/quant-ph/0106017} {\path{arXiv:quant-ph/0106017}}, \href {https://doi.org/10.26421/QIC2.1-3} {\path{doi:10.26421/QIC2.1-3}}.

\bibitem[GM25]{gm25}
Daniel Grier and Jackson Morris.
\newblock Quantum threshold is powerful.
\newblock In {\em Proceedings of the 40th Computational Complexity Conference (CCC 2025)}, LIPIcs, pages 3:1--3:25, 2025.
\newblock \href {https://arxiv.org/abs/2411.04953} {\path{arXiv:2411.04953}}, \href {https://doi.org/10.4230/LIPIcs.CCC.2025.3} {\path{doi:10.4230/LIPIcs.CCC.2025.3}}.

\bibitem[GMPY26]{girish}
Uma Girish, Alex May, Natalie Parham, and Henry Yuen.
\newblock New bounds on private simultaneous quantum message passing, 2026.
\newblock \href {https://arxiv.org/abs/2606.12557} {\path{arXiv:2606.12557}}.

\bibitem[GMV26]{gmv26}
Daniel Grier, Jackson Morris, and Francisca Vasconcelos.
\newblock How {OpenAI} proved {P}arity {$\notin \mathsf{QAC}^0$} and the state of quantum circuit complexity, 2026.
\newblock \href {https://arxiv.org/abs/2612.13040} {\path{arXiv:2612.13040}}.

\bibitem[GMW26]{gmw26tc}
Daniel Grier, Jackson Morris, and Kewen Wu.
\newblock {$\mathsf{QAC}^0$} contains {$\mathsf{TC}^0$} (with many copies of the input), 2026.
\newblock \href {https://arxiv.org/abs/2601.03243} {\path{arXiv:2601.03243}}.

\bibitem[GS20]{gs20}
Daniel Grier and Luke Schaeffer.
\newblock Interactive shallow {C}lifford circuits: quantum advantage against {$\mathsf{NC}^1$} and beyond.
\newblock In {\em Proceedings of the 52nd Annual ACM SIGACT Symposium on Theory of Computing (STOC 2020)}, pages 875--888, 2020.
\newblock \href {https://arxiv.org/abs/1911.02555} {\path{arXiv:1911.02555}}, \href {https://doi.org/10.1145/3357713.3384332} {\path{doi:10.1145/3357713.3384332}}.

\bibitem[HPR26]{hpr26}
Alexandra Henzinger, Edward Pyne, and Seyoon Ragavan.
\newblock Catalytic tree evaluation from matching vectors.
\newblock Cryptology ePrint Archive, Report 2026/265, 2026.

\bibitem[H{\v{S}}05]{hs}
Peter H{\o}yer and Robert {\v{S}}palek.
\newblock Quantum fan-out is powerful.
\newblock {\em Theory of Computing}, 1:81--103, 2005.
\newblock URL: \url{https://theoryofcomputing.org/articles/v001a005/}, \href {https://doi.org/10.4086/toc.2005.v001a005} {\path{doi:10.4086/toc.2005.v001a005}}.

\bibitem[Joz06]{jozsa06}
Richard Jozsa.
\newblock An introduction to measurement based quantum computation.
\newblock In {\em Quantum Information Processing: From Theory to Experiment}, volume 199 of {\em NATO Science Series, III: Computer and Systems Sciences}, pages 137--158. IOS Press, 2006.
\newblock \href {https://arxiv.org/abs/quant-ph/0508124} {\path{arXiv:quant-ph/0508124}}.

\bibitem[Kit03]{kitaev03}
A.~Yu. Kitaev.
\newblock Fault-tolerant quantum computation by anyons.
\newblock {\em Annals of Physics}, 303:2--30, 2003.
\newblock \href {https://arxiv.org/abs/quant-ph/9707021} {\path{arXiv:quant-ph/9707021}}, \href {https://doi.org/10.1016/S0003-4916(02)00018-0} {\path{doi:10.1016/S0003-4916(02)00018-0}}.

\bibitem[KL25]{kl25}
Isaac~H. Kim and Tuomas Laakkonen.
\newblock Any {C}lifford+{$T$} circuit can be controlled with constant {$T$}-depth overhead, 2025.
\newblock \href {https://arxiv.org/abs/2512.24982} {\path{arXiv:2512.24982}}.

\bibitem[Koi12]{koiran12}
Pascal Koiran.
\newblock Arithmetic circuits: The chasm at depth four gets wider.
\newblock {\em Theoretical Computer Science}, 448:56--65, 2012.
\newblock \href {https://arxiv.org/abs/1006.4700} {\path{arXiv:1006.4700}}, \href {https://doi.org/10.1016/j.tcs.2012.03.041} {\path{doi:10.1016/j.tcs.2012.03.041}}.

\bibitem[KRV09]{krv09}
Robert K{\"o}nig, Ben~W. Reichardt, and Guifr{\'e} Vidal.
\newblock Exact entanglement renormalization for string-net models.
\newblock {\em Physical Review B}, 79:195123, 2009.
\newblock \href {https://arxiv.org/abs/0806.4583} {\path{arXiv:0806.4583}}, \href {https://doi.org/10.1103/PhysRevB.79.195123} {\path{doi:10.1103/PhysRevB.79.195123}}.

\bibitem[KT26]{kt26}
William Kretschmer and Ewin Tang.
\newblock Unitary complexity in polynomial space, 2026.
\newblock \href {https://arxiv.org/abs/2610.03705} {\path{arXiv:2610.03705}}.

\bibitem[LLKH22]{llkh22}
Tsung-Cheng Lu, Leonardo~A. Lessa, Isaac~H. Kim, and Timothy~H. Hsieh.
\newblock Measurement as a shortcut to long-range entangled quantum matter.
\newblock {\em PRX Quantum}, 3:040337, 2022.
\newblock URL: \url{https://arxiv.org/abs/2206.13527}, \href {https://arxiv.org/abs/2206.13527} {\path{arXiv:2206.13527}}, \href {https://doi.org/10.1103/PRXQuantum.3.040337} {\path{doi:10.1103/PRXQuantum.3.040337}}.

\bibitem[MN01]{mn01}
Cristopher Moore and Martin Nilsson.
\newblock Parallel quantum computation and quantum codes.
\newblock {\em SIAM Journal on Computing}, 31(3):799--815, 2001.
\newblock \href {https://arxiv.org/abs/quant-ph/9808027} {\path{arXiv:quant-ph/9808027}}, \href {https://doi.org/10.1137/S0097539799355053} {\path{doi:10.1137/S0097539799355053}}.

\bibitem[Moo99]{moore99}
Cristopher Moore.
\newblock Quantum circuits: Fanout, parity, and counting, 1999.
\newblock \href {https://arxiv.org/abs/quant-ph/9903046} {\path{arXiv:quant-ph/9903046}}.

\bibitem[NSY26]{nsy}
Barak Nehoran, Joseph Slote, and Henry Yuen.
\newblock All unitaries have constant depth quantum circuits, 2026.
\newblock \href {https://arxiv.org/abs/2609.40351} {\path{arXiv:2609.40351}}.

\bibitem[PSC21]{psc21}
Lorenzo Piroli, Georgios Styliaris, and J.~Ignacio Cirac.
\newblock Quantum circuits assisted by local operations and classical communication: transformations and phases of matter.
\newblock {\em Physical Review Letters}, 127:220503, 2021.
\newblock \href {https://arxiv.org/abs/2103.13367} {\path{arXiv:2103.13367}}, \href {https://doi.org/10.1103/PhysRevLett.127.220503} {\path{doi:10.1103/PhysRevLett.127.220503}}.

\bibitem[Rag26]{rag26}
Seyoon Ragavan.
\newblock Doubly-efficient 2-server {PIR} with quasi-polylogarithmic communication, 2026.
\newblock Hexagon 2612.01006v2.
\newblock URL: \url{https://hexagonmath.org/2612.01006v2}.

\bibitem[RBB03]{rbb}
Robert Raussendorf, Daniel~E. Browne, and Hans~J. Briegel.
\newblock Measurement-based quantum computation on cluster states.
\newblock {\em Physical Review A}, 68:022312, 2003.
\newblock \href {https://arxiv.org/abs/quant-ph/0301052} {\path{arXiv:quant-ph/0301052}}.

\bibitem[Sel13]{selinger13}
Peter Selinger.
\newblock Quantum circuits of {$T$}-depth one.
\newblock {\em Physical Review A}, 87:042302, 2013.
\newblock \href {https://arxiv.org/abs/1210.0974} {\path{arXiv:1210.0974}}, \href {https://doi.org/10.1103/PhysRevA.87.042302} {\path{doi:10.1103/PhysRevA.87.042302}}.

\bibitem[Spe16]{speelman}
Florian Speelman.
\newblock Instantaneous non-local computation of low {$T$}-depth quantum circuits.
\newblock In {\em TQC 2016}, volume~61 of {\em LIPIcs}, pages 9:1--9:24, 2016.
\newblock \href {https://arxiv.org/abs/1511.02839} {\path{arXiv:1511.02839}}, \href {https://doi.org/10.4230/LIPIcs.TQC.2016.9} {\path{doi:10.4230/LIPIcs.TQC.2016.9}}.

\bibitem[Spi71]{spira71}
Philip~M. Spira.
\newblock On time-hardware complexity tradeoffs for {B}oolean functions.
\newblock In {\em Proceedings of the 4th Hawaii International Symposium on System Sciences}, pages 525--527, 1971.

\bibitem[TD04]{td04}
Barbara~M. Terhal and David~P. DiVincenzo.
\newblock Adaptive quantum computation, constant depth quantum circuits and {A}rthur-{M}erlin games.
\newblock {\em Quantum Information and Computation}, 4(2):134--145, 2004.
\newblock \href {https://arxiv.org/abs/quant-ph/0205133} {\path{arXiv:quant-ph/0205133}}, \href {https://doi.org/10.26421/QIC4.2-5} {\path{doi:10.26421/QIC4.2-5}}.

\bibitem[TT16]{tt}
Yasuhiro Takahashi and Seiichiro Tani.
\newblock Collapse of the hierarchy of constant-depth exact quantum circuits.
\newblock {\em Computational Complexity}, 25, 2016.
\newblock \href {https://arxiv.org/abs/1112.6063} {\path{arXiv:1112.6063}}.

\bibitem[TVV23]{tvv23}
Nathanan Tantivasadakarn, Ashvin Vishwanath, and Ruben Verresen.
\newblock Hierarchy of topological order from finite-depth unitaries, measurement, and feedforward.
\newblock {\em PRX Quantum}, 4:020339, 2023.
\newblock URL: \url{https://arxiv.org/abs/2209.06202}, \href {https://arxiv.org/abs/2209.06202} {\path{arXiv:2209.06202}}, \href {https://doi.org/10.1103/PRXQuantum.4.020339} {\path{doi:10.1103/PRXQuantum.4.020339}}.

\bibitem[Val79]{valiant79algebra}
Leslie~G. Valiant.
\newblock Completeness classes in algebra.
\newblock In {\em Proceedings of the 11th Annual ACM Symposium on Theory of Computing (STOC 1979)}, pages 249--261, 1979.
\newblock \href {https://doi.org/10.1145/800135.804419} {\path{doi:10.1145/800135.804419}}.

\bibitem[Vas26]{vas}
Francisca Vasconcelos.
\newblock Depth-optimal quantum compilation, 2026.
\newblock \href {https://arxiv.org/abs/2609.34659} {\path{arXiv:2609.34659}}.

\bibitem[Wil26]{williams26}
Ryan Williams.
\newblock {$\mathsf{NC}^2$} is in almost catalytic logspace, 2026.
\newblock Preliminary manuscript, 13 December 2026.
\newblock URL: \url{https://people.csail.mit.edu/rrw/ai-findings/catalytic-logspace-circuits.pdf}.

\bibitem[ZTK{\etalchar{+}}26]{ztkgg}
Chenyi Zhang, Xinyu Tan, Robin Kothari, David Gosset, and Craig Gidney.
\newblock Quantum circuit compilation with constant overhead, 2026.
\newblock \href {https://arxiv.org/abs/2609.39092} {\path{arXiv:2609.39092}}.

\end{thebibliography}
\end{document}